\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[english]{babel}
\usepackage{array,tabularx,ragged2e}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{xurl}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,matrix,decorations.pathreplacing,decorations.markings,patterns}
\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3}
\newcommand{\tightspacing}{\spaceskip=.3333em plus .1667em minus .13em\relax}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Bimonster Really Lives on Allcock’s 13-Ball},pdfauthor={Syrinx Achatini}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{definition}

\title{The Bimonster Really Lives on Allcock’s 13-Ball}
\author{Syrinx Achatini}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine the orbifold fundamental groups of six marked mirror strata in Allcock's complex hyperbolic $13$-ball and construct their coverings by a sequence of restrictions and ascents. In order of construction, their nonabelian composition factors are $ {}^2E_6(2)$, $\mathrm{Fi}_{22}$, the Baby Monster, $\mathrm{Fi}_{23}$, the Monster and $\mathrm{Fi}_{24}'$.
We determine the central extensions and the restriction maps between the marked groups. The construction begins on a marked cover of the moduli space of cubic threefolds.
A distinguished divisor in an $n$-ball reappears as the intersection of two braiding mirrors in an $(n+1)$-ball. Restriction to this divisor determines how to identify the two parent coverings there. We carry the normal involutions and the central words through these identifications, glue along the mirror divisor by finite \'etale descent and extend the covering by a Lefschetz theorem for automorphic divisors.
Three such ascents lead from dimension $10$ to dimension $13$. The resulting monodromy identifies the quotient of the $13$-ball braid group by the squares of its mirror meridians with $(\mathbb M\times\mathbb M)\rtimes C_2$, proving Allcock's Monstrous Proposal.
\end{abstract}

\section{Introduction}\label{sec:intro}

Allcock \cite{Allcock2000,Allcock2009} associated a complex hyperbolic $13$-ball to the Eisenstein Hermitian lattice
\[
A=3L_4\perp H,\qquad \mathcal E=\mathbb Z[\omega],\qquad \omega^2+\omega+1=0,
\]
of signature $(13,1)$. Its underlying real lattice is $3E_8\perp U\perp U$ of signature $(26,2)$. The projective unitary group $\Gamma=\operatorname{PU}(A)$ is generated by order-$3$ complex reflections, or \emph{triflections}, in the norm-$3$ roots. Basak \cite{Basak2007} exhibited $26$ such generators with incidence graph $\mathbb P^2(\mathbb F_3)$. Let $Z\subset\mathbb B(A)$ be the union of all norm-$3$ root mirrors. The quotient $\mathbb B(A)/\Gamma$ has generic order-$3$ isotropy along the mirrors. On the complement, imposing the square relation on every positive orbifold mirror meridian gives
\begin{equation}\label{eq:Q13-def}
Q_{13}:=\pi_1^{\mathrm{orb}}\bigl((\mathbb B(A)\setminus Z)/\Gamma\bigr)
\big/\langle\!\langle m_r^2:r\text{ a norm-}3\text{ root of }A\rangle\!\rangle.
\end{equation}
Allcock's \emph{Monstrous Proposal} asserts that this group is the Bimonster, the wreath product of the Monster simple group $\mathbb M$ with $C_2$.

Several lower-dimensional strata have classical moduli interpretations. Allcock, Carlson and Toledo~\cite{ACT2011} and, independently, Looijenga and Swierstra~\cite{LS2007} established the $10$-ball model for cubic threefolds. Another example is the Deligne--Mostow $9$-ball~\cite[\S5]{AllcockBasak2025}. The reflection groups of these two strata also lead to the $Y$-presentations of Conway, Norton, and Ivanov \cite{ConwayPritchard1992,Ivanov1999}. Allcock and Basak \cite{AllcockBasak2016,AllcockBasak2025} established geometric generation of the $13$-ball braid group and proved the dichotomy
\[
Q_{13}\in\bigl\{(\mathbb M\times\mathbb M)\rtimes C_2,\ C_2\bigr\}
\qquad\text{\cite[Theorem~1.1]{AllcockBasak2025}}.
\]
Looijenga's local Coxeter reflection completion \cite{Looijenga2023} supplies the geometric setting for the square relations. A local Eisenstein root factor $L_r$ is replaced by the Coxeter quotient of type $S_{r+1}$. His classification of primitive marked root embeddings describes the mirror intersections on which coverings must agree. He also constructs the Bimonster reflection cover over a regular neighborhood of the cubic-threefold locus \cite[Theorem~6.1]{Looijenga2023}.

\begin{theorem}\label{thm:main-bimonster}
The standard quadratic meridian quotient of Allcock's $13$-ball mirror complement is isomorphic to the Bimonster
\[
Q_{13}\cong G:=(\mathbb M\times\mathbb M)\rtimes\langle\sigma\rangle,
\qquad \sigma^2=1,\quad (x,y)^\sigma=(y,x).
\]
\end{theorem}

By the dichotomy, it suffices to construct a homomorphism $\rho:Q_{13}\to G$ that is nontrivial on a product of two mirror meridians. Consider the restriction of the desired covering to a single mirror. In $G$ the centralizer of the involution exchanging the two factors is $C_2\times\Delta(\mathbb M)$. This suggests looking for a Monster covering on the mirror and retaining the involution in its normal direction. On a second mirror the two involutions may commute or braid. The corresponding intersections lead to two different $11$-balls. We construct the covering from the groups of these intersections and their successive restrictions.

\subsection{Mirror intersections and their coverings}\label{subsec:normal-types}

Set $\theta=1+2\omega=\omega-\omega^2$, and take Hermitian forms to be conjugate-linear in the first variable. For $1\le r\le4$, $L_r$ denotes the positive definite Eisenstein root lattice whose underlying real lattice is $A_2,D_4,E_6,E_8$, respectively. Its chain basis has diagonal entries $3$ and super-diagonal entries $-\theta$. The hyperbolic plane $H$ has basis $e,f$ with $h(e,f)=\theta$ and $h(e,e)=h(f,f)=0$.

For an intersection $B$ of mirrors, take all the roots whose mirrors contain $B$. They span a positive definite Eisenstein lattice $R$ and $B=\mathbb B(R^\perp\cap A)$. Allcock's classification \cite[Theorem~3]{AllcockY555} gives a unique orthogonal decomposition into irreducible factors, up to order. In the notation above,
\[
 R\simeq k_1L_1\perp k_2L_2\perp k_3L_3\perp k_4L_4,\qquad
 13-\dim_{\mathbb C}B=k_1+2k_2+3k_3+4k_4.
\]
The transverse Coxeter groups of the four factors are $S_2,S_3,S_4,S_5$, respectively. For instance, the three partitions of $3$ give the normal lattices $L_3$, $L_2\perp L_1$ and $3L_1$, which we label $10A$, $10B$ and $10C$.

In codimension $r\leq5$ these partitions classify the $\Gamma$-orbits of mirror intersections. To see why the normal lattice is primitive in this range, use the underlying even integral lattice, in which roots have square $2$. The nonzero discriminant classes of $A_2,D_4,E_6$ have representatives of minimum square $2/3,1,4/3$, respectively, as one reads from the fundamental weights. The lattice $E_8$ is unimodular. Every nonzero class of the saturation modulo $R$ therefore has a representative of positive even square at most $2r/3<4$. Such a representative would be another root normal to $B$, hence already in $R$. Conversely, the standard embeddings of \cite[\S5.1, Lemma~5.4]{Looijenga2023} exist and form one unitary orbit for each of these types. Indeed, with $\psi$ as in Section~\ref{par:marked-primitive-flags}, $\psi(R)\leq\lceil r/2\rceil\leq3$. This gives the six rows of Figure~\ref{fig:mirror-tower}, of lengths $1,1,2,3,5,6$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1.33cm,
    slice/.style={align=center,inner xsep=2pt,inner ysep=2.2pt,outer sep=1pt},
    towerarrow/.style={-{Stealth[length=4.9pt,width=4.3pt]},line width=.5pt,preaction={draw=white,line width=2.8pt,-}},
    inputarrow/.style={-{Stealth[length=4.8pt,width=4.1pt]},line width=.4pt,dash pattern=on 3pt off 2pt}]
  \newcommand{\sliceat}[4]{\node[slice] (b#1) at (#2,#3)
    {$#1$\\[-2pt]{\scriptsize $#4$}};}
  \sliceat{13}{0}{5}{0}
  \sliceat{12}{0}{4}{L_1}
  \sliceat{11A}{-1.63}{3}{2L_1}
  \sliceat{11B}{1.63}{3}{L_2}
  \sliceat{10C}{-3.45}{2}{3L_1}
  \sliceat{10B}{0}{2}{L_2\perp L_1}
  \sliceat{10A}{3.45}{2}{L_3}
  \sliceat{9A}{-5.12}{1}{L_4}
  \sliceat{9B}{-2.56}{1}{L_2\perp2L_1}
  \sliceat{9C}{0}{1}{L_3\perp L_1}
  \sliceat{9D}{2.56}{1}{2L_2}
  \sliceat{9E}{5.12}{1}{4L_1}
  \sliceat{8A}{-6.40}{0}{L_4\perp L_1}
  \sliceat{8B}{-3.84}{0}{L_3\perp L_2}
  \sliceat{8C}{-1.28}{0}{L_3\perp2L_1}
  \sliceat{8D}{1.28}{0}{2L_2\perp L_1}
  \sliceat{8E}{3.84}{0}{L_2\perp3L_1}
  \sliceat{8F}{6.40}{0}{5L_1}
  \foreach \name in {10A,9A}
    \draw[line width=.4pt] (b\name.center) ellipse [x radius=16pt,y radius=14pt];
  \draw[inputarrow] ([xshift=-18pt,yshift=-4pt]b10A.center)
    .. controls (1.28,1.41) and (-1.28,1.41) .. (b10C.east);
  \draw[inputarrow] ([yshift=17pt]b9A.center) to[out=87,in=175] (b13.west);
  \foreach \source/\target in {10C/9B,9B/11A,11A/10B,10B/12,12/11B,11B/13}
    \draw[towerarrow] (b\source) -- (b\target);
\end{tikzpicture}
\caption{The Eisenstein mirror strata and their normal lattices. Solid arrows trace the construction from $10C$ to $13$. Dashed arrows indicate inputs from the cubic-threefold and Deligne--Mostow balls.}
\label{fig:mirror-tower}
\end{figure}

The two circled entries arise from classical period maps for cubic threefolds ($10A$) \cite{ACT2011,LS2007} and for twelve unordered points on $\mathbb P^1$ ($9A$) \cite[\S5]{AllcockBasak2025}. Their reflection covers have groups $O^-_{10}(2)$ and $S_{12}$, respectively \cite[Corollary~8.6]{Looijenga2023}, \cite[Remark~7.3]{AllcockBasak2025}. The starting point $10C$ also has a cubic-threefold interpretation. Its complement $N=3L_3\perp H$ has an index-three overlattice $T\simeq L_1\perp2L_4\perp H$, the cubic-threefold lattice. On the open set of Section~\ref{subsubsec:10C-markings} this gives a covering of the cubic-threefold moduli space of degree $177{,}144$. Its markings distinguish the three normal lines that enter the first ascent.

The arrow from $9A$ to $13$ records the use of the twelve-point model by Allcock and Basak to obtain the deflation relations underlying their dichotomy for $Q_{13}$ \cite[\S7]{AllcockBasak2025}. The same lattice occurs in the first ascent. Appendix~\ref{subsec:app-boundary} describes the two index-nine embeddings of $(4L_1)^\perp\cap A$ into the Deligne--Mostow lattice associated with the two parent markings.

\subsection{One dimension down, two dimensions up}\label{subsec:alternating-construction}

Inside the $11A$-ball an ordinary mirror has type $10C$. Two distinct completed ordinary branches meet in type $9B$ when their meridians braid, and in type $9E$ when they commute. The two normal lattices are $2L_1\perp L_2$ and $4L_1$, respectively (Lemma~\ref{lem:11A-ordinary-strata}). Viewed from either parent, the $9B$ intersection is a divisor in $10C$. We can therefore determine its monodromy by restriction before constructing the covering of $11A$. The same change of viewpoint gives all three steps of the construction, in the order
\begin{equation}\label{eq:alternating-tower}
10C\xrightarrow{-1}9B\xrightarrow{+2}11A
\xrightarrow{-1}10B\xrightarrow{+2}12
\xrightarrow{-1}11B\xrightarrow{+2}13.
\end{equation}
The downward arrows restrict an $n$-ball covering to the distinguished $(n-1)$-ball. The upward arrows assemble the parent coverings in dimension $n+1$. From the second ascent onwards the preceding parent supplies the commuting intersection as well. Table~\ref{tab:tower-overlaps} records both intersections at each step.

A primitive positive definite normal lattice $M\subset A$ determines a ball $\mathbb B(N)$, where $N=M^\perp\cap A$. We write $\mathcal X_M$ for its full marked stratum in the local Coxeter reflection completion, with the arithmetic normalization specified in Section~\ref{subsec:local-comp}. Here \emph{full} means that the isotropy of the marked normal branch is retained, including the normal involutions that act trivially on the stratum. The term \emph{ordered} means that the distinguished normal root lines retain their labels. These conventions keep track of the central factors in the groups below.

\begin{theorem}\label{thm:tower}
For each normal lattice $M$ in Table~\ref{tab:tower}, the full orbifold fundamental group of $\mathcal X_M$ is the group in the last column. The isomorphisms respect the normal involutions and the marked ordinary meridians, and are compatible with restriction along the normal flags used below.
\end{theorem}

\begin{table}[ht]
\centering
\caption{The six intermediate strata and their full orbifold groups, listed in proof order.}
\label{tab:tower}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
Stratum & $\dim_{\mathbb C}$ & Normal lattice $M$ & Complement $N=M^\perp$ & Full orbifold group \\
\midrule
$10C$ & $10$ & $3L_1$ (ord.) & $3L_3\perp H$ & $C_2\times2^2.{}^2E_6(2)$ \\
$9B$ & $9$ & $L_2\perp2L_1$ (ord.) & $L_2\perp2L_3\perp H$ & $C_2\times2.\mathrm{Fi}_{22}$ \\
$11A$ & $11$ & $2L_1$ (ord.) & $L_4\perp2L_3\perp H$ & $C_2\times2.\mathbb B$ \\
$10B$ & $10$ & $L_2\perp L_1$ (ord.) & $L_4\perp L_3\perp L_2\perp H$ & $C_2\times\mathrm{Fi}_{23}$ \\
$12$ & $12$ & $L_1$ & $2L_4\perp L_3\perp H$ & $C_2\times\mathbb M$ \\
$11B$ & $11$ & $L_2$ & $2L_4\perp L_2\perp H$ & $(3.\mathrm{Fi}_{24}'):2$ \\
\bottomrule
\end{tabular*}
\par\vspace{3pt}\raggedright\footnotesize \emph{Ord.} denotes ordered root lines. The symbols $\mathbb B$ and $\mathbb M$ denote the Baby Monster and Monster groups.
\end{table}

For the five strata with an $L_1$-factor, quotienting by the full normal isotropy gives the effective groups ${}^2E_6(2)$, $\mathrm{Fi}_{22}$, $\mathbb B$, $\mathrm{Fi}_{23}$, and $\mathbb M$, in table order. The groups $2.\mathbb B$ and $3.\mathrm{Fi}_{24}'$ occur as the derived subgroups of the full $11A$ and $11B$ groups. For $10C$ we use the intermediate quotient by the diagonal product of the three normal involutions. This gives $2^2.{}^2E_6(2)$, whose two central directions will distinguish the restrictions at the next two stages.

\subsection{Outline of the proof}\label{subsec:architecture}\label{subsubsec:shared-mech}\label{subsubsec:seven-stages}

The starting point is the $10C$ stratum with normal lattice $3L_1$. Its relation to the cubic-threefold period space gives a central monodromy representation in $2^2.{}^2E_6(2)$. The $Y_{333}$ presentation supplies the matching upper bound. Keeping all three normal involutions gives the first group in Table~\ref{tab:tower}. We also realize its $27$-dimensional representation on the cohomology of the Fano surface of lines. Restricting this covering to the determinantal-scroll locus yields the $9B$ covering. Fixed-fiber generation and the centralizer index $3{,}510$ identify its effective group with $\mathrm{Fi}_{22}$ and determine the full normal center.

The first gluing step constructs the $11A$ covering from these $10C$ coverings on ordinary mirror tubes. On a commuting double intersection, the normal lattice is $4L_1$. We first compare the two parent actions on the projective six-dimensional unitary space. Their remaining difference is measured successively in the twenty-dimensional radical quotient and the physical normal center. A common Segre degeneration supplies one simultaneous comparison for the nine grid meridians. On a braided double intersection, the source is the established $9B$ stratum. These comparisons satisfy the triple-intersection relations and give the group $C_2\times2.\mathbb B$.

The $10B$ group is obtained by restricting the $11A$ covering along a marked normal flag. The restriction fits into a square with the $9B$ and $10C$ strata, so it preserves the known $9B$ subgroup and the remaining normal involution. The $Y_{532}$ upper bound can therefore have no kernel. This identifies the full $10B$ group with $C_2\times\mathrm{Fi}_{23}$ and provides the braided intersection needed for the next gluing step.

The $12$-ball covering is glued from the $11A$ parent coverings. Its commuting and braided \mbox{intersections} are $10C$ and $10B$, and the mixed triple intersection is $9B$. The result is $C_2\times\mathbb M$. Restricting this covering along $L_1\subset L_2$ gives the $11B$ representation. Its image is nonabelian and detects the center of order three in the derived subgroup of $Y_{442}$, proving that the full group is $(3.\mathrm{Fi}_{24}'):2$. Finally, the $12$-ball coverings glue on the $13$-ball: their commuting and braided intersections are precisely the $11A$ and $11B$ strata.

At each of the three gluing steps, the same two geometric arguments apply. First, finite \'etale \v{C}ech descent reduces the construction near the ordinary mirror divisor to comparisons on double intersections and the cocycle identity on triple intersections. Proposition~\ref{prop:local-descent} reduces the latter to the orthogonal, mixed, and braided normal configurations. Second, Borcherds quasi-pullbacks give positive-weight automorphic forms whose zero support is the full trace arrangement. The relative Hamm--L\^e theorem identifies the fundamental groups of the punctured mirror neighborhoods and the ambient complements. Its $\pi_2$-surjectivity preserves the normal central extensions. Transport of the local completion kernels gives the corresponding comparison on the completed strata. On the $13$-ball, the complement representation factors through $Q_{13}$ and is nontrivial on a product of two ordinary meridians, completing Theorem~\ref{thm:main-bimonster}.

\subsection{Organization of the paper}\label{subsec:org}

Section~\ref{sec:framework} develops restriction, descent and extension of coverings. Sections~\ref{sec:10C}--\ref{sec:11B} determine the groups of Table~\ref{tab:tower} in the order of the arrows in Figure~\ref{fig:mirror-tower}. Section~\ref{sec:13ball} completes the last ascent. Section~\ref{sec:tower-method} describes the common argument, and Section~\ref{sec:outlook} considers the kernels and geometric realizations suggested by the intermediate groups. Appendix~\ref{app:comp} gives the finite calculations in proof order, and Appendix~\ref{app:orth8} compares the two restrictions to the orthogonal eight-ball.

The programs and data for the finite calculations are available in the Eisenstein part of \emph{Complex Hyperbolic Ball Quotients} (CHBQ) at \url{https://github.com/SyrinxQwQ/CHBQ}. Table~\ref{tab:comp-audit} links each calculation to its verification procedure.

\smallskip
\noindent\emph{Use of AI.} This paper was prepared with assistance from GPT~6 Astra in deriving some of the results and writing parts of the verification code.

\section{Reflection completions and extension of coverings}\label{sec:framework}

We first describe the local completed charts. We then construct finite coverings near the ordinary mirror divisor by descent, and extend them to the whole stratum by the Heegner handle theorem. We use the Eisenstein ring $\mathcal{E}=\mathbb{Z}[\omega]$, with $\omega^2+\omega+1=0$, put $\theta=1+2\omega=\omega-\omega^2$, and write $A=3L_4\perp H$ for the Allcock lattice of signature $(13,1)$. Hermitian forms are conjugate-linear in the first variable.

\subsection{Local Coxeter reflection completions and the \'etale branch-tube atlas}\label{subsec:local-comp}

\subsubsection{Root-lattice completions and the \'etale \v{C}ech diagram}\label{subsubsec:cech-diagram}

At any point of the complex hyperbolic $13$-ball $\mathbb{B} = \mathbb{B}(A)$, the positive definite Eisenstein root lattice spanned by the norm-$3$ roots whose mirrors pass through the point decomposes orthogonally into irreducible factors $R = \perp_\alpha L_{r_\alpha}$ with $1 \le r_\alpha \le 4$ \cite{Looijenga2023}. Let $J$ be the group generated by the triflections at the point. In a local uniformization we first divide by $J$, keeping the finite quotient of the point stabilizer by $J$ as a group of chart changes. Looijenga's reflection completion replaces the transverse reflection quotient by $[V/W]$, with $W=\prod_\alpha S_{r_\alpha+1}$ acting in its complex reflection representation $V$ \cite[\S3, Lemmas~4.5 and~4.19]{Looijenga2023}. The discriminant is the image of its reflecting hyperplanes. We suppress the smooth tangential factor. All constructions on this chart are carried along the residual arithmetic identifications, including their action on the branch labels.

Fix a primitive marked positive definite normal lattice $M\subset A$, put $N=M^\perp\cap A$, and let $H_M\le W$ be its normal Coxeter group. A marking specifies an embedding of the labeled normal reflections in $W$. Form the disjoint union of the fixed spaces over these markings, with $W$ acting simultaneously on points and markings. On the component of a chosen embedding this gives $[V^{H_M}/C_W(H_M)]$. In particular, equal factors can be interchanged only if their labels are also interchanged. If $Y$ is the coarse normalization of the stratum and $B_{\mathrm{fr}}\to Y$ its specified arithmetic discriminant-kernel frame, the arithmetic chart is
\[
\operatorname{Norm}\bigl((B_{\mathrm{fr}}\times_Y V^{H_M})_{\mathrm{red}}\bigr).
\]
Use the component selected by the marking, with its stabilizer in $C_W(H_M)$ and all arithmetic returns preserving the marking. These charts define $\mathcal X_M$. In particular, the subgroup $Z(H_M)$, which acts trivially on the fixed locus but nontrivially in its normal directions, remains as the \emph{physical normal inertia}. All trace divisors and local completion kernels are inherited from the ambient completion.

The ordinary branches used below are specified by primitive extensions $M\perp L_1\subset A$, with their closures taken in $\mathcal X_M$. A \emph{noose} is a positive based meridian. The \emph{full source} includes the physical normal inertia and all arithmetic returns: paths whose endpoints are identified by an arithmetic symmetry. A comparison on this source therefore compares the entire orbifold monodromy representation.

In a local chart $[V/W]$ with a distinguished class $\mathcal{R}$ of ordinary reflections (or in $[V^I / C_W(I)]$ when a fixed physical normal band $I$ is retained), the normalization of the ordinary reflection branch locus is the finite morphism
\begin{equation}\label{eq:branch-norm}
\mathscr{D} = \left[\coprod_{s \in \mathcal{R}} V^s \,\Big/\, W\right] \simeq \coprod_{[s]\in\mathcal R/W}\bigl[V^s/C_W(s)\bigr].
\end{equation}
Each $V^s$ is smooth, and the induced map on coarse spaces is finite and generically of degree $1$, hence gives the coarse discriminant normalization. The stack in~\eqref{eq:branch-norm} retains the physical normal involution $s$. With a fixed band $I$, replace $V,W$ by $V^I,C_W(I)$ throughout; the branch stabilizer is then $C_W(I,s)$. Choose small $W$-equivariant reflection tubes $U_s\supset V^s$ from one compatible stratified control system on the ordered label spaces up to four labels. After shrinking, each labeled intersection is a regular neighborhood of its common fixed locus; forgetful and diagonal maps respect these choices. Locally use star-shaped normal slices, and at cusps use the vertical arrangement tubes. This gives the analytic branch-tube atlas
\[
\mathscr{U} = \left[\coprod_{s \in \mathcal{R}} U_s \,\Big/\, W\right] \longrightarrow [V/W].
\]
Pulling $\mathscr{U}$ back along the smooth chart $V \to [V/W]$ produces the disjoint union of open embeddings $\coprod_s U_s \to V$, so this atlas is \'etale and surjective over the union of the chosen tubes. Its $q$-fold \v{C}ech fiber product is therefore
\begin{equation}\label{eq:cech-product}
\mathscr{U}^{[q]} = \left[\coprod_{(s_1, \dots, s_q) \in \mathcal{R}^q} \bigl(U_{s_1} \cap \cdots \cap U_{s_q}\bigr) \,\Big/\, W\right].
\end{equation}
The stabilizer of an ordered tuple $(s_1, \dots, s_q)$ is its simultaneous centralizer in $W$. Choosing a $W$-invariant Hermitian metric on $V$ and writing $V = L \oplus L^\perp$ for $L = V^{s_1} \cap \cdots \cap V^{s_q}$, the radial retraction $(x, y) \mapsto (x, t y)$ ($t \in [0,1]$) is equivariant for the simultaneous stabilizer, respects nested inclusions of fixed subspaces on compatible stratified control tubes, and preserves all physical normal inertia along the zero section. Consequently, comparing finite \'etale coverings on a full overlap component of~\eqref{eq:cech-product} is equivalent to comparing them on its full zero-section source.

For the connected branch-tube atlases used below, choose one parent tube and write $H_i$ for the image of its full orbifold fundamental group in the neighborhood group. Subdividing a loop into chart arcs shows that the fundamental groupoid is generated by $H_i$ and transition arrows between the parent tubes; higher overlaps impose relations. Moving a transition along a path in a connected double overlap changes its based representative by a return in each of the two parent tubes. Thus one representative per component suffices. Marked primitive embedding uniqueness and connected regular foot loci reduce the non-diagonal transitions to the braiding and commuting types. For a primitive chain $i-b-c$, based access fans give the transition words $ib$ and $(ibc)(ib)i$, respectively. Diagonal returns, including arithmetic and frame returns, lie in the full parent source. Thus
\[
\pi_1^{\mathrm{orb}}(U_D)=\langle H_i,b\rangle.
\]
The instances below use $(i,b,c)=(f_1,e_1,d_1)$ or $(f_2,e_2,d_2)$; each physical $f_r$ is already represented by a parent $E_7$ word.

Branch labels in~\eqref{eq:cech-product} are reflections in the completed Coxeter chart. At a special stratum the chosen normalized branch determines the label; the raw Eisenstein root line alone does not determine its type. In a symmetric-group factor, repeated labels are diagonal, and distinct labels are commuting or braiding according as their product has order $2$ or $3$. On a diagonal overlap use the identity of the repeated parent covering. To express this convention in a local trivialization, write $q(a)$ for the completed Coxeter value of a local arrow $a$. For example, a cube $\sigma^3$ can have trivial arithmetic endpoint and $q(\sigma^3)=s\ne1$. If $a:j\to j$ preserves the label, $q(a)\in C_W(j)$. In terms of its transport $E(a)$ on the induced torsor the diagonal identification reads
\begin{equation}\label{eq:diag-compare}
\tau_a=\rho_j(q(a))^{-1}E(a).
\end{equation}
On changing charts both identifications are transported by the full parent groupoid, including its arithmetic returns. Thus~\eqref{eq:diag-compare} is the local expression for a single identity comparison. In particular, comparisons on repeated slots compose strictly.

The two rank-two completed normal types and their chamber galleries are shown in Figure~\ref{fig:rank-two-galleries}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.45pt,
  every node/.style={font=\small,inner sep=1.5pt},
  gallery/.style={densely dashed,line width=.55pt,-{Stealth[length=3.5pt,width=3pt]}},
  chamber/.style={circle,fill=white,draw=black,inner sep=0pt,minimum size=3.7pt}]
\begin{scope}[xshift=-3.3cm]
\draw (0,-1.7)--(0,1.7) node[above] {$H_i$};
\draw (-1.7,0)--(1.7,0) node[right] {$H_j$};
\coordinate (a) at (1.12,1.12);
\coordinate (ia) at (-1.12,1.12);
\coordinate (ja) at (1.12,-1.12);
\coordinate (wa) at (-1.12,-1.12);
\draw[gallery] (a)--node[above,pos=.30] {$\sigma_i$}(ia);
\draw[gallery] (ia)--node[left,pos=.30] {$\sigma_j$}(wa);
\draw[gallery] (a)--node[right,pos=.30] {$\sigma_j$}(ja);
\draw[gallery] (ja)--node[below,pos=.30] {$\sigma_i$}(wa);
\node[chamber,label=above right:{$a$}] at (a) {};
\node[chamber] at (ia) {};
\node[chamber] at (ja) {};
\node[chamber,label=below left:{$ija$}] at (wa) {};
\node at (0,-2.28) {$A_1\times A_1$};
\end{scope}
\begin{scope}[xshift=3.3cm]
\draw (0.96000,-1.66277)--(-0.96000,1.66277) node[above left] {$H_j$};
\draw (-0.96000,-1.66277)--(0.96000,1.66277) node[above right] {$H_k$};
\draw (-1.92000,-0.00000)--(1.92000,0.00000) node[right] {$H_{jkj}$};
\coordinate (a) at (0.00000,1.40000);
\coordinate (ja) at (-1.21244,0.70000);
\coordinate (jka) at (-1.21244,-0.70000);
\coordinate (wa) at (-0.00000,-1.40000);
\coordinate (ka) at (1.21244,0.70000);
\coordinate (kja) at (1.21244,-0.70000);
\draw[gallery] (a)--node[above left,pos=.30] {$\sigma_j$}(ja);
\draw[gallery] (ja)--node[left,pos=.30] {$\sigma_k$}(jka);
\draw[gallery] (jka)--node[below left,pos=.30] {$\sigma_j$}(wa);
\draw[gallery] (a)--node[above right,pos=.30] {$\sigma_k$}(ka);
\draw[gallery] (ka)--node[right,pos=.30] {$\sigma_j$}(kja);
\draw[gallery] (kja)--node[below right,pos=.30] {$\sigma_k$}(wa);
\node[chamber,label=above:{$a$}] at (a) {};
\node[chamber] at (ja) {};
\node[chamber] at (jka) {};
\node[chamber,label=below:{$w_0a$}] at (wa) {};
\node[chamber] at (ka) {};
\node[chamber] at (kja) {};
\node at (0,-2.28) {$A_2$};
\end{scope}
\end{tikzpicture}
\caption{Rank-two completed normal arrangements and their chamber galleries. Solid lines are real mirror slices; dashed polygons join chamber orbit points $wa$. From $wa$, an edge labelled $\sigma_s$ crosses $wH_s$ and ends at $wsa$; it records a positive half-meridian in the complexified normal line. The two routes from $a$ to the opposite chamber represent the two sides of $\sigma_i\sigma_j=\sigma_j\sigma_i$ on the left and $\sigma_j\sigma_k\sigma_j=\sigma_k\sigma_j\sigma_k$ on the right. The third $A_2$ mirror belongs to $jkj$, so the mirrors form a dependent $S_3$-configuration. This is the chamber form of the local braid model in \cite[Fig.~1.1]{AllcockBasak2016}.}
\label{fig:rank-two-galleries}
\end{figure}

\subsubsection{Vector frames, ordered root-line frames, and local sign descent}\label{subsubsec:sign-descent}

For an ordered stratum we take its normalization with the labels attached. Equivalently, normalize the incidence space of a point together with its ordered normal root lines. Its arithmetic model is the quotient by the stabilizer of the chosen ordered tuple. Indeed, the finite map from this normal quotient has degree one over the open part where the specified incidence has constant type. Forgetting the order can identify several points of this normalization. With the order fixed, the remaining ambiguity of a signed frame of $k$ lines is $C_2^k/\langle(-1,\ldots,-1)\rangle$, the denominator accounting for the projective scalar. The following lemma describes the coarse quotient of that frame. We track the physical inertia separately on the completed chart.

\begin{lemma}\label{lem:invariants-norm}
Let $Y$ be a normal complex analytic space, let $B_{\mathrm{fr}} \to Y$ be a finite Galois morphism with finite deck group $\mathcal{A}$ so that $B_{\mathrm{fr}}/\mathcal{A} = Y$, and let $V^J \to Y$ be a finite morphism from a smooth fixed locus $V^J$. Then
\begin{equation}\label{eq:norm-quotient}
\operatorname{Norm}\bigl((B_{\mathrm{fr}} \times_Y V^J)_{\mathrm{red}}\bigr) \big/ \mathcal{A} \simeq V^J.
\end{equation}
The quotient here is the coarse analytic quotient. If a single irreducible branch is chosen on the left-hand side, its full $\mathcal A$-orbit must be retained; its coarse quotient is that branch modulo its branch stabilizer.
\end{lemma}

\begin{proof}
Working locally over affine (or Stein) charts and decomposing into irreducible $\mathcal{A}$-orbits, taking $\mathcal{A}$-invariants in characteristic zero is exact and commutes with base change and reduction. The invariant ring of a normal finite algebra over $\mathcal{O}_{V^J}$ is normal, finite over $\mathcal{O}_{V^J}$, and has the same total ring of fractions as $\mathcal{O}_{V^J}$ (since $B_{\mathrm{fr}}/\mathcal{A} = Y$). It therefore coincides with the integral closure $\mathcal{O}_{V^J}$.
\end{proof}

Passing from the stack quotient by $\mathcal{A}$ to the space quotient in~\eqref{eq:norm-quotient} requires filling the divisor-level sign inertia while keeping the physical normal band $J$ intact. In a local $B_3$ diagram generated by a chosen normal reflection $a$ and an adjacent positive ordinary meridian $b$, set
\begin{equation}\label{eq:sign-halfloop}
v = b a^2 b.
\end{equation}
Direct computation in $B_3$ gives $[a, v] = 1$, $(ab)^3 = a^2 v$, and hence the full long-trace loop satisfies
\[
M_{\mathrm{long}} = (ab)^6 a^{-3} = a v^2.
\]
Under the initial normal gerbe relation $M_{\mathrm{long}} = a$, we obtain $v^2 = 1$, whereas in the completed Coxeter group ($a^2 = b^2 = 1$) we have $q(v) = b a^2 b = b^2 = 1$. Thus $v$ realizes a concrete sign half-loop acting purely on the vector-frame factor while leaving the physical normal $a$ unchanged. On the smooth fixed locus $V^J$, Zariski--Nagata purity makes the residual finite frame cover \'etale once the codimension-$1$ sign inertias have been filled. It is therefore trivial over a small contractible ball, so these divisor relations also account for the frame kernels in higher codimension.

\subsubsection{Transverse normalizers of arithmetic slices}\label{subsubsec:transverse-norm}

We first compute the coarse normalization without labels. For a marked slice we use the same construction on the incidence space, restricting the normalizer to the elements preserving the chosen labels.

\begin{lemma}\label{lem:transverse-norm}
Let a finite complex reflection group $J$ act linearly on a vector space $T$, let $H \le J$ be the exact pointwise stabilizer of a generic point of a fixed subspace $L = T^H$, and let $Y$ be the normalization of the image of $L$ in $T/J$. Then the natural finite morphism
\[
L / \bigl(N_J(H)/H\bigr) \longrightarrow T/J
\]
has generic degree $1$ onto its image and therefore identifies $L/(N_J(H)/H)$ with $Y$. In particular, whenever the local arithmetic group on the unmarked slice realizes the full transverse normalizer quotient $N_J(H)/H$, the coarse base map $B \to Y$ is the identity and $\operatorname{Norm}(B \times_Y V^{H_M}) = V^{H_M}$.
\end{lemma}

\begin{proof}
Any element $g \in J$ carrying a generic point $x \in L$ into $L$ conjugates its exact stabilizer $H$ to the stabilizer of $g(x)$, which equals $H$ for generic $x$; hence $g \in N_J(H)$. Thus the induced finite map from the normal quotient $L/(N_J(H)/H)$ onto the image of $L$ in $T/J$ has generic degree $1$ and is its normalization $Y$. Identifying the complex reflection discriminant locally with the Coxeter discriminant yields the final assertion.
\end{proof}
For an ordered incidence, take the disjoint union of the translates of the labeled $L$ in the proof. Its quotient is the chosen copy modulo the stabilizer of that labeling. Thus the degree-one argument applies to the ordered incidence with its own stabilizer. In the completed chart a flag $H_0\subset H_1$ of marked normal groups gives the two inclusions
\[
 V^{H_1}\subset V^{H_0},\qquad C_W(H_1)\subset C_W(H_0).
\]
They are equivariant for the returns of the same arithmetic flag. On the framed charts one first forgets the extra labels on the common regular locus and then normalizes the selected branches. The resulting maps compose by inclusion, since the forgetful maps already compose on the dense labeled locus.

The rank-$4$ factor $L_4$ gives the following transverse normalizers, used in Sections~\ref{sec:11A}, \ref{sec:10B}, and~\ref{sec:11B}. The lattice $L_4$ contains $240$ roots and $40$ root lines; the reflection group generated by its triflections acts on the $40$ root lines with order $25{,}920$ and has scalar kernel $\mu_6$, giving $|U(L_4)| = 155{,}520$ (the Shephard--Todd group $G_{32}$).
\begin{itemize}
\item The $90$ copies of $L_2 \subset L_4$ form a single $U(L_4)$-orbit with stabilizer order $1{,}728$ and pointwise kernel order $24$ ($G_4$), so the full transverse normalizer quotient for $L_2 \subset L_4$ has order $1{,}728 / 24 = 72$ (the Shephard--Todd group $G_5$, generated by $16$ reflections, with basic invariant degrees $6$ and $12$).
\item The $40$ copies of $L_1 \subset L_4$ form a single $U(L_4)$-orbit with stabilizer order $3{,}888$ and pointwise kernel order $3$, so the full transverse normalizer quotient for $L_1 \subset L_4$ has order $155{,}520 / (40 \cdot 3) = 1{,}296$ (equal to $|U(L_3)|$, generated by $33$ reflections, with discriminant-kernel index $2$ of order $648$).
\end{itemize}
For a chain basis of $L_4$ with triflections $R_1, R_2, R_3, R_4$, the Coxeter product $P = R_1 R_2 R_3 R_4$ satisfies
\begin{equation}\label{eq:L4-coxeter-power}
P^{5}|_{L_4} = -\omega^2 I, \qquad P^{10}|_{L_4} = \omega I, \qquad P^{15}|_{L_4} = -I,
\end{equation}
while its image in the completed Coxeter group $S_5$ is a $5$-cycle, so $P^{10}$ has trivial Coxeter value. These are normalizers on the ordered root-line base. The local root group acts trivially on its orthogonal complement and realizes this full action. On vector frames, normal triflections account for the $\mu_3$ phases with their completed normal values retained. Filling the relative sign returns~\eqref{eq:sign-halfloop} then identifies the same coarse base by Lemma~\ref{lem:invariants-norm}. Physical normal inertia and the residual arithmetic action are retained throughout. Each physical normal reflection has odd discriminant parity.

\paragraph{Marked primitive flags.}\label{par:marked-primitive-flags}
For $K=\perp_{r=1}^4 k_rL_r$, put
\[
\psi(K)=\left\lceil\frac{\max(k_1-k_2,0)}2\right\rceil+k_2+k_3+k_4.
\]
If $\psi(K)\le m$, any isometry between two primitive marked copies of $K$ in $mL_4\perp H$ extends to a unitary isometry \cite[Lemma~5.4]{Looijenga2023}. We recall the marked argument. The real discriminant lengths are $\ell_2=2k_2$ and $\ell_3=k_1+k_3$, and
\[
8m+4-2\sum r k_r>2+\max(2k_2,k_1+k_3).
\]
The complement is indefinite, so Nikulin's criterion \cite[Proposition~5.2]{Looijenga2023} gives an isometry of the underlying real lattices agreeing with the entire prescribed marking. In a standard $L_4$ chain $d_1,d_2,d_3,d_4$, complete an $L_3$ by its missing end root, or complete $\mathcal E d_1\perp\langle d_3,d_4\rangle\cong L_1\perp L_2$ by the connecting root $d_2$. Transport that root by the real isometry. Its pairings with every marked $v$ and $\omega v$ determine the required Hermitian pairings, so the enlarged block is $L_4$. Its real lattice is unimodular $E_8$, hence it splits off, leaving $(m-1)L_4\perp H$ \cite[Lemma~2.6]{Basak2007}. For a sum of only $L_1$'s or only $L_2$'s, first extend one factor to $L_2$ or $L_3$, respectively; the new factor and the remaining factors have coprime discriminants, so their sum stays primitive. Induction proves the assertion. If the markings agree on a primitive $M$, the resulting isometry fixes $M$ pointwise and acts trivially on the discriminant of $M^\perp$.

The normal flags to which we apply embedding uniqueness satisfy $\psi\le3$. Primitivity is checked for their completed labels. For at most five orthogonal $L_1$'s, every nonzero isotropic ternary glue vector has support three and creates an $L_3$; its $S_4$ cannot contain three distinct commuting transpositions. The strict full-rank root extensions of $L_1\perp L_3$ and $2L_2$ are $L_4$, whose $S_5$ cannot contain $S_2\times S_4$ or $S_3^2$. Thus these saturations cannot represent the distinct completed flags being compared. Repeated labels use~\eqref{eq:diag-compare}, and the special branches retain their prescribed local completion values.

\subsection{Descent of finite coverings}\label{subsec:local-descent}

\subsubsection{Pair comparisons and mixed triples}\label{subsubsec:pair-calib}

Suppose we are given a finite target group $G$, a fixed external normal band $I \le Z(G)$ (possibly trivial), and an already-established finite covering $\widehat{T} \to T$ over the completed ordinary reflection branch $T$ with monodromy group $H_i = C_G(i)$ (retaining $I$ and the ordinary physical involution $i$). Inducing to $G$ produces a $G$-torsor
\[
E_i = G \times_{H_i} \widehat{T}
\]
on the \'etale branch-tube atlas $\mathscr{U}$ of~\eqref{eq:cech-product}. The reduction to $H_i$ recovers $\widehat T$. The induced torsor may be disconnected, and its $G$-equivariant automorphisms over a connected source are controlled by the centralizer $C_G(\operatorname{im})$ of the full monodromy image of that source.

There is a common choice of parity for all these torsors. Both groups in the dichotomy of \cite[Theorem~1.1]{AllcockBasak2025} have a quotient of order two. The positive meridians are conjugate and generate, so every one maps to the nonidentity element. Locally this character is Coxeter sign and extends across the reflection completion. Pull it back to each marked stratum. On its ordinary meridians and physical axes it agrees with the parity of the corresponding target, hence on the full parent group by the generators identified below. Whenever we use even comparisons we identify the two induced double covers with this one cover and take comparisons over that identification.

Given $G$-torsor isomorphisms $\phi_{ij} : E_j \to E_i$ on the double overlaps of $\mathscr{U}^{[2]}$ satisfying $\phi_{ji} = \phi_{ij}^{-1}$, define the triple cocycle on $\mathscr{U}^{[3]}$ by
\[
d_{ijk} = \phi_{ij}\phi_{jk}\phi_{ki}.
\]
On any quadruple pullback in $\mathscr{U}^{[4]}$, pure cancellation of compositions and inverses gives the four-face cocycle identity
\begin{equation}\label{eq:four-face}
d_{ijk}\, d_{ikl} = \bigl(\phi_{ij} d_{jkl} \phi_{ji}\bigr) d_{ijl}.
\end{equation}
Cyclically changing the first fiber gives $d_{jki}=\phi_{ji}d_{ijk}\phi_{ij}$. We use this identity when repeating a triple argument with another first label; the pair comparisons transport the physical axes to the same fiber.

On a commuting double overlap $(i,j)$, let $\tau$ be the slot swap, so $\tau^2=\operatorname{id}$. If the full-source comparison is unique up to $C_G(\operatorname{im}H_{ij})=I\langle i,j\rangle$, its norm defect
\[
d=\phi\,\tau^*\phi
\]
is constant on the connected ordered-pair groupoid: the physical axes trivialize this centralizer local system. The identity $\phi(\tau^*d)\phi^{-1}=d$ gives $d\in I\langle ij\rangle$. The $I$-component is settled in each application. Once it vanishes, the remaining defect is $1$ or $ij$; in the latter case replacing $\phi$ by $i\phi$ multiplies the defect by $i\tau(i)=ij$ and makes it trivial. The resulting inverse-symmetric comparison is unique up to $I\langle ij\rangle$.

On a braided double overlap $W=\langle j,k\rangle\cong S_3$, let $\Pi_W$ be its full ordered tangential source group. Suppose the full parent restrictions arise from the same homomorphism $\rho_W:\Pi_W\to C_G(W)$ and that $N_G(W)=W\times C_G(W)$. On the geometric side, retain the full normal $W$-inertia on the normalized $W$-stratum and its normal disk bundle. An arrow induces an automorphism of this marked inertia. Since $\operatorname{Aut}(W)=\operatorname{Inn}(W)$ and $Z(W)=1$, there is a unique $w\in W$ inducing it; after removing $w$, the remaining arrow $p$ fixes $W$ pointwise and belongs to the full ordered tangential source $\Pi_W$. This unique decomposition respects composition and has trivial intersection between its two factors. Consequently, the homomorphism $(w,p) \mapsto w \rho_W(p)$ constructs a single $G$-torsor $F_W$ over the $W$-stratum and its normal disk bundle, together with natural restriction isomorphisms $\alpha_{W,j} : F_W \to E_j$ for the three reflections in $W$. Defining every braided edge comparison by
\begin{equation}\label{eq:braided-edge}
\phi_{jk} = \alpha_{W,j}\alpha_{W,k}^{-1}
\end{equation}
ensures automatically that $d_{jkl} = 1$ on every dependent $S_3$-triangle $(j, k, jkj)$.

On a mixed triple $(i; j, k)$ with $i$ commuting with $W = \langle j, k \rangle$, transporting the $k$-inertia of $F_W$ across $\phi_{ij}$ into the $i$-parent fiber produces an involution $k'$ centralizing the mixed tangential source $P$ with $jk'$ of order $3$, inherited from the faithful normal $W$-action on $F_W$. If $C_G(P)\subset I\langle i\rangle\times W$, write $k'=zt$ with $z\in I\langle i\rangle$ and $t\in W$. Since $k'$ is an involution, $t$ is the identity or a transposition. Exact order $3$ of $jk'$ excludes $t=1,j$; for the two remaining transpositions, $1=(jk')^3=z$, so $k'=k$ or $jkj$. Multiplying $\phi_{ij}$ by $ij$ swaps $k$ and $jkj$, selecting the unique comparison (modulo $I$) matching the actual $k$-inertia. This choice is made once on the connected ordered-pair component. Indeed, whenever two primitive mixed enhancements fixing $(I, i, j)$ are arithmetically equivalent by Looijenga's marked primitive embedding theorem \cite[Lemma~5.4]{Looijenga2023}, connecting their regular common feet inside the ball complement and adjusting the completed flag in the target $L_2$-chart by the returns $\sigma_j^3, \sigma_k^3$ (which have trivial arithmetic endpoints while their Coxeter values generate $W$) transports the calibration equation by naturality of the full pair comparison and $F_W$; hence the mixed calibration is independent of the chosen representative and path.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[line width=.45pt,font=\small,>=Stealth]
  \node (w) at (-3.3,0) {$F_W$};
  \node (j) at (0,1.22) {$E_j$};
  \node (k) at (0,-1.22) {$E_k$};
  \node (i) at (3.3,0) {$E_i$};
  \draw[->] (w) -- node[above=2pt] {$\alpha_{W,j}$} (j);
  \draw[->] (w) -- node[below=2pt] {$\alpha_{W,k}$} (k);
  \draw[->] (j) -- node[above=2pt] {$\phi_{ij}$} (i);
  \draw[->] (k) -- node[below=2pt] {$\phi_{ik}$} (i);
  \draw[->] (k) -- node[right=2pt] {$\phi_{jk}$} (j);
\end{tikzpicture}
\caption{Comparisons on a mixed triple. The upper and lower paths give $A_j$ and $A_k$. The left triangle commutes by~\eqref{eq:braided-edge}. The right triangle has defect $d_{ijk}=A_jA_k^{-1}$ on $E_i$.}
\label{fig:mixed-triple}
\end{figure}

Put $A_j=\phi_{ij}\alpha_{W,j}$ and $A_k=\phi_{ik}\alpha_{W,k}$ as in Figure~\ref{fig:mixed-triple}. The calibration of $A_j$, and its transport under the interchange of $j,k$ in the same marked enhancement, show that both maps identify the two normal involutions of $W$. Thus $d_{ijk}=A_jA_k^{-1}$ centralizes both $W$ and the mixed tangential image $P$. Since $Z(W)=1$, the bound above gives $d_{ijk}\in I\langle i\rangle$, hence $d_{ijk}^2=1$. In the same completed $S_3$-chart put $l=jkj$. Conjugation by $jk$ cyclically permutes $j,k,l$ and fixes $I\langle i\rangle$. Equivariance of the already-defined full-overlap morphisms therefore identifies $d_{ijk},d_{ikl},d_{ilj}$ with the same $d$. Inverse symmetry gives $d_{ijl}=d^{-1}$, while~\eqref{eq:braided-edge} gives $d_{jkl}=1$. The four-face identity~\eqref{eq:four-face} yields $d^2=d^{-1}$, hence $d^3=1$. Together with $d^2=1$, this proves $d=1$ on the mixed triple.

\subsubsection{The triple cocycle condition}\label{subsubsec:local-descent-prop}

Once the low-type triple components ($S_2^3$, $S_2 \times S_3$, and dependent $S_3$) are compatible, all higher Coxeter label types follow uniformly from the geometry of the completed atlas~\eqref{eq:cech-product}.

\begin{proposition}[Local triple-cocycle descent]\label{prop:local-descent}
Let $U$ be a compatible completed neighborhood of the~ordinary mirror divisor on a reflection-completion stratum $\mathcal{X}_M$ with fixed external normal band~$I$ (possibly trivial), and let $E_i$ be finite \'etale $G$-torsors on the branch-tube atlas $\mathscr{U}$ equipped with inverse-symmetric pair comparisons $\phi_{ij} : E_j \to E_i$ on all commuting, braided, and diagonal components of $\mathscr{U}^{[2]}$. Assume:
\begin{enumerate}
\item every braided comparison is defined by~\eqref{eq:braided-edge} from a single $S_3$ partial cover $F_W$, so $d_{jkl} = 1$ on every dependent $S_3$-triangle;
\item diagonal comparisons satisfy~\eqref{eq:diag-compare};
\item $d_{ijk} = 1$ on every primitive orthogonal triple ($S_2^3$) and every primitive mixed triple ($S_2 \times S_3$); and
\item every completed $S_4$-chain component admits a primitive external ordinary extension $M + L_3 \hookrightarrow M + L_3 + L_1$ (with the fixed normal lattice $M$ preserved).
\end{enumerate}
Then $d_{ijk} = 1$ on every component of $\mathscr{U}^{[3]}$, and by effective descent for finite \'etale coverings the torsors $E_i$ glue to a global $G$-torsor $E_U$ on $U$ whose restriction to each parent tube is the induced torsor $E_i$ with its specified parent reduction.
\end{proposition}

\begin{proof}
Any triple of distinct transpositions in a product of symmetric groups generates a support graph of one of five types: three disjoint edges ($S_2^3$), a disjoint edge and a path of length $2$ ($S_2 \times S_3$), a triangle ($S_3$), a path of length $3$ ($S_4$-chain), or a $3$-star ($S_4$-star). Triples with repeated labels are already compatible by~\eqref{eq:diag-compare} and equivariance of the full parent representations.

The first three distinct-label types are compatible by assumptions~(1) and~(3). Next consider a completed $S_4$-chain $s = (12)$, $t = (23)$, $u = (34)$. Note that any fixed external normal reflection in $I$ lies outside this $S_4$-factor (if an ambient $S_5$-factor already contains a fixed external transposition, its ordinary centralizer is at most $S_3$). By assumption~(4), we may extend primitively by an external ordinary reflection $l$ commuting with $S_4$ (the marked embeddings $M+L_3+L_1$ used below all satisfy the bound in \cite[Lemma~5.4]{Looijenga2023}). Their regular ball strata are connected, so the given flag can be transported to this ordinary extension while preserving its old labels. In this local $S_4 \times S_2$ completion chart, take coordinates
\[
V = \{z_1 + z_2 + z_3 + z_4 = 0\} \times \mathbb{C}_w,
\]
where $S_4$ permutes $z_1, \dots, z_4$ and $l$ sends $w \mapsto -w$, carrying any fixed external factors along unchanged. Pull back the parent torsors and pair comparisons to a single connected open ball $U_0 \subset V$ around the origin. By~\eqref{eq:cech-product}, the four-label component over $U_0$ is simply $U_0$ tagged with $(s, t, u, l)$, and each face map is $\operatorname{id}_{U_0}$ forgetting one label. The other three faces of this $4$-tuple contain the following curves inside the same label component (for $a \neq 0$):
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}L{.13\linewidth}Y L{.31\linewidth}@{}}
\toprule
Face & Curve approaching the origin ($a \neq 0$) & Exact stabilizer at $a \neq 0$ \\
\midrule
$(s, t, l)$ & $(a, a, a, -3a; 0)$ & $S_3 \times S_2$ \\
$(s, u, l)$ & $(a, a, -a, -a; 0)$ & $S_2^3$ \\
$(t, u, l)$ & $(-3a, a, a, a; 0)$ & $S_3 \times S_2$ \\
\bottomrule
\end{tabularx}
\end{center}
At every nonzero point on these three curves, the corresponding face defect vanishes by assumption~(3). Because the pulled-back torsors and comparisons are finite \'etale over the connected ball $U_0$, the equalizer of two finite \'etale morphisms is both open and closed in $U_0$; hence all three face defects vanish identically on $U_0$, including at the origin. The four-face identity~\eqref{eq:four-face} then forces $d_{stu} = 1$ on $U_0$, establishing compatibility on all $S_4$-chains.

For an $S_4$-star $\{(12), (13), (14)\}$, adjoin the fourth transposition $(23)$ inside the same $S_4$ chart (note that $\{(12),(13),(14)\}$ already generates $S_4$, so the triple and quadruple overlaps share the same fixed locus $V^{S_4}$). The remaining three faces consist of two $S_4$-chains and one dependent $S_3$-triangle, all already compatible; hence~\eqref{eq:four-face} forces the star face to be compatible.

Finally, at a deeper $S_5$-vertex, include the edges fixed by the external marking in the support graph of the triple. Assigning distinct constants to the connected components and subtracting their mean over the five vertices produces a curve inside the same label component approaching the $S_5$-vertex from one of the lower exact-stabilizer types already treated (for instance, an $S_4$-face approaches an $S_5$-vertex along $(a, a, a, a, -4a)$). Clopenness of finite \'etale equalizers again extends compatibility to the $S_5$-vertex. On smooth finite-quotient charts, removing any residual strata of complex codimension at least $2$ preserves the fundamental group of the uniformizing ball and extends finite \'etale coverings uniquely together with the residual finite arithmetic action. Thus the \v{C}ech cocycle condition holds on all of $\mathscr{U}^{[3]}$, and effective descent for finite \'etale coverings yields the desired $G$-torsor $E_U$ on $U$.
\end{proof}

Figure~\ref{fig:bimonster-local-descent} displays the support graphs and the four-face reductions used in the proof.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\footnotesize,line width=.45pt,
  point/.style={circle,fill=black,minimum size=3.2pt,inner sep=0pt},
  labelpoint/.style={circle,draw,fill=white,minimum size=4.1pt,inner sep=0pt},
  textlabel/.style={inner sep=1pt,fill=white}]
\begin{scope}[shift={(-5.8,4.05)}]
\foreach \yy/\a/\b in {.48/1/2,0/3/4,-.48/5/6}{
  \draw (-.55,\yy)--(.55,\yy);
  \node[point] at (-.55,\yy) {};
  \node[point] at (.55,\yy) {};
  \node[left=3pt,inner sep=0pt] at (-.55,\yy) {$\a$};
  \node[right=3pt,inner sep=0pt] at (.55,\yy) {$\b$};
}
\node at (0,-1.08) {$S_2^3$};
\end{scope}
\begin{scope}[shift={(-2.9,4.05)}]
\draw (-.8,.35)--(0,.35)--(.8,.35);
\draw (-.45,-.42)--(.45,-.42);
\foreach \xx/\yy/\a in {-.8/.35/1,0/.35/2,.8/.35/3,-.45/-.42/4,.45/-.42/5}{
  \node[point] at (\xx,\yy) {};
  \node[above=3pt,inner sep=0pt] at (\xx,\yy) {$\a$};
}
\node at (0,-1.08) {$S_2\times S_3$};
\end{scope}
\begin{scope}[shift={(0,4.05)}]
\coordinate (v1) at (0,.68);
\coordinate (v2) at (-.64,-.43);
\coordinate (v3) at (.64,-.43);
\draw (v1)--(v2)--(v3)--cycle;
\foreach \a in {1,2,3} {\node[point] at (v\a) {};}
\node[above=3pt,inner sep=0pt] at (v1) {$1$};
\node[below left=2pt,inner sep=0pt] at (v2) {$2$};
\node[below right=2pt,inner sep=0pt] at (v3) {$3$};
\node at (0,-1.08) {$S_3$};
\end{scope}
\begin{scope}[shift={(2.9,4.05)}]
\draw (-1.02,0)--(-.34,0)--(.34,0)--(1.02,0);
\foreach \xx/\a in {-1.02/1,-.34/2,.34/3,1.02/4}{
  \node[point] at (\xx,0) {};
  \node[above=3pt,inner sep=0pt] at (\xx,0) {$\a$};
}
\node at (0,-1.08) {$S_4$};
\end{scope}
\begin{scope}[shift={(5.8,4.05)}]
\coordinate (v1) at (0,0);
\coordinate (v2) at (-.76,.5);
\coordinate (v3) at (.76,.5);
\coordinate (v4) at (0,-.72);
\foreach \a in {2,3,4} {\draw (v1)--(v\a);}
\foreach \a in {1,2,3,4} {\node[point] at (v\a) {};}
\node[above=3pt,inner sep=0pt] at (v1) {$1$};
\node[above left=2pt,inner sep=0pt] at (v2) {$2$};
\node[above right=2pt,inner sep=0pt] at (v3) {$3$};
\node[right=3pt,inner sep=0pt] at (v4) {$4$};
\node at (0,-1.08) {$S_4$};
\end{scope}
\foreach \xshift/\slabel/\tlabel/\ulabel/\llabel in {
 -3.35/(12)/(23)/(34)/\ell,
  3.35/(12)/(13)/(14)/(23)}{
  \begin{scope}[shift={(\xshift,0)}]
  \coordinate (s) at (-1.2,0);
  \coordinate (t) at (1.2,0);
  \coordinate (u) at (0,2.07846);
  \coordinate (l0) at (0,-2.07846);
  \coordinate (l1) at (-2.4,2.07846);
  \coordinate (l2) at (2.4,2.07846);
  \draw (s)--(l0)--(t);
  \draw (s)--(l1)--(u);
  \draw (u)--(l2)--(t);
  \draw[line width=.9pt] (s)--(t)--(u)--cycle;
  \foreach \v in {s,t,u,l0,l1,l2} {\node[labelpoint] at (\v) {};}
  \node[textlabel,left=3pt] at (s) {$\slabel$};
  \node[textlabel,right=3pt] at (t) {$\tlabel$};
  \node[textlabel,above=3pt] at (u) {$\ulabel$};
  \node[textlabel,below=3pt] at (l0) {$\llabel$};
  \node[textlabel,above left=2pt] at (l1) {$\llabel$};
  \node[textlabel,above right=2pt] at (l2) {$\llabel$};
  \node at (0,.69282) {$d$};
  \node at (0,-.69282) {$1$};
  \node at (-1.2,1.38564) {$1$};
  \node at (1.2,1.38564) {$1$};
  \end{scope}
}
\end{tikzpicture}
\caption{The support graphs and four-face reductions in Proposition~\ref{prop:local-descent}. Above, vertices are permutation letters and edges are the three transpositions; the generated groups are indicated below. Below, vertices are instead reflection labels on a quadruple \v{C}ech pullback, displayed as an unfolded tetrahedron. The three copies of its fourth vertex are identified. The heavy central triangle carries the defect $d$ to be determined; the other faces have defect $1$. On the left, $\ell$ commutes with the $S_4$ generated by $(12),(23),(34)$; the outer faces are compatible by continuation from mixed, orthogonal and mixed exact-stabilizer loci. On the right, adjoining $(23)$ gives one dependent $S_3$ face and two already-treated $S_4$-chain faces. The four-face identity~\eqref{eq:four-face} therefore forces $d=1$ in each central face.}
\label{fig:bimonster-local-descent}
\end{figure}

\subsection{Borcherds quasi-pullbacks and the Heegner handle theorem}\label{subsec:heegner-handle}

\subsubsection{Partial toroidal cusp resolution and subanalytic tube isotopy}\label{subsubsec:toroidal-isotopy}

Let $X$ be a neat arithmetic ball quotient of complex dimension $d$ (obtained by passing to a normal neat finite-index subgroup of the arithmetic group), let $X^*$ be its Baily--Borel compactification, and let $Z \subset X$ be a Heegner arrangement that is the zero support of a positive-weight automorphic form. Raising this form to a suitable positive power to kill any finite character produces an effective ample Cartier divisor $E$ on $X^*$ with $\operatorname{Supp}(E) \cap X = Z$.

Let $\pi : \widehat{X} \to X^*$ be the partial toroidal resolution that resolves \emph{only} the cusps of $X^*$ lying in $\operatorname{Supp}(E)$, leaving the finite set $S$ of untouched cusps unresolved \cite{Looijenga2003}. Each exceptional boundary divisor $A_p$ over a resolved cusp is an abelian variety of complex dimension $d - 1$ with anti-ample normal bundle $N_p = N_{A_p/\widehat{X}}$ \cite[\S4]{Looijenga2003}. Writing
\[
\pi^* E = \widehat{E} + \sum_p a_p A_p \qquad (a_p > 0),
\]
relative ampleness of $-\sum_p A_p$ implies that for sufficiently large $m$ (chosen with $m a_p > 1$), the divisor $m \pi^* E - \sum_p A_p$ is ample and effective on $\widehat{X}$ with support precisely
\[
D^* = \operatorname{Supp}(\widehat{E}) \cup \bigcup_p A_p,
\]
which is disjoint from $S$. Restricting to each boundary abelian variety $A_p$ yields
\[
\mathcal{O}_{\widehat{X}}(\widehat{E})\big|_{A_p} \cong N_p^{-a_p},
\]
which is ample on $A_p$; hence the cusp trace $Z_p = \widehat{E} \cap A_p$ supports an effective ample Cartier divisor in $A_p$. In a sufficiently deep cusp chart, the root mirrors are vertical preimages of abelian hyperplane translates, so the punctured cusp piece of $\widehat{X} \setminus D^*$ is a punctured normal disk bundle over $A_p \setminus Z_p$.

To match the hyperplane-norm neighborhood used in the Hamm--L\^e handle theorem with compatible stratified arrangement tubes and cusp normal-disk tubes inside the actual complement, we use the following subanalytic isotopy lemma.

\begin{lemma}\label{lem:subanalytic-isotopy}
\tightspacing Let $D^* \subset \widehat{X}$ be a compact subanalytic subset, and let $f, g : W \to [0, \infty)$ be two $C^2$ subanalytic functions on a neighborhood $W$ of $D^*$ with common zero locus $f^{-1}(0) = g^{-1}(0) = D^*$. After restricting to a relatively compact neighborhood of $D^*$ with closure in $W$, the adjacent punctured neighborhoods $\{0 < f < \varepsilon\}$ and $\{0 < g < \delta\}$, for sufficiently small $\varepsilon,\delta>0$, are ambiently isotopic inside $\widehat{X} \setminus D^*$ via an isotopy fixing $D^*$.
\end{lemma}

\begin{proof}
Suppose that arbitrarily close to $D^*$ there exist points where either $df = 0$, $dg = 0$, or $df = -\lambda\, dg$ for some $\lambda > 0$. By the subanalytic curve selection lemma, there exists a real analytic arc $\gamma : [0, \eta) \to W$ with $\gamma(0) \in D^*$ and $\gamma(s) \notin D^*$ for $s > 0$ along which this condition holds. Both $f(\gamma(s))$ and $g(\gamma(s))$ are positive for $s > 0$ and vanish at $s = 0$, so their leading Puiseux terms have strictly positive coefficients and positive exponents. Consequently $\frac{d}{ds} f(\gamma(s)) > 0$ and $\frac{d}{ds} g(\gamma(s)) > 0$ for all sufficiently small $s > 0$, contradicting $df = 0$, $dg = 0$, or $df = -\lambda\, dg$ with $\lambda > 0$.

Rescale $f,g$ so that their chosen levels agree. On a uniform sufficiently small punctured neighborhood of $D^*$, the convex combination $F_t = (1-t)f + t g$ ($t \in [0,1]$) has no critical points. Integrating the horizontal lift of $\partial/\partial t$ along the level sets of $F_t$ on a compact collar produces the desired~ambient isotopy fixing $D^*$. Near each cusp boundary $A_p$, the function $\|q\|^2h_p(z)$, with a Hermitian normal-line norm and a nonnegative defining function $h_p$ for $Z_p$, has zero set $A_p\cup\widehat E$. Choose inner and outer constant-radius arrangement and cusp tubes and round their corners monotonically. The rounded tubes admit $C^2$ subanalytic defining functions with this same zero set. The preceding isotopy on a compact collar identifies their relative homotopy type with that of the hyperplane-norm neighborhood. Thus the starting space is the punctured union of the arrangement tubes and cusp disk bundles.
\end{proof}

\subsubsection{Extension from Heegner neighborhoods}\label{subsubsec:handle-thm}

The following theorem controls both the fundamental group and the boundary map to the physical normal inertia. Corollary~\ref{cor:kernel-transport} then restores the local reflection completions.

\begin{theorem}[Heegner handle extension]\label{thm:heegner-handle}
Let $X$ be a $d$-dimensional arithmetic ball quotient ($d\ge4$), and let $Z\subset X$ be the image of a locally finite, arithmetic-invariant Heegner hyperplane arrangement, precisely equal to the zero support of a positive-weight automorphic form. Intersection strata are normalized, with arrangement neighborhoods compatible with the cusp tubes.
\begin{enumerate}
\item For compatible regular neighborhoods $U_Z$ of $Z$, the pair $(X \setminus Z, U_Z \setminus Z)$ (passed to any neat finite-index cover) admits a relative CW model with cells of dimension at least $d - 1$.
\item More generally, let $K\subset Z$ be a closed union of intersection strata containing all strata of complex dimension at most $3$. Assume that every omitted normalized intersection stratum $L$, necessarily of dimension at least $4$, has its full proper trace arrangement---the traces of mirrors not containing $L$---as the zero support of a positive-weight automorphic form. Then, for compatible regular neighborhoods $U_K$, the actual inclusion
\[
U_K \setminus Z \hookrightarrow X \setminus Z
\]
induces isomorphisms on $\pi_0$ and $\pi_1$ and a surjection on $\pi_2$ (and likewise on orbifold homotopy groups upon restoring the finite residual arithmetic quotient).
\item Pulling back any fixed physical normal $I$-gerbe along $U_K \setminus Z \hookrightarrow X \setminus Z$ induces an isomorphism on $\pi_1^{\mathrm{orb}}$ of the gerbe.
\end{enumerate}
\end{theorem}

\begin{proof}
Pass first to a normal neat finite-index subgroup, obtaining a smooth $d$-dimensional ball quotient $X_0$. For~(1), apply the partial toroidal resolution $\pi : \widehat{X}_0 \to X_0^*$ of Section~\ref{subsubsec:toroidal-isotopy} with ample divisor support $D^*$ and finite untouched cusp set $S$. By the quasi-projective relative handle theorem of Hamm and L\^e \cite[Theorem~1.1.1, Remark~1.1.2(ii)--(iii)]{HammLe1985}, applied to the projective variety $\widehat{X}_0$ with closed algebraic set $T=D^*\cup S$ and the hyperplane section given by a sufficiently high very ample multiple of the divisor supporting $D^*$ (note that $\widehat{X}_0 \setminus (D^* \cup S) = X_0 \setminus Z$ is smooth), the complement $X_0 \setminus Z$ is built from a sufficiently small punctured neighborhood of $D^*$ by attaching handles of index at least $d$. By Lemma~\ref{lem:subanalytic-isotopy}, this starting neighborhood is ambiently isotopic inside $X_0 \setminus Z$ to the union of the arrangement tube $U_Z \setminus Z$ and the punctured cusp pieces over $A_p \setminus Z_p$.

On each $(d-1)$-dimensional abelian variety $A_p$, applying the same Hamm--L\^e theorem to the ample divisor $Z_p$ shows that $A_p \setminus Z_p$ is built from a punctured collar of $Z_p$ by attaching handles of index at least $d - 1$. Lifting a base $a$-handle $(D^a, \partial D^a)$ to any locally trivial bundle with CW fiber $F$ yields relative product cells $(D^a \times F, \partial D^a \times F)$ of dimension $a + b \ge a$; twisting of the bundle modifies only the attaching maps and never lowers the minimal cell dimension. Gluing along the collared cover shows that $(X_0 \setminus Z, U_Z \setminus Z)$ has a relative CW model with cells of dimension at least $d - 1$, proving~(1).

For~(2), begin with $U_K \setminus Z$ and adjoin the omitted open intersection strata of $Z$ in increasing order of complex dimension $m \ge 4$. Each normalized $m$-dimensional stratum $L$ has a positive-weight Heegner trace arrangement whose proper intersection strata within the open ball quotient already lie in the previously attached complex, while the deleted normal tube around $L$ is a locally trivial fiber bundle whose fiber is a finite central arrangement complement. Applying~(1) to $L$ and lifting to the normal-tube fiber attaches relative cells of dimension at least $m - 1 \ge 3$ (self-intersections in the quotient occur only along lower-dimensional strata already included). Finally, adjoining the ambient open stratum $X_0 \setminus Z$ attaches cells of dimension at least $d - 1 \ge 3$. Because every attached relative cell has dimension at least $3$, the inclusion $U_{K,0} \setminus Z \hookrightarrow X_0 \setminus Z$ induces isomorphisms on $\pi_0$ and $\pi_1$ and a surjection on $\pi_2$. Restoring the finite quotient group $\Gamma / \Gamma_0$ via the Borel fibration exact sequence (using the $\pi_0$-isomorphism for surjectivity onto $\Gamma/\Gamma_0$ and the five lemma) yields the same $\pi_1$-isomorphism and $\pi_2$-surjection on orbifold homotopy groups.

For~(3), comparing the homotopy exact sequences of the same physical $I$-gerbe pulled back to both sides gives a commutative diagram
\[
\begin{array}{ccccccccc}
\pi_2^{\mathrm{orb}}(U_K \setminus Z) & \longrightarrow & I & \longrightarrow & \pi_1^{\mathrm{orb}}(\mathcal{G}|_{U_K \setminus Z}) & \longrightarrow & \pi_1^{\mathrm{orb}}(U_K \setminus Z) & \longrightarrow & 1 \\
\downarrow\scriptstyle{\text{onto}} & & \downarrow\scriptstyle{=} & & \downarrow & & \downarrow\scriptstyle{\cong} & & \\
\pi_2^{\mathrm{orb}}(X \setminus Z) & \longrightarrow & I & \longrightarrow & \pi_1^{\mathrm{orb}}(\mathcal{G}|_{X \setminus Z}) & \longrightarrow & \pi_1^{\mathrm{orb}}(X \setminus Z) & \longrightarrow & 1.
\end{array}
\]
Surjectivity of the leftmost vertical arrow implies that the boundary images in $I$ coincide, and the five lemma then gives an isomorphism on $\pi_1^{\mathrm{orb}}$ of the gerbe.
\end{proof}

For the strata used in Sections~\ref{sec:11A}--\ref{sec:13ball}, take the saturated normal lattice before forming its real orthogonal complement. A ball stratum of complex dimension $m\ge4$ has type-IV signature $(2,2m)$, so Borcherds' quasi-pullback theorem applies \cite[Theorem~8.2, Remark~8.3]{GritsenkoHulekSankaran2013}. Divide $\Phi_{12}$ by all root factors vanishing identically on this complement and then restrict to the ball. The resulting nonzero form has weight
\[
12+\frac{\#R(M_{\mathbb R})}{2}.
\]
A real root vanishing on the entire ball eigenspace also vanishes on its conjugate, hence lies in the real normal space. No remaining root factor vanishes identically. Since $\Phi_{12}$ vanishes simply along each real-root divisor, every proper trace remains a zero after division; the quasi-pullback theorem permits no other zeros. Thus the zero support is exactly the full proper trace arrangement. The same construction applies on each stratum used in the recursion. If a residual finite arithmetic action remains, a product over its cosets gives an invariant positive-weight form with the same support. For $M=0$, use $\Phi_{12}$ itself.

\begin{corollary}\label{cor:kernel-transport}
Under the hypotheses of Theorem~\ref{thm:heegner-handle} with $K = D$ the ordinary mirror divisor of a reflection-completion stratum $\mathcal{X}_M$, suppose that every local completion kernel arising along strata of $Z \setminus D$ is conjugate, via transport along a connected regular stratum preserving the physical normal band and residual arithmetic quotient, to a local completion kernel already present inside the completed neighborhood $U_D$. Then the natural map
\[
\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\;\sim\;} \pi_1^{\mathrm{orb}}(\mathcal{X}_M)
\]
is an isomorphism.
\end{corollary}

\begin{proof}
Since each normalized local reflection-completion cone is positively homogeneous and contracts to its vertex, the fundamental group of its open complement surjects onto the retained branch stabilizer, so passing from the mirror complement to the reflection completion kills precisely the normal closure of the local completion kernels without introducing new generators. By Theorem~\ref{thm:heegner-handle}(3), the open complement groups (with their physical normal gerbes) are isomorphic across $U_D \setminus Z \hookrightarrow X \setminus Z$; by hypothesis, the normal closures of the local completion kernels on both sides correspond under this isomorphism. Applying the orbifold van Kampen theorem yields the isomorphism $\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\sim} \pi_1^{\mathrm{orb}}(\mathcal{X}_M)$.
\end{proof}

\section{The Eisenstein \texorpdfstring{$10C$}{10C}-ball: \texorpdfstring{$C_2 \times 2^2.{}^2E_6(2)$}{C2 × 2².²E6(2)}}\label{sec:10C}

We first identify the full normal-tube group of the $10C$ stratum. Its cubic-threefold model also supplies a $27$-dimensional Fano-surface local system over $\mathbb{Z}_2[\omega]$. We identify the same based meridians in this local system and in the finite group, so that both realizations can be used in the comparison of the two $10C$ parent coverings in Section~\ref{sec:11A}.

Fix a primitive ordered triple of mutually orthogonal norm-$3$ roots $M = 3L_1 \subset A = 3L_4 \perp H$, with orthogonal complement
\[
N = M^\perp \cap A = 3L_3 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N = (10,1).
\]
Let $H_\nu = \langle \nu_1, \nu_2, \nu_3 \rangle \cong C_2^3$ be the normal Coxeter group generated by the three physical normal involutions, and set
\[
D = \langle \nu_1 \nu_2 \nu_3 \rangle \cong C_2, \qquad A_{\mathrm{band}} = H_\nu / D \cong C_2^2.
\]
Using the discriminant-kernel arithmetic group fixing the ordered normal triple and the ambient local reflection completion of Section~\ref{subsec:local-comp}, let $\mathcal{X}_{10C}^{\mathrm{full,ord}}$ denote the full ordered $3$-normal stratum retaining $H_\nu$, and let $\mathcal{X}_{10C}$ denote its rigidification along the diagonal $D$ (retaining $A_{\mathrm{band}}$).

\begin{theorem}\label{thm:10C}
Let $\widehat{G} := 2^2.{}^2E_6(2)$ be the universal $2$-primary central extension of the simple group $G_{10C} := {}^2E_6(2)$. Then
\begin{equation}\label{eq:10C-main}
\pi_1^{\mathrm{orb}}(\mathcal{X}_{10C}) \cong \widehat{G}, \qquad
\pi_1^{\mathrm{orb}}(\mathcal{X}_{10C}^{\mathrm{full,ord}}) \cong C_2 \times \widehat{G},
\end{equation}
with full physical normal center $Z = \langle \nu_1, \nu_2, \nu_3 \rangle \cong C_2^3$, and rigidifying away all three physical normal involutions yields the effective orbifold fundamental group ${}^2E_6(2)$.
\end{theorem}

\subsection{Geometric source, L\"onne presentation, and initial gerbe}\label{subsec:10C-source}

\subsubsection{The cubic threefold overlattice and the \texorpdfstring{$177{,}144$}{177,144} markings}\label{subsubsec:10C-markings}

In the chain bases $(a_{i1}, a_{i2}, a_{i3})$ of the three $L_3$ summands of $N = 3L_3 \perp H$, set $A_i = a_{i1} - \theta a_{i2} - 2a_{i3}$ ($i = 1,2,3$) and define the index-$3$ Eisenstein overlattice
\[
T = N + \mathcal{E}\,\frac{A_1 + A_2 + A_3}{\theta} \simeq L_1 \perp 2L_4 \perp H.
\]
For an Eisenstein lattice $K$ write $\Gamma_K=\ker(\mathrm U(K)\to\operatorname{Aut}D(K))$. The action of $\Gamma_N$ extends across the glue to $T$. Let $\mathcal{H}_T \subset \mathbb{B}(T)$ be the union of all norm-$3$ root mirrors of $T$, set $\Omega_T = \mathbb{B}(T) \setminus \mathcal{H}_T$, and define the relative marked source
\[
X_0 = [\Omega_T / P\Gamma_N].
\]
This choice of $T$ fixes the auxiliary cubic model. Only the vector-frame group is needed on $X_0$. To forget the signs in Section~\ref{subsubsec:10C-sign} we shall use the common open set of the four conjugate models.

The period map identifies the moduli orbifold of smooth cubic threefolds with $\Omega_T / P\operatorname{Aut}(T)$ \cite[Theorems~2.8 and~7.1]{ACT2011}. For the image of the stable locus, see also \cite[Theorem~3.1]{LS2007}. On $T/\theta T\cong\mathbb F_3^{11}$ use the alternating form $b(\bar x,\bar y)=h(x,y)/\theta\bmod\theta$. Its radical $R_b=\{\bar x:h(x,T)\subseteq3\mathcal E\}$ is one-dimensional. Represent each projective isometry by its lift in $\operatorname{Aut}^+(T)$ fixing $R_b$ pointwise; the remaining scalar ambiguity is $\mu_3$, which is trivial modulo $\theta$. This defines the action on signed classes. The effective image of the stabilizer of $N$ in $\operatorname{Aut}^+(T)$ acts simply transitively on $\{\pm[A_1],\pm[A_2],\pm[A_3]\}$. Consequently, the finite marked cover $X_0 \to [\Omega_T / P\operatorname{Aut}(T)]$ has degree
\[
[P\operatorname{Aut}(T) : P\Gamma_N] = |T/\theta T \setminus R_b| = 3(3^{10} - 1) = 177{,}144.
\]
Take the $16$ Hefez--Lazzeri nooses in the parameter space near the Fermat cubic and carry their basepoint and tails through this period map. These actual based period images are the generators used here. Let $U_{\rm cub}$ be the projective parameter space of smooth cubic threefolds. L\"onne's presentation \cite{Lonne2009} gives $\pi_1(U_{\rm cub})$; passage to the coordinate quotient uses
\[
\pi_1(\mathrm{PGL}_5)=C_5\longrightarrow\pi_1(U_{\rm cub})
\longrightarrow\pi_1^{\rm orb}([U_{\rm cub}/\mathrm{PGL}_5])\longrightarrow1.
\]
Lifting these generators and relations to the $177{,}144$ markings presents the marked groupoid of $X_0$. Its $248$ relation types comprise $120$ pair, $110$ oriented triple, $16$ non-local, one projectivization relation, and one coordinate-orbit relation. They are evaluated with matching endpoints, using positive triflections and inverses at the terminal object.

The comparison with the ball access paths can be made in the parameter space itself. Choose small positive, strongly separated $\lambda_i$ with $\sum\lambda_i^3<1/10$, put $L=\sum_{i=1}^4\lambda_i^2x_i$, and deform the Hefez--Lazzeri pencil through
\[
F_{q,z}=z x_0^3+\sum_{i=1}^4x_i^3-3x_0^2L+3q x_0L^2-qL^3,
\qquad 0\le q\le1.
\]
The basepoint is $z=1$. Writing a critical point as $x_i=\epsilon_i\lambda_i u$ and $A=\sum\epsilon_i\lambda_i^3$, its equation is $(1-A^2q)u^2+2Aqu=1$. Choose the analytic branch with $u(0,q)=1$; the other branch is accounted for by simultaneously reversing all $\epsilon_i$. Its critical value in $s=1-z$ is $\Psi_q(A)=1-2Au+qA^2u^2$. The critical equation gives $|u-1|<1/8$, $\Psi_q'(A)=-2u^3$, and $|\Psi_q'(A)+2|\le217/256<2$ on $|A|\le1/10$. Thus $\Psi_q$ is injective there; the critical values remain distinct, and $|\Psi_q(A)-1|<1$ keeps them away from the basepoint. This transports the whole based HL system.

At $q=1$, the change $y_0=x_0-L$ gives the pencil $\sum_{i=0}^4y_i^3-s(y_0+\sum\lambda_i^2y_i)^3$, based at Fermat. Its first singular value $(1+\sum\lambda_i^3)^{-2}$ stays isolated as the positive $\lambda_i$ increase to one, identifying the first tail with that of $\sum y_i^3-s(\sum y_i)^3$ up to its first node at $s=1/25$. The coordinate $S_5$ has a two-dimensional sign-isotypic period space of signature $(1,1)$: its Hodge components are the constant residue and the symmetric squarefree cubic residue. Real conjugation fixes a real geodesic in this space, and the unique vanishing root belongs to the same space. Hence this first period tail is homotopic to the normal geodesic access to its mirror.

For every other HL noose, use the same carousel identity $t_j=\omega_j^*t_{\mathbf1}(j)$ of L\"onne \cite[arXiv version, Lemma~4.6]{Lonne2009}, with $\xi=e^{2\pi i/3}$, $v_i=\lambda_i^2$, and $\omega_j(t)_i=v_i\xi^{t(1-j_i)}$. The preceding deformation applies along these paths as well. At $q=1$ their basepoints are constant in the explicit Fermat trivialization, and the endpoint pencil is carried to the positive pencil by $y_i\mapsto\xi^{j_i-1}y_i$. This identifies all sixteen based tails with the specified Fermat mirror accesses. The diagonal automorphisms give their sixteen root labels. The Fermat transport and twelve- and fourteen-root recovery fans compare them with the $Y_{333}$ accesses. Choose the actual normal lifts after this transport; later changes of tail retain their source return words and the difference-loop linking corrections of Section~\ref{subsubsec:10C-gerbe}.

\subsubsection{The central presentation lemma and integer linking defects}\label{subsubsec:10C-gerbe}

The three normal lines and the three long-trace divisors $D_1, D_2, D_3$ determine an $A_{\mathrm{band}}$-gerbe over $X_0$ with band class
\begin{equation}\label{eq:10C-gerbe-class}
\bigl([D_1] + [D_3],\; [D_2] + [D_3]\bigr) \pmod{2}.
\end{equation}
Indeed, ratios of the three normal lines cancel the common period line. In an $L_2$ chart with chosen mirror $u=0$, the discriminant pulls back to the product of the four mirror equations cubed. Removing $u^3$ and restricting to that mirror leaves a unit times $w^9$, of odd order. Thus the three normal square-root classes have precisely the relative divisor classes in~\eqref{eq:10C-gerbe-class}; the same normalization is used on every flag. Pulling these divisor line bundles back to $\Omega_T$, each extends across the contractible Stein ball $\mathbb{B}(T)$ and is therefore trivial; hence the gerbe class vanishes on $\Omega_T$. Because orbifold coverings preserve higher homotopy groups, the boundary homomorphism $\pi_2^{\mathrm{orb}}(X_0) \to A_{\mathrm{band}}$ in the homotopy exact sequence of the gerbe is zero. Thus the initial total group $E_0$ fits into a central exact sequence with left injectivity:
\begin{equation}\label{eq:10C-central-seq}
1 \longrightarrow A_{\mathrm{band}} \longrightarrow E_0 \longrightarrow \pi_1^{\mathrm{orb}}(X_0) \longrightarrow 1.
\end{equation}

\begin{lemma}[Central presentation lemma]\label{lem:central-pres}
Let $1 \to A \to E \to B \to 1$ be a central extension, and let $B = \langle x_j \mid r_l(x) = 1 \rangle$ be a complete presentation of $B$. Choosing actual lifts $\hat{x}_j \in E$ of the generators, a complete presentation of $E$ is given by the relations of $A$, the centrality relations $[A, \hat{x}_j] = 1$, and the actual defect relations $r_l(\hat{x}) = a_l \in A$. The same applies to a finite connected marked groupoid after choosing spanning-tree paths between objects.
\end{lemma}

\begin{proof}
Let $\widetilde{E}$ be the abstract group defined by these generators and relations. The natural homomorphism $\widetilde{E} \to E$ is surjective, and modulo the image of $A$ both groups equal $B$; hence $\ker(\widetilde{E} \to E)$ lies inside the image of $A$ in $\widetilde{E}$. Since $A$ injects into $E$, this kernel is trivial.
\end{proof}

By Lemma~\ref{lem:central-pres}, controlling all relations of $E_0$ reduces to computing the exact $A_{\mathrm{band}}$-defects of the $248$ lifted source relation types at every marking. Since each source relation lifts to a contractible loop in $\mathbb{B}(T)$, its defect under~\eqref{eq:10C-gerbe-class} is given by its integer winding numbers modulo $2$ around the long-trace mirrors $D_1, D_2, D_3$.

The fan faces avoid every unintended mirror. Their oriented long-mirror intersections give the linking defects, and a change of access contributes the linking of its difference loop. Thus the same gerbe trivialization is used at every marking. The local values are the ordinary squares, moving cubes, and the prescribed physical-normal values on special traces.

\subsection{Central extension model, \texorpdfstring{$Y_{333}$}{Y333} upper bound, and completion}\label{subsec:10C-ident}

\subsubsection{The central model and faithfulness on the normal band}\label{subsubsec:10C-1702}

Let $Q_0$ be the quotient of $\pi_1^{\mathrm{orb}}(X_0)$ obtained by imposing squares of ordinary $N$-mirror meridians and moving-cube relations for the extra nodal mirrors in $T \setminus N$, and let $P_0$ be the quotient of $E_0$ obtained by imposing the corresponding lifted relations. Because both classes of lifted relations have zero normal defect, we obtain a surjection
\begin{equation}\label{eq:P0-Q0}
P_0 \twoheadrightarrow Q_0, \qquad \ker(P_0 \to Q_0) = \bar{A},
\end{equation}
where $\bar{A}$ denotes the image of $A_{\mathrm{band}}$ in $P_0$. The special traces will be completed after identifying $P_0$ and $Q_0$.

Independently of the geometry, we construct a finite model of $\widehat{G} = 2^2.{}^2E_6(2)$ as a central extension of the $27$-dimensional projective representation of ${}^2E_6(2)$ in characteristic $2$: inside $\Lambda^3(27)$, the $2{,}274$-dimensional highest-weight submodule has a $572$-dimensional radical that is orthogonal to the invariant Hermitian pairing, yielding a $1{,}702$-dimensional quotient module with an explicit intertwiner and normalized Hermitian pairing. Using this quotient as the diagonal module of an upper-triangular extension realizes the central cover. Its central kernel is unipotent, and two group words with the same $27$-dimensional projective image differ solely by an element of $Z(\widehat{G}) \cong C_2^2$ acting on the corner block, which strictly separates the four central values $00, 01, 10, 11$.

Assign the twelve reference arrows their marked values in $\widehat G$. For every lifted source relation, its central value equals the geometric linking defect; the local completion relations have the prescribed values as well. These identities respect the source and terminal markings and inverse arrows. Lemma~\ref{lem:central-pres} therefore gives a homomorphism
\begin{equation}\label{eq:rho-P0}
\rho : P_0 \longrightarrow \widehat{G}
\end{equation}
that is faithful on $A_{\mathrm{band}}$.

\subsubsection{Ten-node \texorpdfstring{$Y_{333}$}{Y333} upper bound and identification of \texorpdfstring{$P_0$}{P0} and \texorpdfstring{$Q_0$}{Q0}}\label{subsubsec:10C-Y333}

The actual $Y$-subdiagrams used below are compared in Figure~\ref{fig:bimonster-y-truncations}.

\begin{figure}[tbp]
\centering
\begingroup
\newcommand{\BQDrawY}[6]{%
  \begin{scope}[shift={(#4,#5)}]
  \coordinate (a) at (0,0);
  \node[vertex,label={[label distance=1.5pt]above:$a$}] at (a) {};
  \foreach \arm/\ang/\armLength in {1/150/#1,2/30/#2,3/270/#3}{
    \foreach \r/\letter in {1/b,2/c,3/d,4/e,5/f}{
      \ifnum\r>\armLength\relax
      \else
        \coordinate (v\arm\r) at (\ang:{.43*\r});
        \ifnum\r=1
          \draw[shorten <=2.05pt,shorten >=2.05pt] (a)--(v\arm\r);
        \else
          \pgfmathtruncatemacro{\previndex}{\r-1}
          \draw[shorten <=2.05pt,shorten >=2.05pt] (v\arm\previndex)--(v\arm\r);
        \fi
        \node[vertex] at (v\arm\r) {};
        \def\BQShowLabel{0}%
        \ifnum#6=1 \def\BQShowLabel{1}\fi
        \ifnum\r=\armLength \def\BQShowLabel{1}\fi
        \ifnum\BQShowLabel=1
          \ifnum\arm=1
            \node[below left=1.5pt,inner sep=0pt] at (v\arm\r) {$\letter_{\arm}$};
          \else\ifnum\arm=2
            \node[below right=1.5pt,inner sep=0pt] at (v\arm\r) {$\letter_{\arm}$};
          \else
            \node[right=3pt,inner sep=0pt] at (v\arm\r) {$\letter_{\arm}$};
          \fi\fi
        \fi
      \fi
    }
  }
  \end{scope}%
}
\begin{tikzpicture}[font=\footnotesize,line width=.45pt,
  vertex/.style={circle,draw,fill=white,minimum size=4.1pt,inner sep=0pt}]
\BQDrawY{5}{5}{5}{-4.8}{0}{1}
\BQDrawY{3}{3}{3}{0}{0}{0}
\BQDrawY{3}{3}{2}{4.8}{0}{0}
\node at (-4.8,-2.63) {$Y_{555}$};
\node at (0,-2.63) {$Y_{333}$};
\node at (4.8,-2.63) {$Y_{332}$};
\BQDrawY{5}{3}{2}{-5.9}{-4.10}{0}
\BQDrawY{4}{4}{2}{-1.95}{-4.10}{0}
\BQDrawY{4}{3}{3}{1.95}{-4.10}{0}
\BQDrawY{4}{4}{3}{5.9}{-4.10}{0}
\node at (-5.9,-5.88) {$Y_{532}$};
\node at (-1.95,-5.88) {$Y_{442}$};
\node at (1.95,-5.88) {$Y_{433}$};
\node at (5.9,-5.88) {$Y_{443}$};
\end{tikzpicture}
\endgroup
\caption{The $Y_{555}$ template and the six terminal truncations occurring in the $Y$-presentations below. All are drawn with the same arm directions and edge lengths; deleting terminal vertices of the upper-left $Y_{555}$ gives each of the other diagrams. Endpoint labels identify exactly where each arm is cut. In particular, $Y_{332}$ omits $d_3$ from $Y_{333}$, whereas the three eleven-vertex trees $Y_{532}$, $Y_{442}$ and $Y_{433}$ have different branch lengths. The three arm lengths exclude $a$. Vertex names follow \cite{Allcock2009,ConwayPritchard1992,Basak2007}; every edge has the same Coxeter braid relation, with the spider relation imposed separately in the text.}
\label{fig:bimonster-y-truncations}
\end{figure}

The marked groupoid relations, ordinary squares, moving cubes, based Fermat transport, and the twelve- and fourteen-root recovery fans show that $Q_0$ is generated by ten based $Y_{333}$ meridians. The fans avoid all other intrinsic norm-$3$ mirrors. The Coxeter and spider relations therefore give a surjection $Y_{333}\to Q_0$. By Ivanov's presentation theorem \cite{Ivanov1999},\begin{equation}\label{eq:Y333-ivanov}
Y_{333} \cong C_2 \times \widehat{G}, \qquad Z(Y_{333}) = \langle F_1, F_2, F_3 \rangle \cong C_2^3,
\end{equation}
where the marked $E_7$ longest elements are
\[
 F_{ijk}=(a b_i c_i d_i b_j c_j b_k)^9,\qquad
 (F_1,F_2,F_3)=(F_{123},F_{213},F_{312}).
\]
Each has odd Coxeter length $63$, so $F_1F_2F_3$ generates the direct factor $C_2$ and the pairwise products generate $Z(\widehat{G})\cong C_2^2$. Inside $Q_0$, the intrinsic $E_7$ fans give $F_1 = F_2 = F_3 = f$, and the geometric meridian $t_3$ has image $d_3 f$. Its braid relation with $c_3$ at the common basepoint gives $1 = (t_3 c_3)^3 = (d_3 c_3)^3 f^3 = f$. Hence~\eqref{eq:Y333-ivanov} factors through a surjection
\begin{equation}\label{eq:2E6-Q0}
G_{10C} = {}^2E_6(2) \twoheadrightarrow Q_0.
\end{equation}

\begin{proposition}\label{prop:P0-Q0-iso}
We have isomorphisms $P_0 \cong \widehat{G} = 2^2.{}^2E_6(2)$, $\bar{A} = A_{\mathrm{band}}$, and $Q_0 \cong {}^2E_6(2)$, with $F_i = \nu_i$ in $P_0$ for $i = 1, 2, 3$.
\end{proposition}

\begin{proof}
By~\eqref{eq:P0-Q0} and ten-node generation of $Q_0$, we have $P_0 = \langle K_{10}, \bar{A} \rangle$, where $K_{10}$ is generated by the same ten lifted meridians. In the full trace geometry, these ten lifts satisfy the Coxeter and spider relations with trivial central $A_{\mathrm{band}}$-defect, so~\eqref{eq:Y333-ivanov} surjects onto $K_{10}$. By~\eqref{eq:2E6-Q0}, each $F_i$ lies in $\bar{A}$. Two actual $E_7$ fans share the same transported scalar loop $\Delta_3$, giving
\[
F_1 = \Delta_3 \nu_2, \qquad F_2 = \Delta_3 \nu_1,
\]
where $\Delta_3$ maps to $d_3 t_3 = 1$ in $Q_0$ and hence lies in $\bar{A}$. Dividing and applying the actual arm-permutation $S_3$ yields
\begin{equation}\label{eq:fifj-nu}
F_1 F_2 = \nu_1 \nu_2, \qquad F_1 F_3 = \nu_1 \nu_3, \qquad F_2 F_3 = \nu_2 \nu_3.
\end{equation}
Since the even vectors $(1,1,0), (1,0,1), (0,1,1)$ generate $A_{\mathrm{band}} = \mathbb{F}_2^3/\langle(1,1,1)\rangle$, we have $\bar{A} \subset K_{10}$, so $P_0 = K_{10}$.

The central product $F_1 F_2 F_3 \in \bar{A}$ is fixed by the arm-permutation group $S_3$. Because $A_{\mathrm{band}}$ is the irreducible $2$-dimensional natural $S_3$-module over $\mathbb{F}_2$, no equivariant quotient of $A_{\mathrm{band}}$ admits a nonzero $S_3$-invariant vector; thus $F_1 F_2 F_3 = 1$. Since $F_1 F_2 F_3$ has odd length $63 \cdot 3$ and generates the direct factor $C_2$ in~\eqref{eq:Y333-ivanov}, we obtain a surjection $\widehat{G} \twoheadrightarrow P_0$. The group $\widehat{G}$ is perfect and quasisimple, so every proper normal subgroup lies in $Z(\widehat{G})$. By~\eqref{eq:fifj-nu} and faithfulness of~\eqref{eq:rho-P0} on $A_{\mathrm{band}}$, the kernel of $\widehat{G} \twoheadrightarrow P_0$ meets $Z(\widehat{G})$ trivially and cannot be all of $\widehat{G}$; hence it is trivial. This gives $P_0 \cong \widehat{G}$, $\bar{A} = A_{\mathrm{band}}$, and $Q_0 \cong {}^2E_6(2)$.

Finally,~\eqref{eq:fifj-nu} shows that $F_1 \nu_1 = F_2 \nu_2 = F_3 \nu_3$ is a single central element of order dividing $2$; its cube equals $(F_1 F_2 F_3)(\nu_1 \nu_2 \nu_3) = 1$, forcing $F_i \nu_i = 1$, i.e., $F_i = \nu_i$ for $i = 1,2,3$.
\end{proof}

\subsubsection{Local completion kernels, sign descent, and proof of Theorem~\ref{thm:10C}}\label{subsubsec:10C-sign}

We next complete the remaining ambient traces. Their local root factors are $L_1,L_2,L_3,L_4$, with the primitive normal triple distributed among them. In a $1$-normal $L_3$-factor, the five-line kernel is generated by $d_3t_3$. Proposition~\ref{prop:P0-Q0-iso} and $F_1=\Delta_3\nu_2$ give $\Delta_3=\nu_3$ in $P_0$, whereas $\bar\Delta_3=1$ in $Q_0$. Since the full scalar loop is $\Delta_3=d_3t_3\nu_3$, we obtain $d_3t_3=1$; arm symmetry treats the other axes. In a $1$-normal $L_4$-factor, the kernel $V_4$ of $S_4\to S_3$ is generated by actual conjugates of these relations. When two old normals occupy an $L_3$-factor, their simultaneous centralizer in $S_4$ is $\langle\nu_a,\nu_b\rangle$: the effective special meridian is trivial, while its full value is $\nu_a\nu_b$. Thus the relation to impose is $\gamma(\nu_a\nu_b)^{-1}=1$. The common $10$-branch chart gives the prescribed full values of all local kernel words for every admissible $L_3$- and $L_4$-occupation. Their images under $\rho$ are $1$, so the isomorphism $P_0\xrightarrow{\sim}\widehat G$ proves that these words already vanish. Each normalized completion cone contracts to its vertex, and its open complement surjects onto the retained branch stabilizer. Orbifold van Kampen therefore adds precisely the normal closures of these kernels, with the residual arithmetic stabilizers retained, and leaves $P_0$ unchanged.

We now pass from a vector frame to the three ordered lines. The four relative signs change the glue line $\langle(1,1,1)\rangle$ in $\mathbb F_3^3$ to the four lines $\langle(\epsilon_1,\epsilon_2,\epsilon_3)\rangle$ with $\epsilon_i=\pm1$. Write $T_\epsilon$ for the corresponding overlattices and $Z_{\rm amb}$ for the full arrangement of proper ambient traces on $\mathbb B(N)$. Use the invariant open set
\[
 \Omega^\circ=\mathbb B(N)\setminus
 \left(Z_{\rm amb}\cup\bigcup_{\epsilon\bmod\{\pm1\}}\mathcal H_{T_\epsilon}\right).
\]
On this set let $F$ and $E^\circ$ be the orbifold groups with vector frame and ordered lines respectively, in both cases retaining the band $H_\nu/D$. The covering of frames gives
\[
 1\longrightarrow F\longrightarrow E^\circ\longrightarrow V_4\longrightarrow1.
\]

Let $J$ be the normal closure in $F$ of the local kernels of passage to the completed vector-frame charts. To compute it, use the model $T$. An extra deletion away from its arrangement is filled by its small circle. At an auxiliary moving mirror the first closed lift goes three times around the triflection divisor, giving the moving cube. At an ambient trace we impose its full local value, including the band, as above. These are all the kernels by van Kampen, so $F/J=P_0$. Intrinsically these are the local maps to the same completed ambient flag charts. The sign changes permute the charts and their kernels, and hence $J\trianglelefteq E^\circ$. In particular $P_0$ embeds in $E^\circ/J$.

In this extension each long-trace sign half-loop $s_i$ satisfies $s_i^2 = (\text{full } u\text{-loop})(\text{full } w\text{-loop}) = \nu_i \cdot \nu_i = 1$. In the $L_2$ chart this is the half-turn $(u,w)\mapsto(-u,-w)$ of~\eqref{eq:sign-halfloop}. Its Coxeter value is trivial, while the full normal turn has value $\nu_i$.

Each $s_i$ fixes $A_{\mathrm{band}}$ pointwise. Since $\operatorname{Out}({}^2E_6(2))\cong S_3$ acts faithfully on this part of the Schur multiplier and $P_0$ is perfect, its action on $P_0$ is inner. The actual commutator relations show that $s_i$ commutes with the nine nodes omitting $d_i$. Their image in ${}^2E_6(2)$ is a centerless maximal $\mathrm{Fi}_{22}$, whose centralizer is trivial \cite{ATLAS}; hence the inner action is trivial and $s_i$ centralizes $P_0$.

The three sign images are the nonzero elements of $V_4$, so $s_3=s_1s_2z$ for $z\in Z(P_0)$ with $z^2=1$. Therefore $s_3^2=1$ gives $(s_1s_2)^2=1$, and the three involutions commute. Their product lies in $A_{\mathrm{band}}$ and is fixed by the arm-permutation $S_3$; since $A_{\mathrm{band}}^{S_3}=0$, it equals $1$. Thus the actual sign half-loops generate a complement $V_4$, giving
\[
E^\circ / J \cong P_0 \times V_4.
\]
Filling the three long-trace sign half-loops kills precisely the $V_4$ factor and preserves $P_0 \cong \widehat{G}$ (with no high-codimension frame kernels by Zariski--Nagata purity on the smooth Coxeter fixed locus).

Finally, the ambient discriminant double cover supplies an independent parity character $\varepsilon$ sending every ordinary meridian and the diagonal $\nu_1 \nu_2 \nu_3$ to the nontrivial element of $C_2$. The character restricts isomorphically to $D$, so its kernel maps isomorphically to the rigidified group $P_0$. Thus all of $Z = \langle \nu_1, \nu_2, \nu_3 \rangle \cong C_2^3$ survives, and the central factor $D$ splits off, giving $\pi_1^{\mathrm{orb}}(\mathcal{X}_{10C}^{\mathrm{full,ord}}) \cong C_2 \times \widehat{G}$, while rigidifying along $D = \langle \nu_1 \nu_2 \nu_3 \rangle$ yields $\pi_1^{\mathrm{orb}}(\mathcal{X}_{10C}) \cong \widehat{G}$. Note also that $S_4$ contains no triple of distinct pairwise commuting transpositions, so strict root-line hulls create no unmarked $3$-commuting branches in this completed object. This proves Theorem~\ref{thm:10C}.

\subsection{Global Fano-surface representation over \texorpdfstring{$\mathbb{Z}_2[\omega]$}{Z2[ω]}}\label{subsec:10C-fano}

To compare the two $10C$ parent restrictions on an orthogonal overlap, we need their geometric $27$-dimensional representation. We construct it from the Fano surface and identify its meridians with the marked $Y_{333}$ dictionary established above.

\subsubsection{Relative marking and integral rank via Collino's theorem}\label{subsubsec:10C-collino}

Let $X \subset \mathbb{P}^4$ be a smooth cubic threefold, $Y = \{y^3 + F(x) = 0\}$ its cyclic triple cover with deck transformation $\sigma$, and $S = F(X)$ its Fano surface of lines. Choosing a branch-compatible cell decomposition, the augmented chain complex $(\sigma - 1)C_*(Y, \mathbb{Z})$ is a free $\mathcal{E}$-complex whose fourth homology is the period lattice $T$ and whose third homology vanishes. Reducing modulo $\theta$ yields a natural isomorphism $T/\theta T \simeq H_4(\mathbb{P}^4, X; \mathbb{F}_3)$ identifying $b$ with the pullback of the intersection pairing on $H_3(X,\mathbb F_3)$, fitting into the exact sequence
\[
0 \longrightarrow \mathbb{F}_3 \longrightarrow T/\theta T \longrightarrow H_3(X, \mathbb{F}_3) \longrightarrow 0
\]
whose left term is the $1$-dimensional radical $R_b$. Taking $u = A_1 \in N \subset T$ gives $N = \{x \in T : h(u, x) \in 3\mathcal{E}\}$ with $u/\theta \in N^\vee \setminus T^\vee$, so every element of the discriminant kernel fixes the relative class $[u] \in T/\theta T \setminus R_b$. Under the Abel--Jacobi isomorphism, the nonzero image of $[u]$ in the $10$-dimensional symplectic quotient $H_3(X, \mathbb{F}_3)$ corresponds to a nonzero class $\eta \in H^1(S, \mathbb{F}_3)$.

Put $R = \mathbb{Z}_2[\omega]$ and $k=\mathbb F_4$. Let $R_\chi$ be the rank-$1$ local system on $S$ defined by $\eta$ and set
\[
V_R = H^2(S, R_\chi).
\]
Because deck transformations of the connected triple cover associated to $\chi$ act by scalars on the $\chi$-eigenspace, parallel transport gives a canonical global $\operatorname{PGL}(V_R)$ local system over the smooth $\eta$-marked moduli space.

By Collino's fundamental group theorem \cite{Collino1982}, with the missing input supplied by \cite[Corollary~2.8 and the following paragraph]{Collino2015}, $\pi_1(S)$ is a central extension
\[
1 \longrightarrow C_2 \longrightarrow \pi_1(S) \longrightarrow \mathbb{Z}^{10} \longrightarrow 1.
\]
Since the nontrivial order-$3$ character $\chi$ takes a value $a \in \{\omega, \omega^2\}$ along some generator of $\mathbb{Z}^{10}$ and $a - 1$ is a unit in both $R$ and $k$, the Koszul complex in that direction is contractible and the Lyndon--Hochschild--Serre spectral sequence forces $H^i(S, R_\chi) = H^i(S, k_\chi) = 0$ for $i = 0, 1$ (and for $i = 3, 4$ by Poincar\'e duality). Because $\chi_{\mathrm{top}}(S) = 27$, we obtain $\dim_k H^2(S, k_\chi) = 27$. The universal coefficient sequence together with $H^1(S, k_\chi) = H^3(S, R_\chi) = 0$ implies that $V_R$ is a free $R$-module of rank $27$ with $V_R / 2V_R \simeq H^2(S, k_\chi)$, endowed with a perfect Hermitian pairing via cup product and coefficient conjugation.

\subsubsection{Integral nearby cycles at the three node types and the chordal loop}\label{subsubsec:10C-nearby}

For a generic $1$-nodal cubic threefold, the normalization of the Fano surface is $\operatorname{Sym}^2 C$ for a smooth genus-$4$ curve $C$ \cite{vanderGeerKouvidakis2010}, glued along two smooth copies $C_i = \{D_i - p\}$ ($i = 1, 2$) coming from the two trigonal pencils $D_1, D_2$, each of self-intersection $0$. Smoothing replaces the double curve by an annulus bundle $B$ modeled on $xy = t$ with vanishing circle $\delta$; letting $A$ be the complement of $B$, the positive Picard--Lefschetz monodromy $T_\delta$ is a positive Dehn twist supported on $B$. There are three cases according to the restriction of $\eta$:
\begin{enumerate}
\item $\eta(\delta) \neq 0$: the monodromy of $R_\chi$ along $\delta$ is $\omega$ or $\omega^2$, so the twisted cochain complexes of $B$ and $\partial B$ are acyclic. Mayer--Vietoris gives $V_R = H^2(A, R_\chi)$; one loop alters $\eta$, while three loops preserve $\eta$ and act trivially on $A$, giving $T_\delta^3 = 1$ (the moving-cube relation).
\item $\eta(\delta) = 0$ and $\eta_C := \eta|_C \neq 0$: set $W = H^1(C, R_{\chi_C^{-1}})$ (free of rank $6$) and $U = H^2(\operatorname{Sym}^2 C, R_{\chi_C^{(2)}})$~(free of rank $15$). To see freeness of $U$, use $\pi_1(\operatorname{Sym}^2 C)=H_1(C,\mathbb Z)$. A generator on which the character differs from $1$ by a unit gives vanishing in degrees zero and one over both $R$ and $k$. The coefficient sequence excludes $2$-torsion in $U$, and duality and Euler characteristic give its rank. Since $p \mapsto D_i - p$ negates the Albanese map, the restricted character is $\chi_C^{-1}$. For the finite map $q : C \times C \to \operatorname{Sym}^2 C$, pushforward $q_*(a \times b)$ is alternating in degree $1$ (twice the diagonal vanishes in a torsion-free target, so the diagonal vanishes) and pairs, up to the orientation sign, via the determinant $\langle a_1, b_1 \rangle \langle a_2, b_2 \rangle - \langle a_1, b_2 \rangle \langle a_2, b_1 \rangle$ which is unimodular in dual bases, giving an integral isomorphism $U \simeq \Lambda^2(W^\vee)$. The Gysin, circle-bundle, and gluing sequences furnish a monodromy-invariant filtration of $V_R$ with graded pieces $W, U, W$, where the variation $T_\delta - I$ maps the top $W$ onto the bottom $W$ by a unit multiple of the identity and vanishes on the other pieces. Hence $(T_\delta - I)^2 = 0$ with $\operatorname{im}(T_\delta - I)$ a primitive rank-$6$ direct summand; modulo $2$, $T_\delta^2 = I$ with Jordan type $2^6 1^{15}$.
\item $\eta(\delta)=0$, $\eta_C=0$, and $\eta\ne0$: let $c\in\{\omega,\omega^2\}$ be the character around the gluing loop. On $H^1$ the two maps $p\mapsto D_i-p$ induce the same negative Albanese isomorphism. The difference of the two restrictions with the gluing character is therefore this isomorphism multiplied by the unit $1-c$. Its kernel and cokernel, which give the two outer variation terms, both vanish. Hence $T_\delta=I$.
\end{enumerate}

\paragraph{The chordal loop.}
At a general chordal degeneration the intermediate Jacobian limits to the Jacobian of a smooth hyperelliptic curve $C$ of genus five \cite{CMGHL2012}. The generic polarized stabilizer is $\{\pm1\}$, so the quadratic base change gives a smooth abelian scheme. Choose an Abel--Jacobi translate of the Fano surface and take its flat closure, allowing a further finite base change to choose the translate. Its limiting cycle has class $\Theta^3/3!$ and intersects $W_3(C)$ in degree $\binom53=10$. This class pairs positively with every nonzero decomposable holomorphic two-form times its conjugate, so the cycle is nondegenerate. Debarre's theorem \cite[Theorem~5.1]{Debarre1995} identifies it with a single translate of $\pm W_2(C)$ of multiplicity one. The two signs give translates of each other by hyperellipticity.

The Abel map $\operatorname{Sym}^2 C\to W_2(C)$ contracts the hyperelliptic pencil, a rational curve of square $-4$, to a rational singularity. Writing $x$ for the class of $p+C$ on the symmetric square and $\Theta$ also for its pullback, we have $K=2x+\Theta$, $x\Theta=5$ and $\Theta^2=20$. Riemann--Roch gives
\[
 \chi(\mathcal O_{W_2}(n\Theta))
 =\tfrac12(20n^2-30n)+6=10n^2-15n+6 .
\]
This is also the Hilbert polynomial of the smooth Fano surface, for which $\Theta^2=20$, $\Theta K=30$ and $\chi(\mathcal O)=6$. The surjection from the structure sheaf of the flat limit to that of the reduced translate of $W_2$ therefore has kernel with zero Hilbert polynomial. This kernel vanishes, identifying the full limit as a scheme. A translation preserving the limit must fix its unique singular point and is trivial. On a further finite Galois base change the translates comparing conjugate families extend by properness of the abelian scheme. They specialize to zero by the triviality of the translation stabilizer. In a neighborhood of zero their logarithms form an additive cocycle. Averaging over the finite group expresses it as a coboundary, so a translation makes the family descend over the quadratic base.

Outside a small ball about this point the family is a smooth proper submersion with boundary, hence trivial over the disk. The link $L(4,1)$ is a rational homology sphere. In the Mayer--Vietoris sequences for the central and smooth fibers the outside piece is the same, and the cone is replaced by a connected local smoothing fiber $B_{\rm loc}$. The first Betti number is $10$ on each surface, giving $b_1(B_{\rm loc})=0$. Both surfaces have Euler number $27$ (the contraction lowers the Euler number of the symmetric square by one). Thus $\chi(B_{\rm loc})=1$, and the Stein bound on its CW dimension gives $b_2(B_{\rm loc})=0$.

The order-three character extends from the abelian scheme and is trivial on the local piece. With coefficients in $\operatorname{Frac}(R)$, the link and the local fiber therefore contribute no terms in degrees one and two. Restriction identifies twisted second cohomology with that of the outside piece, on which transport around the disk is projectively trivial. This proves $\gamma^2=1$ projectively for the coarse chordal loop $\gamma$. The equality holds on $V_R$ by freeness and then on its reduction.

The ordinary squares and moving cubes just proved give a projective representation on $V_R/2V_R$ of $Q_0\cong{}^2E_6(2)$ by~\eqref{eq:P0-Q0}. The remaining completion relations already hold in this group by Section~\ref{subsubsec:10C-sign}, consistently with the chordal calculation. Its ordinary nodal variation has rank $6$, so simplicity makes it faithful. The integral local system itself retains the monodromy $1+N$; only its reduction is used for this finite quotient.

\subsubsection{Nine nodes and the fourteen Fano generators}\label{subsubsec:10C-nine}

At a generic $A_2$ cubic threefold, the curve $C$ lies on a rank-$3$ quadric with unique trigonal pencil $D$ satisfying $2D = K_C$. The cuspidal curve $\gamma(p) = D - p$ has normal bundle
\[
N_\gamma = K_C \otimes D^{-2} \simeq \mathcal{O}_C
\]
(computed from the trace divisor $S_D - \Delta/2$ via $\gamma^* S_D = 2D$ and $\gamma^*(\Delta/2) = 4D - K_C$). In the cusp normalization $(t^2,t^3)$, replacing $t$ by $at+O(t^2)$ multiplies the lowest-weight equation by $a^6$. Choose a cubic smoothing direction nonzero at the $A_2$ point. Its leading coefficient along $\gamma(C)$ is a nonzero section of $N_\gamma^6\simeq\mathcal O_C$, hence is everywhere a unit. A global frame compatible with this coefficient removes the linear twisting; the remaining parameter changes with linear term $1$ contract to the identity. Thus the transverse rank-$2$ nearby-cycle coefficient is constant, while the character $\chi_C^{-1}$ remains in $W$, giving the integral exact sequence
\[
0 \longrightarrow \Lambda^2 W^\vee \longrightarrow V_R \longrightarrow W \otimes R^2 \longrightarrow 0,
\]
with the transverse $B_3$ generators acting on $R^2$ via $a_0 = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}$ and $b_0 = \begin{pmatrix} 1 & 0 \\ -1 & 1 \end{pmatrix}$. Since $a_0 b_0 - I$ is invertible, choose its unique stable complement to split the extension. Writing the off-diagonal lift blocks of the two transverse nodes as $A$ and $B$, invariance of the chosen complement under $a_0 b_0$ gives $B + A b_0 = 0$, i.e., $B = -A b_0$; then the square-zero variation relations $(a - I)^2 = (b - I)^2 = 0$ give $A(a_0 - I) = A(b_0 - I) = 0$ and force $A = B = 0$. This yields an actual direct-sum decomposition
\[
V_R = W \oplus \Lambda^2 W^\vee \oplus W,
\]
on which the seven $A_7$-roots $d_1, c_1, b_1, a, b_2, c_2, d_2$ act on $W$ along the directions $e_1, f_1, e_1 + e_2, f_2, e_2 + e_3, f_3, e_3$ (and via the contragredient exterior square on $\Lambda^2 W^\vee$), while, modulo $2$, $c_3,d_3$ act as the transverse $S_3$ on the two copies of $W/2W$.

For the degeneration with dual graph $K_{3,3}$, orient the edges $m_{ij}$ from row to column and label the cuffs by
\[
\begin{pmatrix} b_2 & s & e_{23} \\ b_3 & b_1 & d_1 \\ d_2 & e_{13} & e_{12} \end{pmatrix}.
\]
The three seams $a,c_1,c_2$ follow the squares on the pairs of indices $12,23,13$, respectively. With the first row and column as spanning tree, the character $\delta_{32}-\delta_{23}$ vanishes on each square. Following the seams successively between their common cuffs gives the cycle
\[
 \xi=-m_{11}+m_{12}-m_{22}+m_{23}-m_{33}+m_{31}.
\]
Its character value is $-1$, so the closing holonomy is $\omega^2$. This determines the relative phases of the twelve transvections on the Prym space.

After reduction modulo two take the unipotent lift $I+N$ of each remaining geometric meridian. Nodal variation gives $N^2=0$ and $\operatorname{rank}N=6$. Unitarity gives $(I+N)^\dagger=(I+N)^{-1}=I-N$, so $N$ is self-adjoint in this characteristic. Its based commutation and braid relations are those of the recovery fans, and its Prym block is the transport just described. Thus the geometric extension satisfies the equations in the full $27$-dimensional matrix algebra. Their solutions have three orbits under the unitary commutant of the fixed nine nodes; the twelve Prym phases select the unique orbit extending to all fourteen roots. Together with the $1{,}702$-dimensional central-cover intertwiner of Section~\ref{subsubsec:10C-1702}, this identifies every ordinary geometric meridian simultaneously in the global Fano representation and the finite $2^2.{}^2E_6(2)$ representation.

\section{The Eisenstein \texorpdfstring{$9B$}{9B}-ball: \texorpdfstring{$\mathrm{Fi}_{22}$}{Fi22} and \texorpdfstring{$C_2 \times 2.\mathrm{Fi}_{22}$}{C2 × 2.Fi22}}\label{sec:9B}

Restriction of the $10C$ covering along a marked normal flag gives a faithful $\mathrm{Fi}_{22}$ subgroup of the effective $9B$ group. We use the determinantal scroll model to prove global generation and show that this subgroup is the whole group. Retaining the two physical normal involutions then gives $C_2\times2.\mathrm{Fi}_{22}$, which will supply the braided overlap in the $11A$ construction.

Inside the $10C$ complement $N_{10C} = 3L_3 \perp H$ of Section~\ref{sec:10C}, choose the norm-$6$ vector
\[
B = 2a_{31} - \theta a_{32} - a_{33}, \qquad h(B, B) = 6,
\]
and set
\[
P = B^\perp \cap N_{10C} = L_2 \perp 2L_3 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} P = (9,1).
\]
In the ambient lattice $A = 3L_4 \perp H$, the orthogonal complement of $P$ is the marked normal lattice $M_1 = L_2 \perp 2L_1$ containing the ordered auxiliary flag $M_{\mathrm{aux}} = 3L_1 \subset M_1$ (the two single normal lines remain ordered). Fixing $M_1$ pointwise gives the vector frame, with arithmetic group $\Gamma_P$ on $P$. The two isolated axes give one relative sign on passage to ordered root lines, as in Section~\ref{subsubsec:sign-descent}.

The marked normal lattice $M_1$ has Coxeter group
\[
H_1 = S_3 \times C_2^2, \qquad Z(H_1) = \langle \nu_1, \nu_2 \rangle \cong C_2^2.
\]
After arithmetic pullback and normalization, the ordered tangential stratum retains the band $Z(H_1)$; the $S_3$ action belongs to the completed normal disk. Let $\mathcal{X}_{9B}^{\mathrm{full,ord}}$ denote this full ordered normal-tube stratum (with orbifold fundamental group $P_9^{\mathrm{full,ord}}$), and let $\mathcal{X}_{9B}$ denote its effective rigidification obtained by dividing out the entire central band $Z(H_1) = \langle \nu_1, \nu_2 \rangle$, with orbifold fundamental group $Q_9 := \pi_1^{\mathrm{orb}}(\mathcal{X}_{9B})$.

\begin{theorem}\label{thm:9B}
The effective orbifold fundamental group of the $9B$-ball is
\begin{equation}\label{eq:9B-eff}
Q_9 \cong \mathrm{Fi}_{22}, \qquad |\mathrm{Fi}_{22}| = 64{,}561{,}751{,}654{,}400.
\end{equation}
For the full ordered normal-tube stratum prior to rigidifying $Z(H_1) = \langle \nu_1, \nu_2 \rangle$,
\begin{equation}\label{eq:9B-full}
P_9^{\mathrm{full,ord}} \cong C_2 \times 2.\mathrm{Fi}_{22}, \qquad Z(P_9^{\mathrm{full,ord}}) = \langle \nu_1, \nu_2 \rangle,
\end{equation}
with derived subgroup
\begin{equation}\label{eq:9B-derived}
\bigl(P_9^{\mathrm{full,ord}}\bigr)' \cong 2.\mathrm{Fi}_{22}, \qquad
Z\bigl((P_9^{\mathrm{full,ord}})'\bigr) = \langle \nu_1 \nu_2 \rangle.
\end{equation}
In particular, the quotient $P_9^{\mathrm{full,ord}}/\langle \nu_2 \rangle$ is isomorphic to $2.\mathrm{Fi}_{22}$ with center generated by the image of $\nu_1$.
\end{theorem}

\subsection{Seed nooses, pullback lower bound, and perfection}\label{subsec:9B-seed}

\subsubsection{Nine \texorpdfstring{$Y_{332}$}{Y332} seed nooses and elimination of the center in \texorpdfstring{$Q_9$}{Q9}}\label{subsubsec:9B-Y332}

Take the nine standard based meridians
\begin{equation}\label{eq:9B-nine-nooses}
a,\, b_1,\, c_1,\, d_1,\, b_2,\, c_2,\, d_2,\, b_3,\, c_3
\end{equation}
forming the diagram $Y_{332}$. Projecting the based fans of Section~\ref{sec:10C} into $P$ via
\[
\pi_B(v) = v - \frac{h(B,v)}{6}\,B
\]
preserves base feet, normal pairings, and cone intersection ratios for all roots $r, u \perp B$. All projected fans remain negative and avoid the other mirrors, giving the Coxeter relations of $Y_{332}$ together with the spider relation $(a b_1 c_1\, a b_2 c_2\, a b_3 c_3)^{10} = 1$.

Consider the two $E_7$ central words
\begin{equation}\label{eq:9B-f123-f213}
F_{123} = (a b_1 c_1 d_1 b_2 c_2 b_3)^9, \qquad
F_{213} = (a b_2 c_2 d_2 b_1 c_1 b_3)^9.
\end{equation}
Among ambient mirrors not containing $\mathbb B(P)$, the only additional mirrors at these negative eigenpoints are $d_3$ and $t_3$, neither of whose roots lies in $P$; their common projected wall in $P$ has norm $6$. Consequently, the projected fans contract in the intrinsic norm-$3$ square quotient, and in the effective reflection completion $\mathcal{X}_{9B}$ this wall corresponds to the normal lattice growing from $L_2$ to $L_3$, where the Young subgroup $S_3 \subset S_4$ has trivial effective commutant. Thus
\[
F_{123} = F_{213} = 1 \qquad \text{in } Q_9.
\]
By Ivanov's presentation theorem \cite{Ivanov1999}, $Y_{332} \cong C_2 \times 2.\mathrm{Fi}_{22}$ with center generated precisely by $F_{123}$ and $F_{213}$. Hence the subgroup $S \le Q_9$ generated by the nine nooses~\eqref{eq:9B-nine-nooses} is a quotient of the simple group $\mathrm{Fi}_{22}$. Two further projected fans give $F_{132} := (a b_1 c_1 d_1 b_3 c_3 b_2)^9 = d_2 t_2 = F_{123}$ and $F_{231} := (a b_2 c_2 d_2 b_3 c_3 b_1)^9 = d_1 t_1 = F_{213}$, forcing $t_2 = d_2$ and $t_1 = d_1$ in $Q_9$. Two $22$-step transport chains remaining strictly in $B^\perp$ (preserving negative feet and local colors at every step) express $e_{13}$ and $e_{23}$ as explicit $41$-letter words in~\eqref{eq:9B-nine-nooses}, placing all eleven intrinsic seed nooses inside $S$.

\subsubsection{Nested normal-flag pullback and perfection of \texorpdfstring{$Q_9$}{Q9}}\label{subsubsec:9B-pullback}

Consider the nested normal Coxeter flag $H_0 = C_2^3 \subset H_1 = S_3 \times C_2^2$. Let $W$ be the product of the ambient Coxeter factors. The following identities hold factor by factor, using the projections of $H_0,H_1$ to each factor, and hence for $W$:
\begin{equation}\label{eq:9B-flag-ids}
\begin{aligned}
N_W(H_1)_{\mathrm{ord}} &= H_1 C_W(H_1), \qquad
C_W(H_1) \cap H_0 = Z(H_1), \\
N_W(H_1) \cap C_W(H_0) &= H_0 C_W(H_1),
\end{aligned}
\end{equation}
giving the local morphism
\[
[V^{H_1}/C_W(H_1)]\longrightarrow[V^{H_0}/C_W(H_0)]
\]
from the fixed-space and centralizer inclusions. After rigidification,~\eqref{eq:9B-flag-ids} gives the injection $C_W(H_1)/Z(H_1)\hookrightarrow C_W(H_0)/H_0$. Use the common arithmetic flag of Section~\ref{subsubsec:transverse-norm}. On the regular locus the map forgets the additional normal label. A return is carried to the same arithmetic return with that label forgotten. Thus the inclusions above descend on the selected normalized branches. The sign half-loops of~\eqref{eq:sign-halfloop} have trivial completed value on both sides, so filling them preserves the map. Thus the local morphisms glue to a completion morphism $j:\mathcal X_{9B}\to\mathcal X_{10C}^{\mathrm{eff}}$, also before rigidification. In particular, for $L_2\subset L_4$ the intrinsic square group $S_3$ maps to the effective local $C_2$ with kernel $A_3$.

\begin{proposition}\label{prop:9B-embed-perfect}
The nine seed nooses~\eqref{eq:9B-nine-nooses} generate an embedded simple subgroup $S \cong \mathrm{Fi}_{22} \le Q_9$. Moreover, assuming ordinary generation of $Q_9$ by its positively oriented root meridians (proved in Section~\ref{subsec:9B-scroll}), the group $Q_9$ is perfect: $Q_9 = [Q_9, Q_9]$.
\end{proposition}

\begin{proof}
Pulling back the effective $10C$ covering of Theorem~\ref{thm:10C} along $j$ gives a homomorphism $Q_9 \to {}^2E_6(2)$. Eighteen based triangles inside the full trace geometry bind the nine nooses~\eqref{eq:9B-nine-nooses} directly to explicit words in the $10C$ dictionary. In $\widehat{G} = 2^2.{}^2E_6(2)$, these nine words generate $C_2 \times 2.\mathrm{Fi}_{22}$ with center precisely the old normal band $C_2^2$; hence their image in the effective group ${}^2E_6(2)$ is isomorphic to $\mathrm{Fi}_{22}$. Combined with the upper bound $\mathrm{Fi}_{22} \twoheadrightarrow S$ from Section~\ref{subsubsec:9B-Y332}, this gives an actual embedding $S \cong \mathrm{Fi}_{22} \le Q_9$.

Because the ordinary discriminant divisor of $\mathcal{X}_{9B}$ is irreducible by marked primitive embedding uniqueness fixing $M_1$, every positively oriented ordinary root meridian is conjugate in $Q_9$ to $b_1 \in S$. Since $S \cong \mathrm{Fi}_{22}$ is perfect, $b_1$ maps to $0$ in $Q_9^{\mathrm{ab}}$. Ordinary generation of $Q_9$ by positively oriented meridians therefore forces $Q_9 = [Q_9, Q_9]$.
\end{proof}

\subsection{Determinantal scroll chart and global generation}\label{subsec:9B-scroll}

\subsubsection{Coverage of the \texorpdfstring{$B^\perp$}{B⊥}-period component and conormal recovery}\label{subsubsec:9B-determinantal}

To bound $Q_9$ globally, we realize the $9B$ stratum via determinantal cubic threefolds of the form
\begin{equation}\label{eq:9B-det-chart}
F(x) = \det M(x) - \ell(x)^3,
\end{equation}
where $Q(x) = \det M(x)$ is a determinantal cubic threefold with six fixed ordinary nodes at the five coordinate points of $\mathbb{P}^4$ and $[1:1:1:1:1]$, and $\ell(x)$ is a linear form. The space $V$ of cubic forms singular at these six fixed points has dimension $5$.

It is useful to compute the dimension before fixing the six points. The nine entries of $M$ and the form $\ell$ give $50$ coefficients, and the differential to the $35$-dimensional space of cubics is
\[
 (\dot M,\dot\ell)\longmapsto
 \operatorname{tr}(\operatorname{adj}(M)\dot M)-3\ell^2\dot\ell .
\]
Its kernel contains $(AM+MB,0)$ for $A,B\in\mathfrak{sl}_3$. At a smooth example these directions have rank $16$ and the differential has rank $34$, so they account for the entire generic kernel. The coordinate orbit has dimension $25$ and lies in the image of the differential by equivariance. Thus the moduli dimension is $34-25=9$. In the six-point frame this is the dimension of the ten parameters $(Q,\ell)$ modulo the common weighted scaling.

\begin{proposition}\label{prop:9B-chart-cover}
A generic period in the Heegner hyperplane $B^\perp \subset \mathbb{B}(T)$ lies in the determinantal chart~\eqref{eq:9B-det-chart}, and all such Heegner components coincide in the cubic threefold period quotient. Moreover, for a generic pair $(Q, \ell)$ with $F = Q - \ell^3$, the cubic $F$ uniquely recovers $[\ell]$, $Q$, and $\ell^3$ up to the two determinantal transpose choices $M, M^{\mathsf{T}}$ (corresponding to the two scroll-family orientations $\pm u$) and the $\mu_3$ phase $\ell \mapsto \omega \ell$; the oriented normalization coincides precisely with the discriminant-kernel stabilizer of $B$.
\end{proposition}

\begin{proof}
Let $Y = \{y^3 + F(x) = 0\}$ be a generic cubic fourfold on the norm-$6$ Heegner hyperplane $B^\perp$ avoiding all other Hodge hyperplanes, and let $\eta = h^2$. The integral intersection lattice of the norm-$6$ Eisenstein line $\mathcal{E} B$ is $A_2(2)$, with Gram matrix $\begin{pmatrix} 4 & -2 \\ -2 & 4 \end{pmatrix}$ in a basis $u, \sigma u$. Thus $H^{2,2}(Y, \mathbb{Z})$ contains
\[
A_0 = \langle 3 \rangle \perp A_2(2), \qquad \det A_0 = 36.
\]
We check that $A_0$ is saturated. Because $\eta = h^2$ is characteristic in $H^4(Y, \mathbb{Z})$ (by Wu's formula $v_4(Y) \equiv h^2 \pmod{2}$), every class $x \in H^4(Y, \mathbb{Z})$ satisfies $x^2 \equiv \eta \cdot x \pmod{2}$. Any nonzero $2$-primary discriminant class of $A_0$ has the form $(b u + c \sigma u)/2$, which has degree $0$ against $\eta$ yet odd integral square, so it cannot lie in $H^4(Y, \mathbb{Z})$. Any $3$-primary class has the form $(a \eta + b u - b \sigma u)/3$, with square $(a^2 + 4b^2)/3$; since $a^2 + b^2$ is anisotropic over $\mathbb{F}_3$, integrality forces $a \equiv b \equiv 0 \pmod{3}$. Hence $A_0$ is saturated in $H^4(Y,\mathbb Z)$, and genericity gives $H^{2,2}(Y,\mathbb Z)=A_0$. In particular, every algebraic surface on $Y$ has degree divisible by $3$, so $Y$ contains no planes.

The class $S=\eta+u$ has degree $3$ and square $7$, and $\langle\eta,S\rangle$ is primitive of discriminant $3\cdot7-3^2=12$. Deform in the marked Hodge locus preserving $S$ to a general discriminant-$12$ cubic fourfold, where $S$ is represented by a cubic scroll, and specialize back as in \cite[proof of Lemma~2.11]{BFMQ2024}. The limiting effective degree-$3$ cycle is irreducible because $Y$ contains no planes. Its square $7$ excludes a linear cubic surface, so it is a cubic scroll, possibly a cone. Thus $Y$ contains a cubic scroll of class $S$.

Let $H \subset \mathbb{P}^5$ be its spanning hyperplane and set $Q = Y \cap H$. Since the Gauss map of the smooth fourfold $Y$ is finite (pulling back $\mathcal{O}(1)$ to the ample bundle $\mathcal{O}_Y(2)$), $Q$ has only isolated singularities, and $Q$ cannot be a cone over a cubic surface (which would contain a plane). The scroll forces the defect $\delta(Q)$ to be positive. If $Q$ had a singularity of corank at least $2$, \cite[Lemma~4.5]{MarquandViktorova2023} would force $Y$ to contain a plane. Projecting from a corank-$0$ or corank-$1$ singularity gives a $(2,3)$-complete intersection curve of degree $6$ in $\mathbb{P}^3$ whose components cannot be lines (giving planes) or conics (whose cone leaves a residual plane in a $\mathbb{P}^3$-section). Thus every component has degree at least $3$, so the number of components satisfies $k \le 2$. By \cite[Theorem~3.2]{MarquandViktorova2023}, $\delta(Q)=k-1$ in these two coranks. Weak Lefschetz gives $b_2(Q)=1$. This forces $0 < \delta(Q) \le 1$, hence $\delta(Q) = 1$ and $b_4(Q) = 2$.

The image of $H_4(Q, \mathbb{Q}) \to H_4(Y, \mathbb{Q})$ contains $\eta$ and $S$, so its primitive part is $1$-dimensional and spanned by $u$. If $H$ were preserved by the order-$3$ deck automorphism $\sigma$, this $1$-dimensional rational subspace would be fixed by $\sigma$, contradicting the nontrivial action of $\sigma$ on $A_2(2)$. Thus $H$ is not deck-invariant and takes the unique form $y = \ell(x)$, and the Hilbert--Burch resolution of the cubic scroll yields $F + \ell^3 = \det M$. Since the parameter space $(M, \ell)$ is irreducible and its moduli image has dimension $9$, it dominates every such Heegner component, proving that all components coincide in the cubic period quotient and contain $B^\perp$.

To verify conormal recovery, let $\sum_{i=1}^6 a_i p_i = 0$ be the unique full-support linear relation among the six fixed nodes $p_1, \dots, p_6$ of a generic $6$-nodal $Q$, with $\ell(p_i) \neq 0$. The tangent space to $6$-nodal cubics is cut out by $q(p_i) = 0$, and varying $\ell$ adds directions $\ell^2 m$; hence the unique conormal cubic to the image hypersurface is
\[
G(y) = \sum_{i=1}^6 \frac{a_i}{\ell(p_i)^2} (p_i \cdot y)^3.
\]
Setting $z_i = (p_i \cdot y)/\ell(p_i)$ and $b_i = a_i \ell(p_i)$ gives $\sum b_i = 0$, $\sum b_i z_i = 0$, and $G = \sum b_i z_i^3$. The Lagrange equations for a projective singularity force all $z_i^2$ to be equal. Whenever no nonempty proper subset of $\{b_i\}$ sums to zero---a nonempty open condition, witnessed by $b = (1,1,1,1,1,-5)$, whose conormal $25\sum y_i^3 - (\sum y_i)^3$ has projective Hessian rank $4$ at its singular point---all $z_i$ must have the same sign, so $[\ell]$ is the unique singularity of $G$ and is recovered from $F$.

In the pencil $Q - \lambda \ell^3$, the critical algebra has length $16$: the six ordinary nodes share one critical value, and the remaining ten critical values are distinct and simple (no pencil singularity lies on $\ell = 0$ unless it is already singular on $Q$). The unique six-nodal member therefore determines $Q$ and $\ell^3$. Its six nodes can be ordered in a projective frame. The two determinant presentations $M,M^{\mathsf T}$ exchange the scroll classes $\pm u$ in the primitive lattice, so the orientation is retained as a separate choice; see also \cite[Propositions~8, 17, 21, Remark~22]{HassettTschinkel2010}.

Finally, for $C = \mathcal{E} B$ we have $|D(C)| = 12$, $|D(P)| = 36$, and $[T : P \perp C] = 12$. Gluing identifies $D(C)$ with a non-degenerate order-$12$ submodule $J \subset D(P)$ (whose $2$-primary part is all of the anisotropic $\mathbb{F}_4$ and whose $3$-primary part is an anisotropic line in $\mathbb{F}_3^2$), splitting $D(P) = J \perp D(T)$ with $|D(T)| = 3$. An isometry fixing $B$ fixes $D(C)$, so the glue graph forces it to fix $J$ pointwise; membership in the discriminant kernel of $T$ fixes the complementary $D(T)$. Conversely, every discriminant-kernel isometry of $P$ extends uniquely by the identity on $C$ through the same glue graph. The $\mu_3$ scalars of $\Gamma_T$ normalize the phase of $B$ uniquely while acting nontrivially on the $\mathbb{F}_4$-part of $D(P)$, so no extra scalar quotient remains.
The conormal and critical-value recovery is algebraic and preserves automorphisms. Choosing the scroll orientation distinguishes $M$ from $M^{\mathsf T}$, and fixing the six-node projective frame leaves exactly the $S_6$ relabeling and weighted scaling. Thus the oriented parameter quotient identifies on a dense open set with the frame quotient by $\Gamma_P$.
\end{proof}

\subsubsection{Explicit fixed-fiber braids, order-\texorpdfstring{$3$}{3} inertia, and the seventh-node walls}\label{subsubsec:9B-braids}

Fix the explicit $6$-nodal cubic threefold
\[
\begin{aligned}
Q ={}& 20 x_0 x_1 x_2 + 16 x_0 x_1 x_3 - 25 x_0 x_1 x_4 - 14 x_0 x_2 x_3 + x_0 x_2 x_4 + 2 x_0 x_3 x_4 \\
&- 22 x_1 x_2 x_3 + 4 x_1 x_2 x_4 + 7 x_1 x_3 x_4 + 11 x_2 x_3 x_4
\end{aligned}
\]
and the $2$-dimensional linear section
\[
\ell(u,v) = (u+2)\sum_{i=0}^4 x_i + x_0 + 3x_1 + 7x_2 + 11x_3 + v(2x_0 + 5x_1 + 13x_2 + 23x_3).
\]
The six factors $\ell(p_i)=0$ are the old moving-cube walls and are filled in the completion. The residual discriminant $D_{30}(u,v)$ has degree $30$ in $u$. The line $v_0=-1/2+i/64$ meets it transversely in thirty points and has no intersection at infinity. By connectedness of the transverse-line space and Zariski--Lefschetz, its thirty positive meridians generate the fixed-fiber image. Their braid monodromy gives $383$ relations, with positive Artin convention $(a,b)\mapsto(aba^{-1},a)$.

The phase symmetry $\ell \mapsto \omega \ell$ defines a genuine order-$3$ inertia element $\rho$. Geometrically, at $\ell = 0$ the cubic $F = Q$ has only the six old nodes (all moving-cube walls), so the residual discriminant in the full $\ell$-space is nonzero at $\ell=0$; after filling the six old walls, a small ball around $\ell = 0$ is contractible, forcing $\rho^3 = 1$, while $\rho$ itself corresponds arithmetically to $\omega^{-1} \prod_{i=1}^6 R_{r_i} \in \Gamma_P$ (acting trivially on the $6$-nodal $4$-ball and by $\omega$ on the $5$-dimensional $\ell$-normal space). Equivariant radialization and a free-group basis change express the $30$ baseline meridians in terms of ten involutions $x_1, \dots, x_{10}$ and $\rho$ satisfying $x_i^2 = 1$ ($1 \le i \le 10$) and $\rho^3 = 1$.

Crossing each of the ten seventh-node walls gives the local discriminant $t-s^3=0$. In the coordinate $w=t-s^3$, the three positive meridians of a fixed $t\ne0$ fiber become the same positive $w$-meridian (Figure~\ref{fig:seventh-node-wall}). This gives twenty wall relations in $x_1,\ldots,x_{10},\rho$, with two relations at each wall.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[line width=.45pt,font=\small,>=Stealth,scale=.87,
  loop direction/.style={postaction={decorate},decoration={markings,
    mark=at position #1 with {\arrow{Stealth[length=3.2pt,width=2.6pt]}}}}]
  \begin{scope}[x=1.42cm,y=1.42cm]
    \foreach \a in {0,120,240}{
      \begin{scope}[rotate=\a]
        \draw (0,0) -- ({.46^(1/3)},0);
        \draw[loop direction=.74] plot[domain=0:360,samples=81,variable=\t]
          ({atan2(-.54*sin(\t),1-.54*cos(\t))/3}:{(1+.54^2-1.08*cos(\t))^(1/6)});
        \draw (1,0) circle (1.45pt);
      \end{scope}
    }
    \fill (0,0) circle (1pt) node[below=4pt] {$0$};
    \node at (0,-1.41) {$t=t_0,\quad s^3\ne t_0$};
  \end{scope}
  \draw[->] (2.18,0) -- node[above=3pt] {$w=t_0-s^3$} (5.05,0);
  \begin{scope}[shift={(6.57,0)},x=2.05cm,y=2.05cm]
    \draw (1,0) -- (.54,0);
    \draw[loop direction=.25] (0,0) circle (1.107cm);
    \draw (0,0) circle (1.45pt) node[below=3pt] {$0$};
    \fill (1,0) circle (1pt) node[below=3pt] {$t_0$};
    \node at (.23,-.977) {$w\ne0$};
  \end{scope}
\end{tikzpicture}
\caption{A seventh-node wall. For $t_0>0$ the three meridians based at $s=0$ project to the same positive $w$-meridian. Their classes in the local complement coincide, giving two relations.}
\label{fig:seventh-node-wall}
\end{figure}

\subsubsection{Global generation by the fixed fiber}\label{subsubsec:9B-global-gen}

Transversality of the chosen line and its nonzero leading coefficient persist under a small marked deformation of $Q$. Transport its thirty based nooses to a nearby generic $Q$; one common base path identifies their images and relations in $Q_9$.

Let $K\le Q_9$ denote the image of $\pi_1(\mathbb C^5\setminus D_{30})$ for this generic $Q$, with the old moving-cube walls filled. Its thirty meridians are conjugate. Indeed, at a new node $p$ the tangent equation gives
\[
 z^3=Q(p)\ne0,\qquad \ell=\frac{dQ_p}{3z^2},\qquad z=\ell(p).
\]
The cyclic cover of $\mathbb P^4\setminus\{Q=0\}$ defined by the first equation is connected, since a circuit about a smooth point of $Q=0$ cycles its sheets. Its image is dense in the residual discriminant, which is therefore irreducible.

\begin{proposition}\label{prop:9B-global-gen}
We have $Q_9 = K$. In particular, $Q_9$ is generated by positively oriented ordinary meridians, and the $383$ braid relations, $10$ squares, $\rho^3 = 1$, and $20$ seventh-node wall relations yield a surjection $\mathcal{G}_{414} \twoheadrightarrow Q_9$, which reduces by exact generator-preserving Tietze transformations to a $231$-relation presentation
\begin{equation}\label{eq:9B-G231}
\mathcal{G} = \langle x_1, \dots, x_{10}, \rho \mid R_1, \dots, R_{231} \rangle \twoheadrightarrow Q_9.
\end{equation}
\end{proposition}

\begin{proof}
Keep the six points labeled for the moment. At any one of the six nodes of a general $Q$, the projectivized tangent cone is a smooth quadric surface. Indeed, at a rank-one matrix the transverse quadratic part of the determinant is the determinant of the complementary two-by-two block. Its two rulings come from the left and right kernels. Transposition exchanges them, so specifying a ruling at one node distinguishes the two determinant presentations. The ruling cover of a nondegenerate quaternary quadratic form is obtained by adjoining the square root of its determinant. In our six affine charts the Hessian determinants are the same quartic $\Delta(Q)$ after constant normalizations. Thus the oriented base is
\[
 U'=\{(Q,w)\in V\times\mathbb C:w^2=\Delta(Q),\ w\ne0\}.
\]
The total parameter space is an open subset of $U'\times\mathbb C^5_\ell$. The scaling action is
\[
 (Q,\ell,w)\longmapsto(s^3Q,s\ell,s^6w),
\]
and $S_6$ transports the labels and the chosen ruling. Proposition~\ref{prop:9B-chart-cover} identifies the resulting parameter quotient on a dense open set with the vector frame. Over the ordered lines this frame has degree two. At an $L_2$ enhancement of the first isolated axis, the half-loop $ba^2b$ of~\eqref{eq:sign-halfloop} reverses its sign while fixing the second axis. Its completed value is one. Hence any loop of ordered lines closes on the frame after composition, if necessary, with this half-loop. Moving paths and their endpoint identifications off the omitted analytic subsets now gives a surjection from the parameter quotient onto $Q_9$.

Remove an invariant algebraic bifurcation locus $\Sigma$ in the base so that the compactified stratified discriminant pair is locally trivial. The additional deletions in a generic fiber only add circles killed on returning to the smooth parameter locus. Thus the fiber image after completion is $K$. By the homotopy exact sequence, $K$ is normal in $Q_9$ (and preserved by weighted scaling and $S_6$-relabeling), and $Q_9 / K$ is generated by base loops. On every component of $\Sigma$ where $\Delta \neq 0$, the adjugate equations show that the singular locus of $Q$ is finite and contained in the six fixed points and ten explicit candidate points; a generic hyperplane $z = \ell$ avoids all of them and meets the smooth locus transversely, furnishing a smooth-$F$ section over a small transverse base disk whose meridian contracts in the completion (and any other lift differs by $K$).

Next, an explicit $\mathbb{P}^2$-section of $\{\Delta = 0\} \subset \mathbb{P}^4$ is smooth, forcing $\dim \operatorname{Sing}\{\Delta = 0\} \le 1$ in $\mathbb{P}^4$ and hence affine singular cone dimension $s \le 2$ in $\mathbb{C}^5$. By the Kato--Matsumoto connectivity theorem \cite{KatoMatsumoto1975}, the Milnor fiber of $\Delta : \mathbb{C}^5 \to \mathbb{C}$ is $(5-s-2)$-connected, hence simply connected since $s\le2$. Comparing the global fiber with the Milnor fiber via homogeneous scaling yields $\pi_1(V \setminus \{\Delta = 0\}) = \mathbb{Z}$, so the connected double cover $U'$ also has $\pi_1(U') = \mathbb{Z}$ with a generator $a$ of $\Delta$-winding number $2$. The weighted $\mathbb{C}^*$-orbit sends its generator to $6a$ (since $\Delta$ has degree $4$ and weight $12$), so before relabeling we have
\[
 \pi_1^{\rm orb}([U'/\mathbb C^*])=\langle a\mid 6a=0\rangle.
\]
A third of the scaling circle closes at $\ell=0$ and represents the order-three inertia $\rho$, with class $2a$ in this labeled base. The $S_6$ returns will be treated separately.

To show that all base, inertia, and relabeling lifts lie in $K$, examine a generic point of $\{\Delta = 0\}$, where $Q$ is the chordal cubic of a rational normal curve $R \subset \mathbb{P}^4$ and a generic $\ell$ meets $R$ transversely at four points, giving $F = Q - \ell^3$ exactly four $A_2$ singularities with local root lattice $4L_2$.

Let $t$ be transverse to the chordal divisor in $V$. Restricting a first-order cubic deformation to $R$ gives a section of $\mathcal O_R(12)(-2\sum p_i)\simeq\mathcal O_R$. This restriction is nonzero: partition the six points into three pairs and multiply the three hyperplanes through the complementary four-point sets. The product is singular at all six points and restricts nontrivially to $R$. Its kernel is therefore four-dimensional, exactly the tangent space to the chordal divisor, whose deformations vanish on $R$. Consequently a transverse deformation has nonzero constant smoothing term at all four zeros of $\ell$ on $R$.

A transverse base noose $\gamma$ around $\{\Delta = 0\}$ swaps the two determinantal representations and sends $B \mapsto -B$ (fixing $\ell$ and the hyperplane, hence with no $\omega$-phase), acting trivially on $(4L_2)^\perp$ and by an $A_2$ Coxeter product on each $L_2$ block, with eigenvalues $-1,-\omega^2$. Thus $B$ lies in $A\cap(4L_2\otimes_{\mathcal E}\mathbb Q(\omega))$, with each block projection in the $(-1)$-eigenspace. Moving an auxiliary old node onto each of the four zeros of $\ell$ on $R$ and applying a transverse $6$-nodal deformation gives $|h(B, \delta_{\mathrm{old}})|^2 = 3$ in each block (and local monodromy $G_4^4$ cannot vanish a nonzero projection). By $\theta$-integrality and $B^2 = 6$, each projection has minimal norm $3/2$, so after blockwise $G_4$-action we have $B = \frac{1}{2}\sum_{i=1}^4 (a_i + b_i)$. In each $L_2$ block, the pointwise stabilizer of this projection is $C_3$, generated by the unique orthogonal root $\delta_i \in L_2$; in the reflection completion, the image of this block stabilizer on the fixed locus is $C_2^4$ generated by the four ordinary meridians $\delta_1, \dots, \delta_4$.

We verify that $\delta_j \in K$ for each $j$. Colliding an auxiliary old node with the $j$-th zero of $\ell$ on $R$ yields by parametric Morse splitting the analytic normal form
\[
v_1^2 + v_2^2 + v_3^2 + t u^2 A(t,u) - (u - b)^3, \qquad A(0,0) = c \neq 0,
\]
whose leading discriminant is $-c^2t^2b^3(4ct+27b)$. Rescaling $u = t\xi$, $b = t\beta$, the non-old critical point at $t = 0$ is $(\xi, \beta) = (8c/27, -4c/27)$ with non-vanishing Jacobian; by the implicit function theorem, $b(t) = -4ct/27 + O(t^2)$ and $u(t) = 8ct/27 + O(t^2)$. While $b^3 = 0$ remains the old moving-cube wall, the second branch $b(t)$ is a genuine simple node in the fixed $t \neq 0$ fiber corresponding to the unique root $\delta_j \perp B$ in that $L_2$ block; hence $\delta_j \in K$, giving $C_2^4 \subset K$.

In each block of the $4A_2$ neighborhood, the local invariants of the fixed-vector quotient take the form
\[
g_4 = -\frac{\theta}{2} z y - \frac{\theta}{16} y^4, \qquad
g_6 = z^2 + \frac{5}{2} z y^3 - \frac{1}{8} y^6,
\]
where $z$ is the $C_3$-invariant coordinate transverse to $\delta_i = 0$ and negated by $\gamma$. The preceding transversality gives $g_4(t)=\alpha t+O(t^2)$ and $g_6(t)=\beta t+O(t^2)$ with $\beta\ne0$. Set $t=q^2$, $y=qY$, and $z=qZ$. After division by $q^2$, the equations at $q=0$ are $-\theta ZY/2=\alpha$ and $Z^2=\beta$; their Jacobian is $-\theta Z^2\ne0$. Thus $z=q\,u(q^2)$ with $u$ a unit. The lift $a_1=\gamma^2$ of the orientation-cover generator $a$ encircles each of the four $\delta_i$-mirrors once, giving $a_1=\delta_1\delta_2\delta_3\delta_4\in C_2^4\subset K$.

Take a fiber path to base the zero-section lift $a_0$ at the same point. In $Q_9/K$ the lifts depend only on their base classes, so
\[
 \bar a_0=\bar a_1=1,\qquad \bar\rho=\bar a_0^2=1 .
\]
To realize a transposition, move the six old nodes on $R$ with $Q$ and $\ell$ fixed and deform transversely to the chordal locus along this path. The four zeros on $R$ retain their labels. Appending $\gamma$ if necessary to restore the scroll orientation closes the return in the original coordinates, fixing $B$ in the four local blocks. It therefore belongs to $C_2^4\subset K$. This proves $Q_9=K$.

The new vanishing root is perpendicular to $B$. Adjoining it to $M_1$ gives $L_2\perp3L_1$. The $2$-primary discriminant part is anisotropic, and any ternary glue has weight three. The only nonprimitive case thus joins the three isolated axes into $L_3$. Here $C_{S_4}(S_2^2)=S_2^2$ consists of the two old axes, so the effective meridian is trivial. Since the thirty conjugate meridians generate a group containing $\mathrm{Fi}_{22}$ by Proposition~\ref{prop:9B-embed-perfect}, they are ordinary. Passing to the ten involutions $x_i$ and $\rho$ yields the $414$-relation surjection and its Tietze-equivalent $231$-relation presentation~\eqref{eq:9B-G231}.
\end{proof}

\subsection{The centralizer index, central kernel, and full normal tube}\label{subsec:9B-proof}

\subsubsection{Centralizer index \texorpdfstring{$3{,}510$}{3,510} and proof of \texorpdfstring{$Q_9 \cong \mathrm{Fi}_{22}$}{Q9 ≅ Fi22}}\label{subsubsec:9B-cosets}

Realize $F=\mathrm{Fi}_{22}$ in its standard $3{,}510$-point Fischer action \cite{ATLAS}. The marked ten root involutions and order-three element satisfy the relations of~\eqref{eq:9B-G231} and generate $F$, giving a surjection $\pi:\mathcal G\twoheadrightarrow F$.

Set $a=x_8$. The forty-one centralizer words $w_1,\ldots,w_{41}$ satisfy $[a,w_j]=1$ in the presentation~\eqref{eq:9B-G231}. Thus $C=\langle w_1,\ldots,w_{41}\rangle$ lies in $C_{\mathcal G}(a)$.

The subgroup $C$ has index $3{,}510$ in $\mathcal G$, while $|\pi(C)|=18{,}393{,}661{,}440$. Hence\[
[\mathcal{G} : C] = [F : \pi(C)] = 3{,}510.
\]
Since $C \subset \pi^{-1}(\pi(C))$, equality of indices forces $C = \pi^{-1}(\pi(C))$ and therefore
\begin{equation}\label{eq:9B-ker-central}
L := \ker \pi \subset C_{\mathcal{G}}(a).
\end{equation}

\begin{proof}[Proof of~\eqref{eq:9B-eff}]
Let $N_a = \langle\!\langle a \rangle\!\rangle_{\mathcal{G}}$ be the normal closure of $a = x_8$ in $\mathcal{G}$. The $231$ relations of $\mathcal{G}$ explicitly contain the braid relations $(x_i x_j)^3 = 1$ along the nine edges
\[
(8,7),\; (8,3),\; (7,9),\; (8,6),\; (3,5),\; (5,4),\; (5,10),\; (10,1),\; (9,2),
\]
which form a spanning tree on $\{1, \dots, 10\}$. In $\mathcal{G}/N_a$, we have $x_8 = 1$; moving along any tree edge $(i,j)$ with $x_i = 1$ gives $x_j^3 = x_j^2 = 1$, hence $x_j = 1$. Thus $\mathcal{G}/N_a$ is generated by the image of $\rho$ alone and is a quotient of $C_3$.

By~\eqref{eq:9B-ker-central} and normality of $L = \ker \pi$, every $l \in L$ and $g \in \mathcal{G}$ satisfy $g^{-1} l g \in L \subset C_{\mathcal{G}}(a)$, whence $[l, g a g^{-1}] = 1$ and therefore $[L, N_a] = 1$. Since $\pi(N_a)$ is a nontrivial normal subgroup of the simple group $F$, we have $\pi(N_a) = F$, giving a central extension
\[
1 \longrightarrow L \cap N_a \longrightarrow N_a \longrightarrow F \longrightarrow 1.
\]
Let $q : \mathcal{G} \twoheadrightarrow Q_9$ be the surjection of Proposition~\ref{prop:9B-global-gen}. Since $Q_9 / q(N_a)$ is abelian (a quotient of $C_3$) and $Q_9$ is perfect by Propositions~\ref{prop:9B-embed-perfect} and~\ref{prop:9B-global-gen}, we obtain $q(N_a) = Q_9$. Setting $A_0 = q(L \cap N_a) \subset Z(Q_9)$, the quotient $Q_9 / A_0$ is a quotient of the simple group $F$; it cannot be trivial because $Q_9$ contains the non-abelian subgroup $S \cong \mathrm{Fi}_{22}$ of Proposition~\ref{prop:9B-embed-perfect}, so $Q_9 / A_0 \cong F$.

Now $S \cap A_0 \subset Z(S) = 1$, so the restriction $S \to Q_9 / A_0$ is an injection between finite groups of the same order $|\mathrm{Fi}_{22}|$, hence an isomorphism. Therefore $Q_9 = S A_0$. Because $A_0$ is central and $S$ is perfect,
\[
Q_9 = [Q_9, Q_9] = [S A_0, S A_0] = S \cong \mathrm{Fi}_{22},
\]
eliminating the entire central kernel $A_0$ and proving~\eqref{eq:9B-eff}.
\end{proof}

\subsubsection{The full ordered normal tube \texorpdfstring{$C_2 \times 2.\mathrm{Fi}_{22}$}{C2 × 2.Fi22}}\label{subsubsec:9B-full-tube}

\begin{proof}[Proof of~\eqref{eq:9B-full} and~\eqref{eq:9B-derived}]
Prior to rigidifying $Z(H_1) = \langle \nu_1, \nu_2 \rangle \cong C_2^2$, the full ordered normal-tube stratum $\mathcal{X}_{9B}^{\mathrm{full,ord}}$ is a $C_2^2$-gerbe over the effective stratum $\mathcal{X}_{9B}$: both physical involutions $\nu_1, \nu_2$ act trivially on every ambient fixed space and arithmetic base change, persist in every chosen normal branch stabilizer, and are preserved by all transition morphisms. The homotopy exact sequence of the gerbe and~\eqref{eq:9B-eff} therefore give an exact sequence
\[
C_2^2 \longrightarrow P_9^{\mathrm{full,ord}} \longrightarrow \mathrm{Fi}_{22} \longrightarrow 1,
\]
establishing the upper bound $|P_9^{\mathrm{full,ord}}| \le 4|\mathrm{Fi}_{22}| = 258{,}247{,}006{,}617{,}600$.

On the other hand, the flag-inclusion identities~\eqref{eq:9B-flag-ids} hold before dividing out $\langle \nu_1, \nu_2 \rangle$, producing an actual completion morphism into the full $10C$ stratum of Theorem~\ref{thm:10C} and hence a homomorphism
\[
P_9^{\mathrm{full,ord}} \longrightarrow C_2 \times 2^2.{}^2E_6(2) \longrightarrow 2^2.{}^2E_6(2).
\]
By the same $18$ based triangles of Section~\ref{subsubsec:9B-pullback}, the nine $Y_{332}$ nooses~\eqref{eq:9B-nine-nooses} map onto the subgroup $C_2 \times 2.\mathrm{Fi}_{22} \le 2^2.{}^2E_6(2)$ of exact order $4|\mathrm{Fi}_{22}|$, with the two $E_7$ words $F_{123}$ and $F_{213}$ of~\eqref{eq:9B-f123-f213} taking the exact values $\nu_1$ and $\nu_2$ and generating the entire center $C_2^2$. Matching the upper bound $|P_9^{\mathrm{full,ord}}| \le 4|\mathrm{Fi}_{22}|$ shows simultaneously that $C_2^2$ injects into $P_9^{\mathrm{full,ord}}$, that the nine $Y_{332}$ nooses generate all of $P_9^{\mathrm{full,ord}}$, and that
\[
Y_{332} \xrightarrow{\;\sim\;} P_9^{\mathrm{full,ord}} \cong C_2 \times 2.\mathrm{Fi}_{22}, \qquad Z(P_9^{\mathrm{full,ord}}) = \langle \nu_1, \nu_2 \rangle,
\]
proving~\eqref{eq:9B-full}.

Finally, inside $Y_{332} \xrightarrow{\sim} P_9^{\mathrm{full,ord}}$, both $E_7$ words $F_{123}$ and $F_{213}$ have odd Coxeter length $63$. Their product $\nu_1 \nu_2 = F_{123} F_{213}$ therefore has even length and is the unique nontrivial central element lying in the derived subgroup $(P_9^{\mathrm{full,ord}})' \cong 2.\mathrm{Fi}_{22}$, establishing~\eqref{eq:9B-derived}. Since $\nu_2 \notin (P_9^{\mathrm{full,ord}})'$, the restriction $(P_9^{\mathrm{full,ord}})' \to P_9^{\mathrm{full,ord}}/\langle \nu_2 \rangle$ is injective between groups of order $2|\mathrm{Fi}_{22}|$, hence an isomorphism identifying the quotient with $2.\mathrm{Fi}_{22}$ and its center with the image of $\nu_1$.
\end{proof}

\section{The Eisenstein \texorpdfstring{$11A$}{11A}-ball: \texorpdfstring{$C_2 \times 2.\mathbb{B}$}{C2 × 2.B} and \texorpdfstring{$2.\mathbb{B}$}{2.B}}\label{sec:11A}

The $Y_{433}$ presentation gives an upper bound $C_2\times2.\mathbb B$ for the full $11A$ group. We prove equality by gluing the $10C$ coverings on its ordinary mirrors. The braided overlaps are the $9B$ strata already determined in Section~\ref{sec:9B}. The main work is the comparison on a commuting overlap, whose normal lattice is $4L_1$.

Fix a primitive ordered pair of mutually orthogonal norm-$3$ roots $M = 2L_1 \subset A = 3L_4 \perp H$, with orthogonal complement
\[
N = M^\perp \cap A = L_4 \perp 2L_3 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N = (11,1).
\]
Under the local Coxeter reflection completion of Section~\ref{subsec:local-comp}, the normal Coxeter group is
\[
H_{11A} = \langle \nu_2, \nu_3 \rangle \cong C_2^2, \qquad Z(H_{11A}) = \langle \nu_2, \nu_3 \rangle.
\]
Let $\mathcal{X}_{11A}^{\mathrm{full,ord}}$ denote the full ordered $2$-normal reflection-completion stratum retaining $H_{11A}$, with orbifold fundamental group $P_{11A}^{\mathrm{full,ord}} := \pi_1^{\mathrm{orb}}(\mathcal{X}_{11A}^{\mathrm{full,ord}})$.

\begin{theorem}\label{thm:11A}
The orbifold fundamental group of the full ordered $11A$-ball reflection completion is
\begin{equation}\label{eq:11A-full}
P_{11A}^{\mathrm{full,ord}} \cong G := C_2 \times 2.\mathbb{B}, \qquad
Z(P_{11A}^{\mathrm{full,ord}}) = \langle \nu_2, \nu_3 \rangle \cong C_2^2,
\end{equation}
of order $16{,}619{,}125{,}924{,}905{,}704{,}764{,}710{,}322{,}176{,}000{,}000$, with derived subgroup
\begin{equation}\label{eq:11A-derived}
\bigl(P_{11A}^{\mathrm{full,ord}}\bigr)' \cong 2.\mathbb{B}, \qquad
Z\bigl((P_{11A}^{\mathrm{full,ord}})'\bigr) = \langle \nu_2 \nu_3 \rangle \cong C_2,
\end{equation}
compatibly with the $10C$ parent-tube restriction of Theorem~\ref{thm:10C}, the $9B$ braided overlap of Theorem~\ref{thm:9B}, and the $Y_{433}$ dictionary. In particular, rigidifying along $\langle \nu_2 \rangle$ yields $2.\mathbb{B}$ with center generated by the image of $\nu_3$, and rigidifying along all of $H_{11A}$ yields the Baby Monster simple group $\mathbb{B}$.
\end{theorem}

Write $G = \langle z \rangle \times 2.\mathbb{B}$ with $Z(2.\mathbb{B}) = \langle c \rangle \cong C_2$ and parity projection $\varepsilon : G \to C_2$ sending $z \mapsto -1$ and vanishing on $2.\mathbb{B}$. Under the marked dictionary, the ordered physical normal involutions map to $\nu_2 = (z, 1)$ and $\nu_3 = (z, c)$, so that $\nu_2 \nu_3 = (1, c)$ generates $Z(2.\mathbb{B})$. Each ordinary mirror meridian $i$ maps to $(z, t_i)$, where $t_i \in 2.\mathbb{B}$ is an involution projecting to a $\{3,4\}$-transposition of class $2A$ in $\mathbb{B}$. Because the outer involution of $C_{\mathbb{B}}(2A) \cong 2.{}^2E_6(2).2$ exchanges the two lifts $t_i$ and $c t_i$ inside $2.\mathbb{B}$ \cite{ATLAS}, the exact centralizer of $i$ in $G$ is
\[
C_G(i) = \langle z \rangle \times C_{2.\mathbb{B}}(t_i) = \langle z \rangle \times 2^2.{}^2E_6(2) \cong C_2 \times 2^2.{}^2E_6(2),
\]
with $Z(2^2.{}^2E_6(2)) = \langle c, t_i \rangle = \langle \nu_2 \nu_3, i \nu_2 \rangle \cong C_2^2$ and direct odd-length factor generated by $i \nu_2 \nu_3 = (z, c t_i)$, matching Theorem~\ref{thm:10C} identically.

\subsection{The ordinary mirror neighborhood and the \texorpdfstring{$Y_{433}$}{Y433} upper bound}\label{subsec:11A-upper}

\subsubsection{The ordinary branches and their completed neighborhood}\label{subsubsec:11A-handle}

Write $\Gamma_{11A}$ for the tangential action of the stabilizer of the two ordered lines. Let $Z\subset\mathbb{B}(N)$ be the full ambient trace arrangement. Define $D$ using the \emph{ordinary completed branches}: a norm-$3$ root $r\in N$ contributes such a branch precisely when $M\perp\mathcal E r\cong3L_1$ is primitive in $A$. If this span instead has index $3$ in its saturation $L_3$, its trace is special and is filled in the completion. Marked primitive embedding uniqueness fixing $M$ \cite[Lemma~5.4]{Looijenga2023} applies to the primitive $3L_1$ branches, which form one $\Gamma_{11A}$-orbit. Thus $D$ is irreducible.

Apply Section~\ref{subsubsec:transverse-norm} on the ordered root-line base. For an $L_4$-factor containing just one marked normal line, the transverse normalizer has order $1{,}296$; if both normals occupy the same factor, retain their simultaneous ordered stabilizer. For the vector frame, the two linear signs give $C_2^2$, with only the relative $C_2$ remaining after projectivization. Along the long traces, the half-loops $v=ba^2b$ have $q(v)=1$ and fix $\nu_2,\nu_3$. Filling these frame inertias and taking the entire chosen branch orbit gives the same root-line coarse base by Lemma~\ref{lem:invariants-norm}; Lemma~\ref{lem:transverse-norm}, with the marking retained, identifies its normalized completion with $V^{C_2^2}$. Purity on this smooth fixed locus removes any remaining higher-codimension frame kernel, with the physical band and residual arithmetic action unchanged.

\begin{lemma}[Ordinary branches and the remaining trace strata]\label{lem:11A-ordinary-strata}
In the marked Coxeter fixed-space charts for $M=2L_1$:
\begin{enumerate}
\item A perpendicular root gives either primitive $3L_1$ or an index-$3$ inclusion $3L_1\subset L_3$. Only the first is an ordinary $10C$ branch.
\item Two distinct completed ordinary branches have primitive normal lattice $4L_1$ in the commuting case, or $2L_1\perp L_2$ in the braided case. A strict orthogonal hull $L_3\perp L_1$ has index $3$: if the fixed normals lie in different factors, the two raw ordinary mirrors fold to one completed branch; if both lie in $L_3$, one trace is special. The index-$9$ hull $L_4$ has no ordinary branch. Folds therefore use the repeated-label comparison~\eqref{eq:diag-compare}.
\item Outside $D$, the nontrivial trace types and their codimensions are exactly
\[
\begin{array}{c|cccc}
R&L_1\perp L_2&2L_2&L_3&L_4\\ \hline
\operatorname{codim}&1&2&1&2.
\end{array}
\]
Consequently $D$ contains every trace stratum of codimension at least $3$.
\end{enumerate}
\end{lemma}

\begin{proof}
The discriminant forms of $L_1,L_2,L_3$ are respectively $x^2$ on $\mathbb F_3$, the anisotropic norm form on $\mathbb F_4$, and $-x^2$ on $\mathbb F_3$. Their isotropic glues give exactly the hulls listed in~(1)--(2).

In an $L_r$ factor the completed group is $S_{r+1}$. One fixed transposition leaves the effective tangent group $S_{r-1}$, so a singly occupied factor has no ordinary reflection only for $r=1,2$. Two disjoint fixed transpositions in $S_4$ or $S_5$ have simultaneous centralizer exactly $C_2^2$, the retained normal group; this explains both the special factors and the folds in~(2). Every unoccupied factor supplies an ordinary reflection. Thus the only root types outside $D$ are $2L_1$ itself and the four types in~(3). Their codimension is $\operatorname{rk}_{\mathcal E}R-2$.
\end{proof}

The underlying real root lattice of $M = 2L_1$ is $2A_2$, which contains $12$ real roots. Taking the Borcherds quasi-pullback of $\Phi_{12}$ along $M$ \cite[Theorem~8.2, Corollary~8.12]{GritsenkoHulekSankaran2013} produces a non-identically-zero automorphic form of weight
\[
12 + \frac{12}{2} = 18
\]
on $\mathbb{B}(N)$ whose zero support is precisely $Z$. Every normalized root stratum of dimension at least $4$ used in the recursion inherits a positive-weight quasi-pullback with its full proper trace support. By Lemma~\ref{lem:11A-ordinary-strata}, $D$ contains all trace strata of codimension at least $3$, hence in particular all those of dimension at most $3$. Theorem~\ref{thm:heegner-handle} therefore gives a $\pi_1$-isomorphism and a $\pi_2$-surjection from $U_D\setminus Z$ to $X_{11A}\setminus Z$, also giving the required isomorphism for the physical $H_{11A}$-gerbe.

For completion kernels, take one of the four remaining types $R$ in Lemma~\ref{lem:11A-ordinary-strata}. Each admits a primitive external extension $R\perp L_1\subset A$, and marked embedding uniqueness \cite[Lemma~5.4]{Looijenga2023} realizes it with the given $R$ and fixed $M$. Thus its regular root stratum approaches an ordinary branch of $D$. For the special types $L_3,L_4$, the extension charts are explicitly $S_4\times S_2$ and $S_5\times S_2$. After completing the external ordinary direction and retaining its $S_2$, the old local completion map is $q_R\times\operatorname{id}_{S_2}$; its old kernel is still $\ker(q_R)\times\{1\}$. The same product argument applies to $L_1\perp L_2$ and $2L_2$. These kernels are already filled in the resulting $10C$ parent, by Section~\ref{subsubsec:10C-sign}. Transport of the same normal disk along the connected regular $R$-stratum preserves $H_{11A}$ and the residual arithmetic quotient. Corollary~\ref{cor:kernel-transport} now yields an isomorphism
\begin{equation}\label{eq:11A-UD-iso}
\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\;\sim\;} P_{11A}^{\mathrm{full,ord}}.
\end{equation}

\subsubsection{The \texorpdfstring{$Y_{433}$}{Y433} presentation and global surjection}\label{subsubsec:11A-Y433}

\begin{proposition}\label{prop:11A-upper}
There is a surjective homomorphism
\[
Y_{433} \cong C_2 \times 2.\mathbb{B} \twoheadrightarrow P_{11A}^{\mathrm{full,ord}}
\]
sending the eleven $Y_{433}$ generators to positively oriented ordinary mirror meridians of $\mathcal{X}_{11A}^{\mathrm{full,ord}}$ and mapping the two central $E_7$ words of $Y_{433}$ to $\nu_2$ and $\nu_3$, compatibly with the $10C$ parent-tube isomorphism of Theorem~\ref{thm:10C}.
\end{proposition}

\begin{proof}
Fix an ordinary completed branch $T\subset D$. By Lemma~\ref{lem:11A-ordinary-strata}, its combined normal lattice $M\perp\mathcal E i=3L_1$ is primitive and ordered, so its parent is the $10C$ stratum of Section~\ref{sec:10C}, whose full ordered reflection-completion group is $P_{10C}^{\mathrm{full,ord}} \cong C_2 \times 2^2.{}^2E_6(2)$ by Theorem~\ref{thm:10C}, generated by its ten standard $Y_{333}$ ordinary meridians with the three $E_7$ central words evaluating to $i, \nu_2, \nu_3$.

Extend the first arm of the $Y_{333}$ subdiagram inside $T$ by one external ordinary mirror meridian $e_1$ in $N$, braiding with the end node $d_1$ and commuting with the remaining nine nodes in accordance with the $Y_{433}$ Coxeter diagram. Mirror-free based fans inside $\mathbb{B}(N)$ verify all $Y_{433}$ Coxeter relations and the spider relation $(a b_1 c_1\, a b_2 c_2\, a b_3 c_3)^{10} = 1$. The physical normal $i=f_1$ is a parent $E_7$ word. Applying the branch-transition argument of Section~\ref{subsubsec:cech-diagram} to the primitive chain $f_1-e_1-d_1$ gives $\pi_1^{\mathrm{orb}}(U_D)=\langle P_{10C}^{\mathrm{full,ord}},e_1\rangle$. Hence the eleven $Y_{433}$ meridians generate $\pi_1^{\mathrm{orb}}(U_D)\cong P_{11A}^{\mathrm{full,ord}}$ by~\eqref{eq:11A-UD-iso}. By Ivanov's finite presentation theorem $Y_{433} \cong C_2 \times 2.\mathbb{B}$ \cite{Ivanov1999} (whose center $C_2^2$ is generated by the two $E_7$ words supported on the arms of length $3$, mapping to $\nu_2$ and $\nu_3$ via the $Y_{333}$ restriction), this yields the stated surjection $C_2 \times 2.\mathbb{B} \twoheadrightarrow P_{11A}^{\mathrm{full,ord}}$.
\end{proof}

\subsection{The six-dimensional unitary comparison}\label{subsec:11A-prym}

Induce the $10C$ parent covering $\widehat{T} \to T$ of Theorem~\ref{thm:10C} from $H_i = C_G(i) \cong C_2 \times 2^2.{}^2E_6(2)$ to $G = C_2 \times 2.\mathbb{B}$, obtaining the finite \'etale $G$-torsor $E_i = G \times_{H_i} \widehat{T}$ on the branch-tube atlas $\mathscr{U}$ of $U_D$.

On a commuting overlap of two distinct completed ordinary branches, Lemma~\ref{lem:11A-ordinary-strata} gives the primitive ordered normal lattice $M_{\mathrm{orth}}=4L_1$, with orthogonal complement
\[
N_{\mathrm{orth}} = (4L_1)^\perp \cap A \cong 2L_3 \perp 2L_1 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N_{\mathrm{orth}} = (9,1).
\]
Let $\Pi$ denote the full ordered $4$-normal $9$-ball source group (retaining the four physical normal involutions $\nu_2, \nu_3, i, j$). Inside $G = C_2 \times 2.\mathbb{B}$, the simultaneous centralizer of $i$ and $j$ is
\begin{equation}\label{eq:11A-F-struct}
F := C_G(i, j) \cong 2^{24}.\operatorname{PSU}_6(2),
\end{equation}
whose $2$-radical $O_2(F)$ of order $2^{24}$ sits in a central exact sequence
\[
1 \longrightarrow T_4 \longrightarrow O_2(F) \longrightarrow V_{20} \longrightarrow 1,
\]
with center $T_4 := Z(F) = \langle \nu_2, \nu_3, i, j \rangle \cong C_2^4$ and irreducible $20$-dimensional $\mathbb{F}_2[\operatorname{PSU}_6(2)]$-quotient $V_{20} = O_2(F)/T_4$. Let $g$ be the collineation exchanging the two branches and let $\hat g\in G$ be its marked even lift. Restrict $E_i,E_j$ to $\Pi$, using $g$ to pull back the second restriction and $\hat g$ to identify the fibers. This gives two homomorphisms
\[
\rho_A,\, \rho_{gA} : \Pi \longrightarrow F = 2^{24}.\operatorname{PSU}_6(2)
\]
agreeing pointwise on $T_4$. For this choice of $g$ we first compare the projective six-dimensional unitary actions and obtain equality modulo $O_2(F)$. Section~\ref{subsec:11A-cocycle} then removes the remaining difference in $V_{20}$ and in the physical center $T_4$, while retaining this same $g$.

\subsubsection{The nodal cubic and its relative markings}\label{subsubsec:11A-59040}

Inside the $10C$ cubic threefold overlattice $T \simeq L_1 \perp 2L_4 \perp H$ of Section~\ref{subsubsec:10C-markings}, imposing the fourth orthogonal root $r \in N_{10C}$ cuts out the $9$-ball $\mathbb B(r^\perp\cap T)$. Its ordinary open part parametrizes cubic threefolds $X\subset\mathbb P^4$ with a designated node and no other singularities. The marked local period chart of \cite[Theorem~4.5]{ACT2011} singles out the branch of that node. In the alternating space $(T/\theta T,b)$ of Section~\ref{subsubsec:10C-markings}, the nonradical vector $\bar r$ defines the ten-dimensional hyperplane $\bar r^{\perp_b}$. Its radical is $R_b\oplus\mathbb F_3\bar r$, of dimension two. The complement of this radical therefore has exact cardinality
\[
|\bar r^{\perp_b}\setminus(R_b\oplus\mathbb F_3\bar r)| = 3^{10} - 3^2 = 59{,}040,
\]
the number of relative markings in the nodal model below.

Write the cubic with its chosen node as $X=\{x_0Q_2+G_3=0\}$ and its cyclic cover as $Y=\{y^3+x_0Q_2+G_3=0\}$. Projection from the node identifies the blowup of $X$ with $\operatorname{Bl}_C\mathbb P^3$, where $C=\{Q_2=G_3=0\}$ is a smooth genus-$4$ curve. The associated K3 surface is
\[
S=\{Q_2=G_3+y^3=0\}\subset\mathbb P^4,
\]
the cyclic triple cover of the smooth quadric $Q_2$ branched along $C$.

The graph resolving projection of $Y$ has two contractions. Towards $\mathbb P^4$ it is the blowup along $S$, with exceptional $\mathbb P^1$-bundle over $S$. Towards $Y$ it has the quadric cone over the node as exceptional divisor. Delete the same small singular neighborhood on the smoothing and resolution sides. The two local pieces have vanishing $H^3$, and the deck transformation acts trivially on the $H^4$ of the exceptional cone. The integral pair sequences therefore identify the nontrivial deck part on the resolution with the orthogonal complement of the vanishing $A_2$ lattice on the smoothing. The blowup formula gives
\[
H^2(S,\mathbb Z)_\chi(-1)\cong r^\perp\cap T,
\]
of rank $10$ over $\mathcal E$, integrally and naturally in marked nodal families.

\subsubsection{The six-dimensional Prym space}\label{subsubsec:11A-jac}

Let $X_t$ be a transverse smoothing of the cubic $X$ with its chosen node, and put $V_R=H^2(F(X_t),R_\chi)$ for $0<|t|\ll1$, where $R=\mathbb Z_2[\omega]$. For a marking with $\eta(\delta)=0$ and $\eta_C=\eta|_C\ne0$, the variation $N=T_\delta-I$ of Section~\ref{subsubsec:10C-nearby} gives the filtration $\operatorname{im}N\subset\ker N\subset V_R$ of ranks $6,21,27$. The successive quotients are $W,\Lambda^2 W^\vee,W$, where
\[
W = H^1(C, R_{\chi_C^{-1}})
\]
is free of rank six with a perfect Hermitian form. The variation identifies the top quotient with the bottom one. Thus on reduction modulo two the Levi action on $V_{27}=V_R/2V_R$ is determined by its action on $W_2=W/2W=H^1(C,k_{\chi_C^{-1}})$, $k=\mathbb F_4$. The projective action on $W_2$ realizes the quotient $F/O_2(F)\cong\operatorname{PSU}_6(2)$.

Let $\pi_{\widetilde{C}} : \widetilde{C} \to C$ be the connected unramified cyclic triple cover determined by the nontrivial character $\chi_C \in H^1(C, \mathbb{F}_3) \setminus \{0\}$. By Riemann--Hurwitz, $g(\widetilde{C}) = 10$, and the Prym variety
\[
P(\widetilde{C}/C) := \ker\bigl(\operatorname{Nm} : J(\widetilde{C}) \longrightarrow J(C)\bigr)^\circ
\]
is a $6$-dimensional abelian variety endowed with the order-$3$ deck automorphism $\sigma$. Writing $P=P(\widetilde C/C)$, we have
\[
H_1(P,\mathbb{Z})=\ker\!\left(\pi_{\widetilde{C},*}:H_1(\widetilde{C},\mathbb{Z})\longrightarrow H_1(C,\mathbb{Z})\right).
\]
The isogeny $J(C)\times P\to J(\widetilde{C})$ has $3$-primary kernel, so it is an isomorphism on $2$-adic Tate modules. The nontrivial deck eigenspace identifies $P[2]$, with its $\mathbb{F}_4$-structure and Hermitian form, with $W_2=H^1(C,k_{\chi_C^{-1}})$. Changing a deck marking multiplies this six-dimensional identification by a scalar in $\mu_3$. Accordingly, the natural monodromy is projective and its image is $\operatorname{PSU}_6(2)$; its exterior cube has no scalar ambiguity.

\subsubsection{The pencil meridians and the projective comparison}\label{subsubsec:11A-generation}

Two sets of twelve meridians enter the comparison. The \emph{canonical} meridians $\kappa_r$ are based at the common ball point $a_4$. The order-two collineation $g$ with lift $\hat g$ identifies their based access fans and gives
\[
\rho_A(\kappa_r)=\rho_{gA}(\kappa_r)\quad(1\le r\le12),
\]
including their full central values. Their projections generate $\operatorname{PSU}_6(2)$ and will fix the comparison on this quotient. In each parent the full canonical values together with $T_4$ generate $F$. To see this, use the labels of Section~\ref{subsubsec:10C-nine}: the product $w=b_1s$ of two canonical meridians acts trivially on $W_2=\operatorname{im}(J-I)$, where $J$ represents $j$ on $V_{27}$, while $w-I$ and $w-J$ both have rank $10$. Thus $w\in O_2(F)\setminus T_4$. If $H$ is the subgroup generated by the canonical images and $T_4$, then $(H\cap O_2(F))/T_4$ is a nonzero $\operatorname{PSU}_6(2)$-submodule of $V_{20}$; irreducibility gives $H=F$. In particular, both parent homomorphisms are surjective.

The \emph{pencil} meridians are
\[
\gamma_5,\gamma_{19},\gamma_{24},\gamma_{10},\ldots,\gamma_{18},
\]
the based nooses of one $(3,3)$ pencil, numbered from zero among its $34$ singular fibers. We keep their pencil paths. Their role is to test the two parent maps together after quotienting by the four physical axes.

\begin{lemma}\label{lem:11A-comparison-generation}
\tightspacing Put $\Psi=(\rho_A\bmod T_4,\rho_{gA}\bmod T_4)$.  The images of the twelve pencil meridians generate $\operatorname{im}\Psi\le (F/T_4)^2$.
\end{lemma}

\begin{proof}
Start on the vector-framed $10C$ locus and normalize the branch of the marked node. Its fourth normal rotation is in $T_4$ and disappears under $\Psi$. Restrict to the open locus where the tangent quadric and the residual curve are smooth. Every loop in the completed source can be represented there, with its normal inertia and arithmetic return, by moving its chart arcs off the other analytic strata. We first order the rulings, keeping track of the return that exchanges them.

The chosen-node projection identifies the smooth-quadric locus with smooth $(3,3)$ curves on $Q=\mathbb P^1\times\mathbb P^1$: two lifts of the same curve to $G_3$ differ by $Q_2$ times a linear form, absorbed by changing $x_0$. Fix the order of the two rulings; their coordinate group is the connected group $\operatorname{PGL}_2^2$.

For an equivariant cellular decomposition of the cyclic cover, put $D_*=(\sigma-1)C_*(S;\mathbb Z)$. Its quotient in $C_*(S;\mathbb Z)$ is $C_*(Q;\mathbb Z)$. Since $H_3(Q)=0$, $H_2(D_*)$ is the nontrivial deck part of $H_2(S;\mathbb Z)$. Reducing $D_*$ modulo $\theta$ leaves one cell for each free orbit and none for fixed cells, giving $C_*(Q,C;\mathbb F_3)$. The coefficient sequence injects $H_2(D_*)/\theta$ into $H_2(Q,C;\mathbb F_3)$; both have dimension $10$, so this is an isomorphism. Since $[C]=(3,3)$ vanishes modulo $3$,
\[
0\longrightarrow H_2(Q;\mathbb F_3)\longrightarrow H_2(Q,C;\mathbb F_3)
\longrightarrow H_1(C;\mathbb F_3)\longrightarrow0.
\]
The integral comparison identifies this module with $\bar r^{\perp_b}\subset T/\theta T$: the lattice $r^\perp\cap T$ is primitive, so reduction loses no dimension. The radical is $H_2(Q;\mathbb F_3)$. Thus the $3^8-1$ nonzero classes in $H_1(C;\mathbb F_3)$ each have $3^2$ relative lifts. The lifts record the two ruling coordinates, giving the $59{,}040$ relative markings.

The pencil has $34$ distinct nodal fibers, $18$ transverse base points, and a smooth fiber at infinity. Its nodal fibers exhaust the discriminant degree
\[
c_2(Q)+2K_Q\cdot(3,3)+3(3,3)^2=4-24+54=34.
\]
The pencil therefore lies in the connected open set of transverse pencils, so its based paths can be transported from a general line. The hyperplane theorem for complements \cite{HammLe1985} makes its $34$ nooses a generating source before marking. Their monodromy is transitive on the $59{,}040$ relative markings. Lifting these paths with their initial and terminal markings gives a connected groupoid whose base stabilizer maps onto the marked fundamental group with ordered rulings. Indeed the base stabilizer before taking coordinate orbits is obtained by Schreier lifting, and a return in the connected group $\operatorname{PGL}_2^2$ can be closed by a coordinate path.

To exchange the rulings, extend the fourth root $r$ to an $L_2=\langle r,s\rangle$ perpendicular to the original three axes. A standard block gives this flag by marked embedding uniqueness. The two reductions $\bar r,\bar s$ span a nondegenerate plane for $b$. Since $r,s\in N_{10C}$, the nonradical class $[A_1]$ of Section~\ref{subsec:10C-fano} is perpendicular to that plane. It therefore lies outside $R_b+\mathbb F_3\bar r$ and gives a relative marking fixed by both triflections. At a general point of this $A_2$ locus the determinant of the tangent quadric has a simple zero in the transverse parameter. One circuit interchanges the rulings and returns to the same marking. By transitivity we may transport this circuit to the base marking, where it represents the other coset of the ordered-ruling subgroup.

The normal phases lie in $T_4$. To close a signed frame, use $(m_i a_i)^3=a_i^2(m_i a_i^2m_i)$ at the corresponding $L_2$ enhancement. By Section~\ref{subsubsec:sign-descent} these sign returns have trivial completed value. We now compute the local relations in both factors of $\Psi$.

Choosing a ruling identifies the smooth-quadric locus with the balanced locus of smooth trigonal covers, allowing nonsimple branching. Restoring its theta-null divisor introduces only lifted local meridians. At a generic point the native cubic singularity is $A_2$, but an ambient trace occurs only for weight-one gluing: the perpendicular vector has norm $6$, so its contribution after division by $\theta$ is $2$, leaving norm $1$ on the four normal axes for an ambient $3$-root. Weight four would contribute at least $4$. Moreover, reflection in a weight-four class sends each coordinate axis of $D(4L_1)$ to a noncoordinate axis. Such a return changes the ordered normal marking; its closed pure lift bounds a disk on the framed cover without an ambient trace and has trivial image.

The weight-one trace has envelope $L_2+3L_1$; the other nonordinary rank-five envelope is $L_3+2L_1$. Their completed marked centralizers have orders
\[
|C_{S_3}(S_2)|\,2^3=16,
\qquad
|C_{S_4}(S_2^2)|\,2^2=16,
\]
and both are the physical $T_4$. The parent coverings agree on its four generators, hence on the ruling exchange above and on the special-node returns. Coordinate-group fiber loops are constant-period normal-frame returns with the same values. Generic caustic circles bound disks in the smooth-curve family.

At a moving marking the native vanishing root $\delta$ is outside the marked complement $P=(4L_1)^\perp\cap A$. It cannot define an ambient trace: in the $5L_1$ and $L_3+2L_1$ envelopes the perpendicular line already has a norm-$3$ root of $P$, and the native lattice lies in $\theta^{-1}P$, so another norm-$3$ vector on that line differs by a unit; in $L_2+3L_1$ its primitive norm is $6$, requiring a scalar of norm $1/2$ in $\mathbb Q(\omega)$, impossible because $2$ is inert. Its cube therefore bounds a disk with trivialized four-normal frame. Hence the colored Hurwitz, sphere, coordinate-group, caustic, ordinary-square and moving-cube relations all hold under $\Psi$.

The fold relations come from simultaneous degenerations of the trigonal cover. For each selected pair of disjoint branch arcs choose one path in the Hurwitz space and pinch the arcs in disjoint disks. In each disk take $x_i^2=z_i^2-t_i$ together with a trivial third sheet, keeping the covering fixed outside the disks. The resulting family of finite flat Gorenstein triple covers embeds in the ruled surface $\pi:\mathbb P(E)\to\mathbb P^1$ associated to the Tschirnhausen bundle $E$ \cite[Theorem~3.1]{BV}. With $\pi_*\mathcal O(1)=E$ the curve has class $\mathcal O(3)\otimes\pi^*(\det E)^{-1}$. Euler characteristic gives $\deg E=6$, so this class is $3L$ for $L=\mathcal O(1)\otimes\pi^*\mathcal O(-2)$.

The cyclic cover branched along the curve recovers the K3 surface of Section~\ref{subsubsec:11A-59040} on the balanced locus. The same construction works throughout the bidisk. Indeed, $K_{\mathbb P(E)}=-2L$, and $L^{-1}$ restricts to $\mathcal O(-1)$ on each ruling fiber. The direct image $\mathcal O\oplus L^{-1}\oplus L^{-2}$ therefore gives $H^1(\mathcal O)=0$ on the cover, whose canonical bundle is trivial. At the two nodes the equations are $uv+w^3=t_i$. Simultaneous resolution after $t_i=q_i^3$ gives a marked K3 family with orthogonal vanishing lattices. The four old normals are transported along the chosen path to the same limiting period.

The remaining branch values vary in $10-3=7$ dimensions. At fixed period local Torelli leaves at most countably many marked surfaces, and the exceptional classes, deck transformation and ruling class also admit only countably many choices. The ruling class determines its pencil. Thus the image has dimension seven in the common seven-ball, and a general limit avoids all mirrors not containing that ball.

In the discriminant frame $110$ of Appendix~\ref{app:comp}, weight-one gluing gives the envelope $L_3+3L_1$. One old axis is a transposition in $S_4$, with centralizer $S_2\times S_2$. The three outside axes contribute three more $S_2$ factors. Modulo $T_4$ this leaves $C_2$, and the two ordinary nooses along the common path both give its nontrivial element. Changing the lift through the balanced locus contributes only the theta-null returns already computed. This gives $3{,}504$ fold relations modulo $T_4$. The $612$ special relations come from $L_3+2L_1$.

In the resulting quotient of the marked groupoid, using $2{,}113$ global relations and the local relations just described, the subgroup of the base stabilizer generated by the twelve pencil loops has index one. The map to $\operatorname{im}\Psi$ is onto by the path and return description above and factors through this quotient. This proves the lemma.
\end{proof}

\begin{lemma}[One ordinary meridian class]\label{lem:four-normal-ordinary-orbit}
Fix the ordered primitive normal frame $M_4=4L_1$~and retain its physical normal band. In the full ordered four-normal source $\Pi$, all positive ordinary meridians are conjugate.
\end{lemma}
\begin{proof}
For a perpendicular norm-$3$ root $r$, put $K=M_4\perp\mathcal E r=5L_1$. The saturation glue is an isotropic subspace $C\subset\mathbb F_3^5$ for $q(x)=\sum x_i^2$. Primitivity of $M_4$ gives $C\cap\mathbb F_3^4=0$, so projection to the fifth coordinate is injective and $\dim C\le1$. A nonzero glue vector has weight $3$ and uses the fifth coordinate. It therefore joins $r$ to two fixed normals, giving the index-$3$ hull $L_3\perp2L_1$. In its $S_4\times S_2^2$ completion, the simultaneous centralizer of the four fixed normal reflections is just the retained $C_2^4$; there is no new ordinary reflection. Hence an ordinary branch is exactly a primitive $5L_1$ extension.

For $5L_1$, the primitive embedding bound is $\psi=\lceil5/2\rceil=3$. Thus \cite[Lemma~5.4]{Looijenga2023} identifies any two such ordered embeddings by an ambient isometry fixing $M_4$ pointwise. This is an allowed return of the full framed source. The regular part of each mirror is connected, and complex-linear transport preserves a positive normal circle. It follows that their positive meridians are conjugate; the equality remains true after reflection completion. In the selected complete frame $110$, the four normals together with each of the twelve pencil roots have ten real Smith factors equal to $1$. Thus every pencil seed used here is primitive and ordinary.
\end{proof}

\filbreak
\begin{lemma}[One common access for the nine grid meridians]\label{lem:common-grid-access}
Let $\gamma_j$, $10\le j\le18$, be the nine actual pencil grid meridians, regarded at the common base point $a_4$ by one fixed access path. Let $m_j$ be the corresponding canonical ordinary-line meridians at $a_4$, labelled by the selected complete frame $110$. There is a single $\beta\in\Pi$ such that
\[
\gamma_j=\beta m_j\beta^{-1}\qquad(10\le j\le18).
\]
\end{lemma}

\begingroup
\setlength{\intextsep}{7pt plus 2pt minus 2pt}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[line width=.45pt,font=\small,>=Stealth,scale=.83]
  \begin{scope}[shift={(-4.92,1.56)}]
    \foreach \x in {-1,0,1}{
      \draw (\x,-1.45) -- (\x,1.45) (-1.45,\x) -- (1.45,\x);
      \foreach \y in {-1,0,1}{\fill (\x,\y) circle (1.5pt);}
    }
    \node at (0,-2.02) {$P(x)Q(y)=0$};
  \end{scope}
  \begin{scope}[shift={(2.38,0)}]
    \coordinate (b) at (0,3.19);
    \coordinate (p) at (0,2.05);
    \draw[densely dashed,thin] (b) -- (-3.38,.153);
    \draw[semithick] (b) -- (p);
    \foreach \x in {-3.38,-2.72,-2.06,.36,1.02,1.68,2.47,3.13,3.79}{
      \draw (p) -- (\x,.153);
      \draw (\x,0) circle (.153);
      \draw (\x,0) circle (1.1pt);
    }
    \fill (b) circle (1.15pt) node[right=3pt] {$i$};
    \fill (p) circle (1.15pt) node[above right=2pt] {$32i\epsilon$};
    \node at (0,-.46) {$t$-plane};
  \end{scope}
\end{tikzpicture}
\caption{The nine nodes of Lemma~\ref{lem:common-grid-access} and their critical values in the perturbed pencil (schematic). The dashed segment is one original tail. The new tails share the segment from $i$ to $32i\epsilon$.}
\label{fig:common-grid-access}
\end{figure}
\endgroup
\begin{proof}
At the grid limit the curve is the union of three fibers of each ruling. Each of their nine crossings is transverse and gives a node of the cubic away from the designated node. The ten nodes are ordinary. Evaluation at the nine crossings is onto for forms of bidegree $(3,3)$, by taking products of interpolation polynomials at the three points on each $\mathbb P^1$. Thus the nine smoothing parameters vary independently on the chosen-node slice.

The deformation $F_\epsilon=P(x)Q(y)+tR(x)S(y)+\epsilon(A+tB)$, with the fixed cubic products and perturbations defining the pencil, first replaces all nine radial tails by the same stem from $t=i$ to $t=32i\epsilon$. The nine tail homotopies avoid all $34$ critical values. For $0<\epsilon\le10^{-6}$, the nine grid values remain distinct and real in $|t|<32\epsilon$, while every other critical value stays outside. Shrinking $\epsilon$ therefore transports the entire nine-tuple into one simultaneous node-smoothing chart, without changing its based classes. In that chart each noose has winding vector the corresponding coordinate vector.

Keep the complete ambient frame, including all four normal vectors. By \mbox{\cite[Thms.~4.5,~7.1]{ACT2011}}, the marked period map identifies the nodal chart with its product reflection chart. Its limit is the unique negative line perpendicular to the thirteen marked roots, namely $\mathbb C\delta$. The polydisc
\[
v=\delta-\sum_{k=0}^{12}z_kL_k,\qquad |z_k|<3/16,
\]
has no other ambient mirrors by the ambient root bounds in Appendix~\ref{app:comp}. On the four-normal slice, its only remaining mirrors are the nine ordinary coordinate hyperplanes. It contains $a_4$ and the canonical orthogonal-foot accesses. Thus the transported nooses and the canonical nooses have the same coordinate winding vectors in this one product chart. The four normal framings extend over the whole node-smoothing polydisc. Ratios of these trivializations are nonzero functions on the polydisc, so their winding around each ordinary coordinate meridian is zero. Thus this comparison also retains the physical normal band.

Let $\sigma$ run from $a_4$ to the pencil base point, let $\alpha$ be the common deformation access into the small product chart, and choose one path $\lambda$ in that chart back to $a_4$. Then $\beta=\sigma\alpha\lambda$ is a based loop. The local product-complement calculation gives the displayed conjugacies for all nine nooses at once.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.1cm,line width=.45pt,
  v/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.4pt},
  p/.style={v,fill=black!55},every label/.style={font=\small}]
\coordinate (a) at (0,1);
\coordinate (b) at (.866,.5);
\coordinate (c) at (.866,-.5);
\coordinate (d) at (0,-1);
\coordinate (e) at (-.866,-.5);
\coordinate (f) at (-.866,.5);
\coordinate (ap) at (-.45,1.95);
\coordinate (app) at (.45,1.95);
\coordinate (cp) at (1.93,-.25);
\coordinate (cpp) at (1.40,-1.40);
\coordinate (ep) at (-1.93,-.25);
\coordinate (epp) at (-1.40,-1.40);
\draw (a)--(b)--(c)--(d)--(e)--(f)--cycle;
\draw (ap)--(a)--(app) (cp)--(c)--(cpp) (ep)--(e)--(epp);
\node[p,label=below:$a$] at (a) {};
\node[v,label=right:$b$] at (b) {};
\node[p,label=above left:$c$] at (c) {};
\node[v,label=below:$d$] at (d) {};
\node[p,label=above right:$e$] at (e) {};
\node[v,label=left:$f$] at (f) {};
\node[v,label=above:$a'$] at (ap) {};
\node[v,label=above:$a''$] at (app) {};
\node[v,label=right:$c'$] at (cp) {};
\node[v,label=below right:$c''$] at (cpp) {};
\node[v,label=left:$e'$] at (ep) {};
\node[v,label=below left:$e''$] at (epp) {};
\end{tikzpicture}
\caption{The twelve pencil meridians used in Proposition~\ref{prop:11A-psu62-eq}. An edge records a braid relation in the comparison quotient; unjoined vertices commute there. The three filled vertices are the point seeds $5,19,24$; the nine open vertices are the grid seeds $10,\ldots,18$. The two pendant vertices at each point have separate source labels; their unitary directions coincide by the proof.}
\label{fig:11A-seed-relations}
\end{figure}

\begin{proposition}\label{prop:11A-psu62-eq}
For the original calibrated collineation $g$, the two projections satisfy
\[
\bar\rho_A=\bar\rho_{gA}:\Pi\longrightarrow\operatorname{PSU}_6(2).
\]
\end{proposition}

\begin{proof}
Every pencil seed is a primitive ordinary meridian, so Lemma~\ref{lem:four-normal-ordinary-orbit} makes its image in the natural projective six-dimensional unitary representation a conjugate of a canonical transvection. Their relations in the comparison quotient form the same connected bipartite diagram (Figure~\ref{fig:11A-seed-relations}) in both parents: the three point seeds commute, the nine grid seeds commute by Lemma~\ref{lem:common-grid-access}, and the cross edges give braid relations. An edge cannot collapse to equal transvections: any neighboring vertex would then commute and braid with the same involution and hence equal it; connectedness would collapse the entire image to $C_2$, contradicting Lemma~\ref{lem:11A-comparison-generation} and surjectivity onto $\operatorname{PSU}_6(2)$. Thus the indicated edges have nonzero Hermitian pairing. No projective scalar changes these pair relations, since two transvections fix a common subspace of dimension at least $4$.

The diagram determines the transvection directions up to semilinear isometry. In seed-index notation take
\[
(a,c,e;b,d,f;a',c',e')=(5,19,24;16,14,12;10,13,11).
\]
The point vectors $a,c,e$ and their pendant grid vectors $a',c',e'$ give a hyperbolic basis, with $h(a,a')=h(c,c')=h(e,e')=1$ and the other pairings between these six vectors zero. The three remaining grid directions on the six-cycle can then be normalized to
\[
b=a'+c',\qquad d=c'+e',\qquad f=\alpha a'+e',
\qquad \alpha\in\mathbb F_4^\times.
\]
The other pendant directions $a'',c'',e''$, numbered $18,17,15$, are forced to repeat $a',c',e'$. If $\alpha=1$, all twelve transvections preserve the $\mathbb F_2$-form of this hyperbolic basis, giving a subgroup of $\operatorname{Sp}_6(2)<\operatorname{PSU}_6(2)$. The two remaining values $\omega,\omega^2$ are interchanged by Frobenius. Hence the two twelve-tuples differ by an automorphism $\alpha_0$ of $\operatorname{PSU}_6(2)$ induced by a semilinear unitary change of basis. Lemma~\ref{lem:11A-comparison-generation} puts the entire paired projective image in the graph of $\alpha_0$. The canonical meridians $\kappa_r$ have equal images in the two parents and generate this simple quotient, so $\alpha_0$ fixes every element. The original $g$ therefore already gives equality on all of $\Pi$.
\end{proof}

\subsection{The twenty-dimensional radical and the physical center}\label{subsec:11A-cocycle}

The projective comparison leaves a difference in the $2$-radical of $F$. We first show that its class in $V_{20}$ is a coboundary. The canonical full values will then force the total conjugating adjustment to be central, after which it remains to eliminate a character with values in $T_4$.

For the calibrated $g$ of Proposition~\ref{prop:11A-psu62-eq},
\[
c(\gamma)=\rho_A(\gamma)^{-1}\rho_{gA}(\gamma)\in O_2(F)
\]
defines a right $1$-cocycle, and reduction modulo $T_4$ gives
$\bar c:\Pi\to V_{20}$. We use
$V_{20,k}=V_{20}\otimes_{\mathbb F_2}k\simeq\Lambda^3W_2$,
where $k=\mathbb F_4$; both the cocycle and its action are defined over
$\mathbb F_2$. The individual Fano--Prym identification and one simultaneous
intertwiner on the twelve based pencil meridians identify the first parent's
seed actions with the source matrices used in the Fox equations below.

\subsubsection{A simultaneous comparison on the nine grid meridians}\label{subsubsec:11A-segre}

By Lemma~\ref{lem:common-grid-access} (Figure~\ref{fig:common-grid-access}), there is one source loop $\beta$ with
$\gamma_j=\beta m_j\beta^{-1}$ for all nine grid seeds. The canonical $m_j$
have equal full values in the two parents, and projective equality holds
on this same $\beta$. Hence
\[
u=\rho_{gA}(\beta)\rho_A(\beta)^{-1}\in O_2(F),\qquad
\rho_{gA}(\gamma_j)=u\rho_A(\gamma_j)u^{-1}\quad(10\le j\le18).
\]
One conjugation by $u^{-1}$ therefore makes all nine grid cocycle values
zero simultaneously.

Each point seed $\gamma_i$, $i=5,19,24$, is conjugate in $\Pi$ to a
canonical ordinary meridian $m$ by
Lemma~\ref{lem:four-normal-ordinary-orbit}. Write
$\gamma_i=\beta_i m\beta_i^{-1}$. Before the grid adjustment, the same
argument shows that its two full values are conjugate by an element of
$O_2(F)$, since the two values of $m$ agree. Consequently
$\bar c(\gamma_i)\in\operatorname{im}(s_i-I)$, where
$s_i=\bar\rho_A(\gamma_i)$ acts on $V_{20,k}$. A common adjustment adds
a coboundary and preserves this condition. The actual adjusted cocycle
therefore lies in the precise slice
\[
\bar c(\gamma_j)=0\quad(10\le j\le18),\qquad
\bar c(\gamma_i)\in\operatorname{im}(s_i-I)\quad(i=5,19,24).
\]
Each of the three image spaces has dimension $6$ over $k$, giving
$18$ parameters from the common grid path and the three source conjugacies.

\subsubsection{The Fox equations and equality of the parent representations}\label{subsubsec:11A-fox}

\begin{proposition}\label{prop:11A-full-eq}
For the original order-two collineation $g$, the two parent restrictions
satisfy $\rho_A=\rho_{gA}$ on the entire four-normal source $\Pi$.
\end{proposition}

\begin{proof}
Apply the cocycle rule to the $63$ relations involving only
the twelve pencil seeds. All these relations are valid under the
comparison map of Lemma~\ref{lem:11A-comparison-generation}. Their Fox
matrix has rank $14$ on the preceding $18$-parameter slice. The common
fixed space of the nine grid actions has dimension $4$, and its
coboundaries form a rank-$4$ subspace of this kernel. Thus every solution
is one of these coboundaries on the twelve seeds.

This calculation over $k$ also gives a genuine $\mathbb F_2$ adjustment.
If a solution vector is $v_0=v+\omega w$ with $v,w\in V_{20}$, then
$\delta v_0=\bar c$ and the $\mathbb F_2$ definition of the action give
$\delta v=\bar c$ and $\delta w=0$. Lift $v$ to $O_2(F)$.
After this and the grid adjustment, the two maps agree on all twelve
seeds modulo $T_4$; Lemma~\ref{lem:11A-comparison-generation} makes them
agree modulo $T_4$ on all of $\Pi$.

Let $v_{\mathrm{tot}}\in V_{20}$ be the class of the total adjustment.
Before any adjustment, all twelve canonical meridians $\kappa_r$ had
equal full values. Therefore
\[
(\bar\rho_A(\kappa_r)-I)v_{\mathrm{tot}}=0\quad(1\le r\le12).
\]
Their quotient images generate $\operatorname{PSU}_6(2)$, and $V_{20}$
has no invariant vector. Hence $v_{\mathrm{tot}}=0$: the total adjustment
lies in $T_4$ and conjugates nothing. The original $g$ already makes the
two maps equal modulo $T_4$, with the original full canonical values
preserved.

The two original restrictions now agree modulo $T_4$. Since $T_4$ is central, the difference
\[
 \chi(\gamma)=\rho_{gA}(\gamma)\rho_A(\gamma)^{-1}
\]
is a homomorphism $\Pi\to T_4$. It vanishes on the physical axes and on one canonical ordinary meridian, hence on all twelve pencil seeds by Lemma~\ref{lem:four-normal-ordinary-orbit}. The ruling exchange, theta-null and coordinate returns have the same physical values on both sides, and the sign returns have already been matched.

For this last character we use the scalar relations on the full relative groupoid. A fold used in Lemma~\ref{lem:11A-comparison-generation} puts a ratio in $T_4$ and leaves its central value to be determined. In the scalar equations one retains the physical returns and works one coordinate of $T_4$ at a time. After fixing the tree paths, elimination over $\mathbb F_2$ with the twelve seed values zero forces every closed value to vanish (Appendix~\ref{app:comp}). Thus $\chi=1$ on $\Pi$ and the original $g$ identifies the two full representations.

\end{proof}

\subsection{Descent of the parent covering}\label{subsec:11A-descent}

The preceding comparison identifies the two coverings on every commuting double overlap. The full $9B$ covering supplies the braided comparisons. We now choose these comparisons compatibly on triple overlaps; the centralizers computed below describe the remaining choices.

\subsubsection{Centralizers in the Baby Monster extension}\label{subsubsec:11A-fano-cent}

The commuting-pair, mixed-triple, and orthogonal-triple bounds are computed inside the $10C$ parent centralizer $C_G(i)=\langle\nu_2\rangle\times2^2.{}^2E_6(2)$, using the global Fano module $V_{27}=V_R/2V_R$ of Section~\ref{subsec:10C-fano}. The braided case is determined by the normalizer of its $S_3$ in $2.\mathbb B$.

\begin{lemma}\label{lem:11A-centralizers}
Inside $G = C_2 \times 2.\mathbb{B}$ (with $Z(2.\mathbb{B}) = \langle c \rangle = \langle \nu_2 \nu_3 \rangle$):
\begin{enumerate}
\item on a commuting double overlap $(i, j)$ with image $F = C_G(i, j) \cong 2^{24}.\operatorname{PSU}_6(2)$, the centralizer is strictly $C_G(F) = T_4 = \langle \nu_2, \nu_3, i, j \rangle \cong C_2^4$;
\item on a braided double overlap $W = \langle j, k \rangle \cong S_3$, the centralizer and normalizer are
\[
C_G(W) = \langle \nu_2 \rangle \times 2.\mathrm{Fi}_{22} \cong C_2 \times 2.\mathrm{Fi}_{22}, \qquad
N_G(W) = W \times C_G(W);
\]
\item on a mixed triple $(i; j, k)$ with $i$ commuting with $W = \langle j, k \rangle$, the full tangential image $P_{\mathrm{mix}}$ has centralizer
\[
C_G(P_{\mathrm{mix}}) = \langle \nu_2, \nu_3, i \rangle \times W;
\]
\item \tightspacing on a primitive orthogonal triple $(i, j, k)$ of type $S_2^3$, the full tangential image $P_{\mathrm{trip}}$ has centralizer
\[
C_G(P_{\mathrm{trip}}) = \langle \nu_2, \nu_3, i, j, k \rangle \cong C_2^5.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For the mixed representative $(i;j,k)=(f_1;d_2,c_2)$, the common tangential source contains
\[
 a,b_1,c_1,d_1,b_3,c_3,d_3,s,e_{13}.
\]
The two access triangles for each noose have the same foot and no additional mirror crossings. On $\operatorname{im}(d_2-I)$ their values are unitary transvections with projective image $\operatorname{PSU}_6(2)$. Two words in these same nine values satisfy a complete presentation of this simple group projectively on $V_{27}$, with nonidentity first generator; thus their projective $27$-dimensional image contains a faithful copy of $\operatorname{PSU}_6(2)$ (Appendix~\ref{subsec:app-boundary}). The orthogonal triple source similarly contains the ordinary nooses fixing its fifth normal and their closed Hurwitz transports. These actual images give the generating matrices used below, so their commutants bound the centralizers of the full sources. The physical normal actions give the reverse inclusions.

Statements~(1), (3), and~(4) all concern subgroups containing $i$, so their centralizers in $G$ lie inside $C_G(i) = \langle \nu_2 \rangle \times 2^2.{}^2E_6(2)$. On the $27$-dimensional Fano module $V_{27}$ over $\mathbb{F}_4$ (Section~\ref{subsec:10C-fano}), the group ${}^2E_6(2)$ preserves projectively the Hermitian form $h_{27}$ and the symmetric cubic form $C_{27}$ (whose exact matrix tensors are fixed by the $14$ Fano generators of Section~\ref{subsubsec:10C-nine}). Every nonzero scalar of $\mathbb F_4$ preserves the Hermitian and cubic forms, since $\lambda\bar\lambda=\lambda^3=1$. A similitude factor for the cubic therefore defines a character of the simple projective group ${}^2E_6(2)$ and is trivial. The Hermitian multiplier lies in $\mathbb F_2^\times$. Hence all linear representatives preserve both forms. The generating matrices used for these bounds are involutions. If $XAX^{-1}=\lambda A$ for one such generator, then $\lambda^2=1$; since $\mathbb F_4^\times$ has order $3$, $\lambda=1$. Thus projective centralization is equivalent to linear centralization. Intersecting these commutants with $\operatorname{Aut}(V_{27},h_{27},C_{27})$ gives:
\begin{itemize}
\item on the commuting overlap, the matrices of the fourth normal $J$, the twelve pencil nooses and their closed Hurwitz transports have commutant $\mathbb F_4\{I,J\}$. Its form-preserving units are $\{\lambda I,\lambda J:\lambda\in\mathbb F_4^\times\}$. Thus the actual source image has projective centralizer at most $\langle\bar j\rangle$. Lifting to $C_G(i)$ gives the upper bound $T_4$, and the physical normal actions give equality: $C_G(\operatorname{im}\rho_A)=C_G(F)=T_4$;
\item for the subgroup generated by these mixed-source images in ${}^2E_6(2)$, the projective centralizer in ${}^2E_6(2)$ is strictly $\overline{W} \cong S_3$; lifting to $C_G(i)$ yields $C_G(P_{\mathrm{mix}}) = \langle \nu_2, \nu_3, i \rangle \times W$;
\item for the subgroup generated by these triple-source images in ${}^2E_6(2)$, the projective centralizer in ${}^2E_6(2)$ is strictly $\langle \bar{j}, \bar{k} \rangle \cong C_2^2$; lifting to $C_G(i)$ yields $C_G(P_{\mathrm{trip}}) = \langle \nu_2, \nu_3, i, j, k \rangle$.
\end{itemize}

For~(2), put $\widetilde{W}=\langle t_j,t_k\rangle\le 2.\mathbb{B}$, and let $\overline{W}$ be its image in $\mathbb{B}$. The relevant maximal subgroup downstairs is $\overline{M}=S_3\times(\mathrm{Fi}_{22}:2)$. By simplicity and maximality, $\overline M=N_{\mathbb B}(\mathrm{Fi}_{22})$. The second factor acts faithfully on $\mathrm{Fi}_{22}$, so $C_{\mathbb B}(\mathrm{Fi}_{22})=\overline W$. The preimage of $\overline M$ in $2.\mathbb{B}$ has structure $(S_3\times2.\mathrm{Fi}_{22}).2$. The preimage of $\overline{W}$ is $\langle c\rangle\times S_3$; its two complements to $\langle c\rangle$ are preserved by $S_3\times2.\mathrm{Fi}_{22}$ and interchanged by the outer coset. Therefore the stabilizer of the chosen complement $\widetilde{W}$ is precisely $\widetilde{W}\times2.\mathrm{Fi}_{22}$, and $C_{2.\mathbb{B}}(\widetilde{W})=2.\mathrm{Fi}_{22}$. Adjoining the external central factor proves $C_G(W)=\langle\nu_2\rangle\times2.\mathrm{Fi}_{22}$ and $N_G(W)=W\times C_G(W)$ \cite[\S2.4-9]{BreuerCTblLib}.
\end{proof}

\subsubsection{The \texorpdfstring{$9B$}{9B} overlap and triple compatibility}\label{subsubsec:11A-cech}

We assemble the overlap comparisons on the branch-tube atlas $\mathscr{U}$ of $U_D$, requiring all comparisons to lie in $\ker \varepsilon = 2.\mathbb{B}$ so that the global parity character $\varepsilon : G \to C_2$ is preserved.

\begin{itemize}
\item \emph{Commuting overlaps.} By Proposition~\ref{prop:11A-full-eq}, $\rho_A = \rho_{gA}$ on the full $4$-normal source $\Pi$, inducing a $G$-torsor isomorphism $\phi_{ij} : E_j \xrightarrow{\sim} E_i$ lying in $2.\mathbb{B}$, unique up to $C_{2.\mathbb{B}}(F) = \langle c, t_i, t_j \rangle \cong C_2^3$ by Lemma~\ref{lem:11A-centralizers}(1). In the common fiber at $[a_4]$ the collineation fixes $a_4,L_6,L_{10}$ as vectors and exchanges $L_4,L_8$ with phase one. Thus the relative phases are also one in the affine chart with denominator $h(a_4,-)$. Writing $\hat g$ for the chosen even lift, we have
\[
 g^2=1,\qquad \hat g^2=1,\qquad \phi_{ij}\tau^*\phi_{ij}=1 .
\]
Indeed the swap uses the same marked arrow twice, and equality on $\Pi$ transports this computation from the base fiber to the full component. The inverse-symmetric choices differ by $\langle c,t_it_j\rangle$.
\item \emph{Braided overlaps.}
Take $W=\langle f_1,e_1\rangle\cong S_3$.
Its full tangential source is the marked $9B$ source, with physical
center $\langle\nu_2,\nu_3\rangle$.  At the common foot the nine
meridians
\[
 a,b_1,c_1,b_2,c_2,d_2,b_3,c_3,d_3
\]
are the actual $9B$ generators in the $f_1$ parent.  Their access paths
are obtained by projecting the inherited paths to $W^\perp$; the
eighteen comparison triangles meet only their prescribed normal
mirrors.  Their two central words are
\[
 (ab_2c_2d_2b_1c_1b_3)^9=\nu_2,
 \qquad
 (ab_3c_3d_3b_1c_1b_2)^9=\nu_3.
\]
In the fixed $Y_{433}$ target all nine values commute with the same
$f_1$ and $e_1$: they are the $Y_{333}$ parent generators with $d_1$
omitted.  Since they generate the full $9B$ source, its entire image,
including all returns, lies in $C_G(W)$.  The faithful $9B$ restriction
to the $10C$ parent and the order of $C_G(W)$ give equality.  The
normal $S_3$ ribbon fixes these nine tangential paths and matches the
two parent restrictions on every generator, hence on the whole source.
Thus the full normal action is
$(w,p)\mapsto w\rho_W(p)$.  As $Z(W)=1$ and every automorphism of $W$
is inner, it gives a single cover $F_W$ on the normal disk bundle,
with natural restriction maps to all three reflection branches. Setting $\phi_{jk}=\alpha_{W,j}\alpha_{W,k}^{-1}$ as in~\eqref{eq:braided-edge} gives the dependent-triangle identity.
\item \emph{Mixed calibration.} On a mixed triple $(i; j, k)$ with $i$ commuting with $W = \langle j, k \rangle$, Lemma~\ref{lem:11A-centralizers}(3) gives $C_G(P_{\mathrm{mix}}) = \langle \nu_2, \nu_3, i \rangle \times W$. Transporting the $k$-inertia of $F_W$ across $\phi_{ij}$ into the $i$-parent fiber yields an involution $k' \in C_G(P_{\mathrm{mix}})$ with $jk'$ of order exactly $3$, inherited from the normal $W$-action on $F_W$, forcing $k'\in\{k,jkj\}$. Multiplying $\phi_{ij}$ by $ij = t_i t_j$ swaps $k$ and $jkj$, calibrating $\phi_{ij}$ uniquely up to $\langle c\rangle$ so that $k'=k$. The mixed-defect argument of Section~\ref{subsubsec:pair-calib} then gives $d_{ijk}=1$ on every mixed triple (independently of the chosen representative by marked primitive embedding equivalence and the local $L_2$-returns $\sigma_j^3, \sigma_k^3$).
\item \emph{Primitive orthogonal triples.} For any primitive orthogonal triple $(i, j, k)$ of type $S_2^3$, Lemma~\ref{lem:11A-centralizers}(4) places the triple cocycle $d_{ijk} = \phi_{ij}\phi_{jk}\phi_{ki}$ inside $C_{2.\mathbb{B}}(P_{\mathrm{trip}}) = \langle c, t_i, t_j, t_k \rangle$. Inside $\{i, j\}^\perp \cap N$ (signature $(9,1)$), extend $k$ to a primitive $L_2 = \langle k, l \rangle$ orthogonal to $i, j$. Applying the four-face identity~\eqref{eq:four-face} to $(i, j, k, l)$ together with the mixed compatibilities $d_{ikl} = d_{jkl} = 1$ gives $d_{ijk} = d_{ijl}$, placing $d_{ijk}$ in $\langle c, t_i, t_j, t_k \rangle \cap \langle c, t_i, t_j, t_l \rangle = \langle c, t_i, t_j \rangle$. Repeating the same quadruple argument on $j$ and on $i$ yields
\[
d_{ijk} \in \langle c, t_i, t_j \rangle \cap \langle c, t_i, t_k \rangle \cap \langle c, t_j, t_k \rangle = \langle c \rangle = \{1, c\}.
\]
By marked primitive embedding uniqueness for $5L_1 \subset A = 3L_4 \perp H$ \cite[Lemma~5.4]{Looijenga2023}, all primitive ordered orthogonal triples $(i, j, k)$ orthogonal to $M = 2L_1$ form a single orbit of $\Gamma_{11A}$, so $d_{ijk}$ takes a single constant value $\epsilon \in \{1, c\}$. Replacing $\phi_{ij}$ globally by $\epsilon\,\phi_{ij}$ on all commuting double overlaps preserves inverse symmetry (as $\epsilon \in Z(G)$ and $\epsilon^2 = 1$), preserves all mixed triples (each contains two commuting edges, contributing $\epsilon^2 = 1$), leaves all braided and diagonal overlaps unchanged, and replaces $d_{ijk}$ on every primitive orthogonal triple by $\epsilon^3 d_{ijk} = \epsilon^4 = 1$.
\item \emph{$S_4$-chains and diagonal overlaps.} Any completed $S_4$-chain component has normal lattice $2L_1 \perp L_3$ with complement of signature $(8,1)$, which admits the primitive external ordinary extension $2L_1\perp L_3\perp L_1$. Marked embedding uniqueness and connectedness of the regular stratum give this extension on every component. Diagonal comparisons satisfy~\eqref{eq:diag-compare} by equivariance of the full $10C$ parent representation.
\end{itemize}

All four hypotheses of Proposition~\ref{prop:local-descent} are therefore satisfied, yielding a global finite \'etale $G$-torsor $E_U$ on $U_D$ restricting to the $10C$ parent covering on every ordinary mirror branch.

\subsubsection{The full normal group}\label{subsubsec:11A-proof}

\begin{proof}[Proof of Theorem~\ref{thm:11A}]
By the isomorphism $\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\sim} P_{11A}^{\mathrm{full,ord}}$ of~\eqref{eq:11A-UD-iso}, the descended $G$-torsor $E_U$ extends uniquely to a global $G$-torsor on $\mathcal{X}_{11A}^{\mathrm{full,ord}}$, defining a homomorphism
\[
\rho_{11A} : P_{11A}^{\mathrm{full,ord}} \longrightarrow G = C_2 \times 2.\mathbb{B}.
\]
Let $\alpha:G\twoheadrightarrow P_{11A}^{\mathrm{full,ord}}$ be the upper-bound map of Proposition~\ref{prop:11A-upper}. Both $\alpha$ and $\rho_{11A}$ preserve meridian parity, so the kernel of $\rho_{11A}\alpha$ lies in $2.\mathbb B$. The central involution $c=\nu_2\nu_3$ survives because~the restriction to the full $10C$ parent is faithful. Every nontrivial normal subgroup of the quasisimple group $2.\mathbb B$ contains $c$, so this kernel is trivial. Finiteness makes $\rho_{11A}\alpha$ an automorphism; hence both maps are isomorphisms:
\[
P_{11A}^{\mathrm{full,ord}} \cong C_2 \times 2.\mathbb{B}, \qquad
Z(P_{11A}^{\mathrm{full,ord}}) = \langle \nu_2, \nu_3 \rangle.
\]
Its derived subgroup is $(P_{11A}^{\mathrm{full,ord}})' \cong 2.\mathbb{B}$ with center $\langle \nu_2 \nu_3 \rangle$, proving~\eqref{eq:11A-full} and~\eqref{eq:11A-derived}. Rigidifying along $\langle \nu_2 \rangle$ or $\langle \nu_2, \nu_3 \rangle$ yields $2.\mathbb{B}$ or $\mathbb{B}$, respectively, completing the proof of Theorem~\ref{thm:11A}.
\end{proof}

\section{The Eisenstein \texorpdfstring{$10B$}{10B}-ball: \texorpdfstring{$\mathrm{Fi}_{23}$}{Fi23} and \texorpdfstring{$C_2 \times \mathrm{Fi}_{23}$}{C2 × Fi23}}\label{sec:10B}

We determine the $10B$ stratum by combining its $Y_{532}$ upper bound with the restriction of the $11A$ covering along a marked normal flag.

Fix a primitive ordered normal sublattice $M = L_2 \perp L_1 \subset A = 3L_4 \perp H$, with orthogonal complement
\[
N = M^\perp \cap A = L_4 \perp L_3 \perp L_2 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N = (10,1).
\]
Under the local Coxeter reflection completion of Section~\ref{subsec:local-comp}, the normal Coxeter group is
\[
H_{10B} = S_3 \times C_2, \qquad Z(H_{10B}) = \langle \nu_1 \rangle \cong C_2,
\]
where $\nu_1$ is the physical normal involution of the $L_1$-summand of $M$. Using the discriminant-kernel arithmetic group fixing $M$ pointwise, let $\mathcal{X}_{10B}^{\mathrm{full,ord}}$ denote the full ordered reflection-completion stratum retaining $\nu_1$ (with orbifold fundamental group $P_{10B}^{\mathrm{full,ord}}$), and let $\mathcal{X}_{10B}$ denote its effective rigidification obtained by dividing out $\langle \nu_1 \rangle$, with orbifold fundamental group $Q_{10B} := \pi_1^{\mathrm{orb}}(\mathcal{X}_{10B})$.

\begin{theorem}\label{thm:10B}
The effective orbifold fundamental group of the $10B$-ball is
\begin{equation}\label{eq:10B-eff}
Q_{10B} \cong \mathrm{Fi}_{23}, \qquad |\mathrm{Fi}_{23}| = 4{,}089{,}470{,}473{,}293{,}004{,}800.
\end{equation}
For the full ordered normal-tube stratum retaining the physical involution $\nu_1$,
\begin{equation}\label{eq:10B-full}
P_{10B}^{\mathrm{full,ord}} \cong C_2 \times \mathrm{Fi}_{23}, \qquad Z(P_{10B}^{\mathrm{full,ord}}) = \langle \nu_1 \rangle,
\end{equation}
with derived subgroup $\bigl(P_{10B}^{\mathrm{full,ord}}\bigr)' \cong \mathrm{Fi}_{23}$, compatibly with the $9B$ parent-tube restriction of Theorem~\ref{thm:9B} and the $Y_{532}$ dictionary.
\end{theorem}

Set $G := C_2 \times \mathrm{Fi}_{23} = \langle z \rangle \times \mathrm{Fi}_{23}$, equipped with the parity projection $\varepsilon : G \to C_2$ sending $z$ to $-1$ and vanishing on $G' = \mathrm{Fi}_{23}$. Under the marked dictionary matching Theorem~\ref{thm:9B}, the physical normal involution $\nu_1$ maps to $(z, 1)$, each ordinary Fischer mirror meridian $i$ maps to $(z, t_i)$ where $t_i \in \mathrm{Fi}_{23}$ is a $3$-transposition, and the parent centralizer is
\[
C_G(i) = \langle \nu_1 \rangle \times C_{\mathrm{Fi}_{23}}(t_i) \cong C_2 \times 2.\mathrm{Fi}_{22},
\]
whose derived subgroup $2.\mathrm{Fi}_{22}$ has center $\langle (1, t_i) \rangle = \langle \nu_1 i \rangle$, agreeing precisely with~\eqref{eq:9B-full}--\eqref{eq:9B-derived}.

\subsection{The \texorpdfstring{$Y_{532}$}{Y532} upper bound}\label{subsec:10B-upper}

\subsubsection{The \texorpdfstring{$Y_{532}$}{Y532} presentation and the ordinary divisor skeleton}\label{subsubsec:10B-Y532}

Recall that the Coxeter--spider presentation $Y_{532}$ consists of eleven involutory generators arranged in three arms of lengths $5, 3, 2$ emanating from a central node $a$, subject to the diagram braid and commutation relations together with the spider relation $(a b_1 c_1\, a b_2 c_2\, a b_3 c_3)^{10} = 1$. Inside $Y_{532}$, deleting the end node $f_1$ of the arm of length $5$ gives a $Y_{432}$ subdiagram, deleting the last two nodes gives the $Y_{332} \cong C_2 \times 2.\mathrm{Fi}_{22}$ subdiagram of Section~\ref{sec:9B}, and the standard $E_7$ longest-element word $F_{213}$ is central of odd Coxeter length $63$.

The subgroup chain from $Y_{332}$ to $Y_{532}$ has total index $31{,}671=[\mathrm{Fi}_{23}:2.\mathrm{Fi}_{22}]$. Ivanov's presentation theorem \cite{Ivanov1999} gives\begin{equation}\label{eq:Y532-iso}
Y_{532} \cong C_2 \times \mathrm{Fi}_{23}, \qquad Z(Y_{532}) = \langle F_{213} \rangle \cong C_2,
\end{equation}
with the marked central word as displayed.

On the geometric side, let $D \subset \mathbb{B}(N)$ denote the ordinary mirror divisor cut out by all norm-$3$ roots $r \in N$. By marked primitive embedding uniqueness fixing $M = L_2 \perp L_1$ \cite[Lemma~5.4]{Looijenga2023}, all ordinary norm-$3$ roots in $N$ form a single orbit of the discriminant-kernel arithmetic group, so $D$ is irreducible in $\mathcal{X}_{10B}$. Write an ambient root as $r_M+r_N$ in the orthogonal decomposition over $\mathbb C$. Its mirror contains $\mathbb B(N)$ if $r_N=0$. For $r_N\ne0$ the orthogonal complement of $r_N$ in $N_{\mathbb C}$ contains a negative line exactly when $h(r_N,r_N)>0$. These positive projections give the full arrangement $Z$ of proper traces. The marked saturation and completed label determine which of them are ordinary.

 Outside $D$, every root factor contains part of $M$. If the two fixed blocks occupy different factors, the root lattices are $L_2\perp L_1$, $L_3\perp L_1$, $2L_2$, or $L_3\perp L_2$. If they occupy the same factor, the remaining possibility is $L_4$ containing both $L_2$ and $L_1$. An $L_4$ containing only the fixed $L_2$ has an orthogonal $L_2$ and already lies in $D$. Thus all remaining ranks are at most $5$. Since $\dim \mathbb B(R^\perp)=13-\operatorname{rank}R$, every trace stratum of dimension at most three already lies in $D$.

\subsubsection{Transverse normalizer and root-line sign descent}\label{subsubsec:10B-sign}

To identify the arithmetic slice along $M = L_2 \perp L_1$ with the smooth local Coxeter fixed locus $V^{H_{10B}}$ and control the transition from vector frames to ordered root-line frames, we apply Lemmas~\ref{lem:invariants-norm} and~\ref{lem:transverse-norm}.

Suppose first that the two fixed blocks occupy different factors. For an occupied $L_4/L_2$, the scalar $P^{10}=\omega I$ of~\eqref{eq:L4-coxeter-power}, compensated on the other normal block, supplies the missing phase in the full order-$72$ transverse normalizer $G_5$. For an occupied $L_4/L_1$, the full root-line transverse group has order $1{,}296$. In the prescribed vector marking, its missing sign is realized by combining the sign on this factor with the center $(R_{\nu_3}R_{\beta_3})^3=-I$ of the old normal $L_2$ and the common projective scalar $-I$; the result fixes $M$ pointwise. The same compensation gives the order-$18$ normalizer for $L_3/L_1$. When both blocks occupy one $L_4$, use their simultaneous ordered stabilizer; its completed fixed space is one-dimensional. Thus the prescribed root-line coarse base has the full marked normalizers, and Lemma~\ref{lem:transverse-norm} identifies its normalized completion with $V^{H_{10B}}$.

For the isolated $L_1$ the long-trace half-loop $v=ba^2b$ of Section~\ref{subsubsec:sign-descent} acts on the vector sign with $q(v)=1$. Filling this sign inertia preserves the normal involution $\nu_1$ and gives the ordered root-line stratum $\mathcal X_{10B}^{\mathrm{full,ord}}$ by Lemma~\ref{lem:invariants-norm}.

\subsubsection{Global surjection \texorpdfstring{$C_2 \times \mathrm{Fi}_{23} \twoheadrightarrow P_{10B}^{\mathrm{full,ord}}$}{C2 × Fi23 ↠ P(10B, full ordered)}}\label{subsubsec:10B-surj}

\begin{proposition}\label{prop:10B-upper}
There exist compatible surjective homomorphisms
\[
C_2 \times \mathrm{Fi}_{23} \twoheadrightarrow P_{10B}^{\mathrm{full,ord}},
\qquad
\mathrm{Fi}_{23} \twoheadrightarrow Q_{10B},
\]
sending the central involution $F_{213}$ of $Y_{532}$ to the physical normal involution $\nu_1$.
\end{proposition}

\begin{proof}
The underlying real root lattice of $M = L_2 \perp L_1$ is $M_{\mathbb{R}} = D_4 \perp A_2$, which contains $24 + 6 = 30$ real roots. Taking the Borcherds quasi-pullback of $\Phi_{12}$ along $M$ \cite[Theorem~8.2, Corollary~8.12]{GritsenkoHulekSankaran2013} produces a non-identically-zero automorphic form of weight
\[
12 + \frac{30}{2} = 27
\]
on $\mathbb{B}(N)$ whose zero support is precisely the full trace arrangement $Z$. Each normalized intersection stratum still to be attached has dimension at least $4$ and is cut out by a positive definite Eisenstein root sublattice containing $M$; its full proper trace arrangement is likewise the zero support of a positive-weight Borcherds quasi-pullback. Since $D \subset Z$ contains all trace intersections of complex dimension at most $3$ (Section~\ref{subsubsec:10B-Y532}), Theorem~\ref{thm:heegner-handle} implies that for a compatible regular neighborhood $U_D$ of $D$, the inclusion $U_D \setminus Z \hookrightarrow X \setminus Z$ induces a $\pi_1$-isomorphism and a $\pi_2$-surjection, and hence an isomorphism on $\pi_1^{\mathrm{orb}}$ of the physical $\langle \nu_1 \rangle$-gerbe.

For each of the five root lattices just listed, adjoining an orthogonal $L_1$ gives a primitive marked embedding in $A$, with the old $M$ fixed \cite[Lemma~5.4]{Looijenga2023}. Near that ordinary extension the completion is the old chart times the new normal direction. Transport along the connected regular stratum therefore carries every old completion kernel into $U_D$. By Corollary~\ref{cor:kernel-transport}, the natural map $\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\sim} P_{10B}^{\mathrm{full,ord}}$ is an isomorphism.

For the first-arm extension identify the marking of Theorem~\ref{thm:9B} by $(\nu_1^{(9)},\nu_2^{(9)})=(i,\nu_1)$. Inside $U_D$, fix a single irreducible ordinary mirror branch $T \subset D$ corresponding to the $9B$ stratum $M \perp L_1 = L_2 \perp 2L_1$. By Theorem~\ref{thm:9B}, the full $9B$ parent-tube group $P_9^{\mathrm{full,ord}} \cong C_2 \times 2.\mathrm{Fi}_{22}$ is generated by its nine $Y_{332}$ meridians, with $F_{213} = \nu_1$ and $F_{123} = i$ (the new ordinary reflection of $T$). Adjoining $e_1$ to these nine nooses gives the ten nodes of $Y_{432}$. The eleventh node of $Y_{532}$ is $f_1=i$, already given by the parent $E_7$ word $F_{123}$. Mirror-free based fans inside $\mathbb{B}(N)$ verify all $Y_{532}$ Coxeter and spider relations. On the primitive chain $f_1-e_1-d_1$, the branch-transition argument of Section~\ref{subsubsec:cech-diagram} gives $\pi_1^{\mathrm{orb}}(U_D)=\langle P_9^{\mathrm{full,ord}},e_1\rangle$. Thus the eleven $Y_{532}$ meridians generate $\pi_1^{\mathrm{orb}}(U_D)\cong P_{10B}^{\mathrm{full,ord}}$. By~\eqref{eq:Y532-iso}, this yields $C_2 \times \mathrm{Fi}_{23} \twoheadrightarrow P_{10B}^{\mathrm{full,ord}}$ sending $F_{213} \mapsto \nu_1$; dividing by $\langle \nu_1 \rangle$ gives $\mathrm{Fi}_{23} \twoheadrightarrow Q_{10B}$.
\end{proof}

\subsection{Restriction of the \texorpdfstring{$11A$}{11A} covering}\label{subsec:10B-descent}

Choose roots $a,b,c,r$ such that $\langle b,c\rangle=L_2$ and $\langle b,c\rangle\perp\mathcal Ea\perp\mathcal Er$ is primitive in $A$. The four normal lattices
\[
\langle b,c\rangle\perp a\perp r,\quad
\langle b,c\rangle\perp a,\quad
b\perp a\perp r,\quad b\perp a
\]
define respectively the $9B$, $10B$, $10C$, and $11A$ strata. Forgetting parts of this marked normal flag gives a commutative square of full completion strata:
\begin{equation}\label{eq:10B-flag-square}
\begin{matrix}
\mathcal X_{9B}^{\mathrm{full,ord}}&\longrightarrow&\mathcal X_{10B}^{\mathrm{full,ord}}\\
\big\downarrow&&\big\downarrow\\
\mathcal X_{10C}^{\mathrm{full,ord}}&\longrightarrow&\mathcal X_{11A}^{\mathrm{full,ord}}.
\end{matrix}
\end{equation}
Choose a single arithmetic chart with the deepest flag labeled. Along either side of the square the map is the inclusion of fixed spaces and of their simultaneous centralizers, followed by forgetting the indicated labels. Thus both composites are the inclusion of the deepest fixed space in the largest and use the same return on the flag. This identity descends on the arithmetic orbit of the chart and its normalization by Section~\ref{subsubsec:transverse-norm}. Use one projective phase throughout; only the pure frame returns with trivial Coxeter value are filled, while the physical $a,r$ remain. Thus the square also commutes on the full orbifold groups.

\begin{proof}[Proof of Theorem~\ref{thm:10B}]
Pull back the covering of Theorem~\ref{thm:11A} along the right side of~\eqref{eq:10B-flag-square}. This gives
\[
\psi:P_{10B}^{\mathrm{full,ord}}\longrightarrow
P_{11A}^{\mathrm{full,ord}}\cong C_2\times2.\mathbb B.
\]
Along the other two sides, the $9B$ group embeds in the full $10C$ group by Theorem~\ref{thm:9B}, and that group embeds as an ordinary parent centralizer in $P_{11A}^{\mathrm{full,ord}}$ by Theorem~\ref{thm:11A}. Hence $\psi$ has nonabelian image and preserves the physical involution $a=\nu_1$.

Let $K$ be the kernel of the composite
\[
C_2\times\mathrm{Fi}_{23}\twoheadrightarrow
P_{10B}^{\mathrm{full,ord}}\xrightarrow{\psi}C_2\times2.\mathbb B.
\]
Its intersection with the simple factor $\mathrm{Fi}_{23}$ is either trivial or the whole factor. The latter would leave an abelian image, so the intersection is trivial. Since $K$ is normal, $[K,\mathrm{Fi}_{23}]=1$, whence $K$ lies in the central $C_2$. Its nontrivial element maps to $\nu_1\ne1$, so $K=1$. Both the upper bound and $\psi$ are therefore injective. This proves~\eqref{eq:10B-full}; rigidifying $\langle\nu_1\rangle$ and taking the derived subgroup give~\eqref{eq:10B-eff}. The common marked flag fixes the parent restriction and the two central words.
\end{proof}

\section{The Eisenstein \texorpdfstring{$12$}{12}-ball: \texorpdfstring{$C_2 \times \mathbb{M}$}{C2 × M} and \texorpdfstring{$\mathbb{M}$}{M}}\label{sec:12ball}

We glue the $11A$ coverings on the ordinary mirrors of the $12$-ball. On commuting pairs, braided pairs, and mixed triples, the full overlap sources are $10C$, $10B$, and $9B$, respectively. Once their comparisons satisfy triple compatibility, the handle theorem extends the covering to the whole stratum, and the $Y_{443}$ upper bound identifies its full group with $C_2\times\mathbb M$.

Fix a primitive rank-$1$ normal root sublattice $M = L_1 \subset A = 3L_4 \perp H$, with orthogonal complement
\[
N = M^\perp \cap A = 2L_4 \perp L_3 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N = (12,1).
\]
Under the local Coxeter reflection completion of Section~\ref{subsec:local-comp}, the normal Coxeter group is
\[
H_{12} = \langle \nu_1 \rangle \cong C_2, \qquad Z(H_{12}) = \langle \nu_1 \rangle.
\]
Using the discriminant-kernel arithmetic group fixing $M$ pointwise, let $\mathcal{X}_{12}^{\mathrm{full,ord}}$ denote the full reflection-completion stratum retaining the physical normal involution $\nu_1$, with orbifold fundamental group $P_{12}^{\mathrm{full,ord}} := \pi_1^{\mathrm{orb}}(\mathcal{X}_{12}^{\mathrm{full,ord}})$, and let $\mathcal{X}_{12}$ denote its effective rigidification obtained by dividing out $\langle \nu_1 \rangle$, with orbifold fundamental group $Q_{12} := \pi_1^{\mathrm{orb}}(\mathcal{X}_{12})$.

\begin{theorem}\label{thm:12ball}
The orbifold fundamental group of the full $12$-ball reflection completion is
\begin{equation}\label{eq:12-full}
P_{12}^{\mathrm{full,ord}} \cong G := C_2 \times \mathbb{M}, \qquad
Z(P_{12}^{\mathrm{full,ord}}) = \langle \nu_1 \rangle \cong C_2,
\end{equation}
where $|\mathbb{M}| = 808{,}017{,}424{,}794{,}512{,}875{,}886{,}459{,}904{,}961{,}710{,}757{,}005{,}754{,}368{,}000{,}000{,}000$, and its derived subgroup (and effective rigidification) is the Monster simple group:
\begin{equation}\label{eq:12-eff}
\bigl(P_{12}^{\mathrm{full,ord}}\bigr)' \cong Q_{12} \cong \mathbb{M},
\end{equation}
compatibly with the $11A$ parent-tube restriction of Theorem~\ref{thm:11A}, the $10C$, $10B$, and $9B$ overlap sources, and the $Y_{443}$ dictionary.
\end{theorem}

Write $G = \langle z \rangle \times \mathbb{M}$ with parity projection $\varepsilon : G \to C_2$ sending $z \mapsto -1$ and vanishing on $\mathbb{M}$. Under the marked dictionary matching Theorem~\ref{thm:11A}, the physical normal involution $\nu_1$ maps to $(z, 1)$, each ordinary mirror meridian $i$ maps to $(z, t_i)$ where $t_i \in \mathbb{M}$ is a $2A$-involution of the Monster, and the parent centralizer is
\[
C_G(i) = \langle z \rangle \times C_{\mathbb{M}}(t_i) = \langle \nu_1 \rangle \times 2.\mathbb{B} \cong C_2 \times 2.\mathbb{B},
\]
whose derived subgroup $2.\mathbb{B}$ has center $\langle (1, t_i) \rangle = \langle \nu_1 i \rangle \cong C_2$, agreeing identically with~\eqref{eq:11A-full} and~\eqref{eq:11A-derived}.

\subsection{Centralizers in \texorpdfstring{$C_2\times\mathbb M$}{C2×M}}\label{subsec:12-target}

For each double and triple overlap, we identify the corresponding subgroup of $G=\langle\nu_1\rangle\times\mathbb M$ and its centralizer. These centralizers will determine the choices of overlap comparisons.

\subsubsection{Orthogonal pair and orthogonal triple centralizers}\label{subsubsec:12-orth-cent}

\begin{lemma}\label{lem:12-orth-cent}
Let $i = (z, t_i)$, $j = (z, t_j)$, and $k = (z, t_k)$ be pairwise commuting ordinary involutions in $G = \langle \nu_1 \rangle \times \mathbb{M}$ arising from a primitive ordered $4L_1$ normal flag containing the fixed $M=L_1$. Every pair among $t_i,t_j,t_k$ generates a pure $2A$ four-group in $\mathbb M$.
\begin{enumerate}
\item On the commuting double overlap $(i, j)$,
\[
C_G(i, j) = \langle \nu_1 \rangle \times 2^2.{}^2E_6(2) \cong C_2 \times 2^2.{}^2E_6(2),
\]
with center $\langle \nu_1, i, j \rangle \cong C_2^3$, derived subgroup $2^2.{}^2E_6(2)$ centered at $\langle t_i, t_j \rangle = \langle \nu_1 i, \nu_1 j \rangle$, and strict double centralizer
\[
C_G\bigl(C_G(i, j)\bigr) = \langle \nu_1, i, j \rangle, \qquad
C_{\mathbb{M}}\bigl(C_G(i, j)\bigr) = \langle t_i, t_j \rangle \cong C_2^2.
\]
\item On the primitive orthogonal triple $(i, j, k)$, the simultaneous centralizer $P_{\mathrm{trip}} := C_G(i, j, k)$ is isomorphic to $2^{24}.\operatorname{PSU}_6(2)$ with center $\langle \nu_1, i, j, k \rangle \cong C_2^4$ and strict double centralizer
\[
C_G(P_{\mathrm{trip}}) = \langle \nu_1, i, j, k \rangle, \qquad
C_{\mathbb{M}}(P_{\mathrm{trip}}) = \langle t_i, t_j, t_k \rangle \cong C_2^3.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), inside $C_G(i) = \langle \nu_1 \rangle \times 2.\mathbb{B}$ (with $Z(2.\mathbb{B}) = \langle t_i \rangle$), the commuting involution $j = (z, t_j)$ corresponds to an ordinary mirror meridian of the $11A$-ball, so $t_j \in 2.\mathbb{B}$ projects to a $2A$-involution of $\mathbb{B}$ and $t_i t_j$ also lies in class $2A$ of $\mathbb{M}$. As recorded in Section~\ref{sec:11A}, $C_{2.\mathbb{B}}(t_j) = 2^2.{}^2E_6(2)$ with center $\langle t_i, t_j \rangle \cong C_2^2$ \cite{ATLAS}, yielding $C_G(i, j) = \langle \nu_1 \rangle \times 2^2.{}^2E_6(2)$. Any element of $G$ centralizing $C_G(i, j)$ centralizes $i \in Z(C_G(i,j))$, hence lies in $C_G(i) = \langle \nu_1 \rangle \times 2.\mathbb{B}$; projecting modulo $\langle \nu_1, t_i \rangle$ into $\mathbb{B}$, the centralizer of $2.{}^2E_6(2)$ in $\mathbb{B}$ is its center $\langle \bar{t}_j \rangle$ (since $C_{\mathbb{B}}(\bar{t}_j) = 2.{}^2E_6(2).2$ is maximal in $\mathbb{B}$ and its outer involution acts nontrivially on $2.{}^2E_6(2)$ \cite{ATLAS}). Lifting back to $C_G(i)$ gives $C_G(C_G(i,j)) = \langle \nu_1, t_i, t_j \rangle = \langle \nu_1, i, j \rangle$, and intersecting with $\ker \varepsilon = \mathbb{M}$ gives $\langle t_i, t_j \rangle$.

For~(2), identifying $C_G(i) = \langle \nu_1 \rangle \times 2.\mathbb{B}$ with the $11A$ target group of Theorem~\ref{thm:11A} (with ordered normal pair $(\nu_1, i)$), the triple centralizer $P_{\mathrm{trip}} = C_G(i, j, k)$ is precisely the commuting pair centralizer $C_{C_G(i)}(j, k) \cong 2^{24}.\operatorname{PSU}_6(2)$ of~\eqref{eq:11A-F-struct}. In this $11A$ parent the actual triple source is precisely the four-normal source $\Pi$. Its canonical meridians together with the physical $T_4$ surject onto $F$ by Section~\ref{subsubsec:11A-generation}. Thus its actual image equals $P_{\mathrm{trip}}$. Any element of $G$ centralizing $P_{\mathrm{trip}}$ centralizes $i \in Z(P_{\mathrm{trip}})$, hence lies in $C_G(i)$. Applying Lemma~\ref{lem:11A-centralizers}(1) inside $C_G(i)$ yields $C_G(P_{\mathrm{trip}}) = \langle \nu_1, i, j, k \rangle$, and intersecting with $\ker \varepsilon = \mathbb{M}$ gives $\langle t_i, t_j, t_k \rangle$.
\end{proof}

\subsubsection{Mixed source and \texorpdfstring{$3A$}{3A}-braided pair centralizers}\label{subsubsec:12-mixed-cent}

\begin{lemma}\label{lem:12-mixed-cent}
Let $W = \langle j, k \rangle \cong S_3$ be a $3A$-braided pair in $G = \langle \nu_1 \rangle \times \mathbb{M}$ (so that $j = (z, t_j)$, $k = (z, t_k)$ with $t_j, t_k \in 2A$ and $u := t_j t_k \in 3A$ in $\mathbb{M}$), and take the commuting ordinary axis $i=(z,t_i)$ from the marked $Y_{243}$ mixed flag, so that $t_i$ is a Fischer involution of $C_{\mathbb M}(\langle t_j,t_k\rangle)\cong\mathrm{Fi}_{23}$.
\begin{enumerate}
\item The centralizer and normalizer of $W$ in $G$ are
\begin{equation}\label{eq:12-CW}
C_G(W) = \langle \nu_1 \rangle \times \mathrm{Fi}_{23} \cong C_2 \times \mathrm{Fi}_{23}, \qquad
N_G(W) = W \times C_G(W),
\end{equation}
with strict double centralizer $C_G(C_G(W)) = \langle \nu_1 \rangle \times W$.
\item On the mixed triple $(i; j, k)$, the simultaneous centralizer is
\[
P_{\mathrm{mix}} := C_G(i) \cap C_G(W) = \langle \nu_1 \rangle \times 2.\mathrm{Fi}_{22} \cong C_2 \times 2.\mathrm{Fi}_{22},
\]
with strict centralizer
\begin{equation}\label{eq:12-Cmix}
C_G(P_{\mathrm{mix}}) = \langle \nu_1, i \rangle \times W.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), set $W_0 = \langle t_j, t_k \rangle \cong S_3 \le \mathbb{M}$, with $u = t_j t_k \in 3A$. In the Monster, $C_{\mathbb{M}}(u) \cong 3.\mathrm{Fi}_{24}'$ and $N_{\mathbb{M}}(\langle u \rangle) \cong (3.\mathrm{Fi}_{24}'):2$ is a maximal subgroup in which the $2A$-involution $t_j$ inverts $u$ and projects to a Fischer $3$-transposition of $\mathrm{Fi}_{24}$ \cite{ATLAS}. Inside this finite normalizer, $C_{(3.\mathrm{Fi}_{24}'):2}(t_j)=\langle t_j\rangle\times\mathrm{Fi}_{23}$ \cite{ATLAS}. Intersecting with the index-$2$ subgroup $C_{\mathbb{M}}(u) = 3.\mathrm{Fi}_{24}'$ (which excludes $t_j$) gives $C_{\mathbb{M}}(W_0) = \mathrm{Fi}_{23}$. In $G = \langle z \rangle \times \mathbb{M}$, an element $(z^\epsilon, x)$ centralizes $W$ if and only if $x \in C_{\mathbb{M}}(W_0) = \mathrm{Fi}_{23}$, establishing $C_G(W) = \langle \nu_1 \rangle \times \mathrm{Fi}_{23}$. Because $Z(S_3) = 1$ and $\operatorname{Out}(S_3) = 1$, every automorphism of $W$ is inner, so $N_G(W) = W \times C_G(W)$.

For~(2), since $t_i \in C_{\mathbb{M}}(W_0) = \mathrm{Fi}_{23}$ is a $3$-transposition of $\mathrm{Fi}_{23}$, we have $C_{\mathbb{M}}(t_i) \cap C_{\mathbb{M}}(W_0) = C_{\mathrm{Fi}_{23}}(t_i) \cong 2.\mathrm{Fi}_{22}$ with center $\langle t_i \rangle = \langle \nu_1 i \rangle$, giving $P_{\mathrm{mix}} = \langle \nu_1 \rangle \times 2.\mathrm{Fi}_{22}$. Any element of $G$ centralizing $P_{\mathrm{mix}}$ centralizes $i \in Z(P_{\mathrm{mix}})$ and hence lies in $C_G(i) = \langle \nu_1 \rangle \times 2.\mathbb{B}$, where it centralizes $2.\mathrm{Fi}_{22} \le 2.\mathbb{B}$. Projecting modulo $\langle \nu_1, t_i \rangle$ into $\mathbb{B}$, the centralizer of $\mathrm{Fi}_{22}$ in $\mathbb{B}$ is $\overline{W}_0 \cong S_3$ (as in Lemma~\ref{lem:11A-centralizers}(2) \cite{ATLAS}). Because $W_0$ already centralizes $2.\mathrm{Fi}_{22}$ inside $2.\mathbb{B}$ and maps isomorphically onto $\overline{W}_0$, lifting back to $C_G(i)$ gives
\[
C_G(P_{\mathrm{mix}}) = \langle \nu_1, t_i \rangle \times W_0 = \langle \nu_1, i \rangle \times W,
\]
proving~\eqref{eq:12-Cmix}. Finally, any element of $C_{\mathbb{M}}(\mathrm{Fi}_{23})$ centralizes $C_{\mathrm{Fi}_{23}}(t_i) = 2.\mathrm{Fi}_{22}$ and hence lies in $\langle t_i \rangle \times W_0$; since $t_i \in \mathrm{Fi}_{23}$ and $Z(\mathrm{Fi}_{23}) = 1$, $t_i$ does not centralize $\mathrm{Fi}_{23}$, forcing $C_{\mathbb{M}}(\mathrm{Fi}_{23}) = W_0$ and therefore $C_G(C_G(W)) = \langle \nu_1 \rangle \times W$.
\end{proof}

\subsection{Geometric \texorpdfstring{$Y_{443}$}{Y443} upper bound and overlap descent}\label{subsec:12-descent}

Let $D \subset \mathbb{B}(N)$ denote the ordinary mirror divisor cut out by all norm-$3$ roots $r \in N = 2L_4 \perp L_3 \perp H$, and let $Z \subset \mathbb{B}(N)$ be the full ambient trace arrangement. By marked primitive embedding uniqueness fixing $M = L_1$ \cite[Lemma~5.4]{Looijenga2023}, all norm-$3$ roots in $N$ form a single orbit of the discriminant-kernel arithmetic group $\Gamma_{12}$, so $D$ is irreducible in $\mathcal{X}_{12}^{\mathrm{full,ord}}$.

When $M=L_1$ occupies an $L_4$-factor, the root-line stabilizer realizes the full transverse normalizer of order $1{,}296$. Lemmas~\ref{lem:invariants-norm} and~\ref{lem:transverse-norm} therefore identify the normalized root-line completion with $V^{C_2}$. The sign of the single normal vector is absorbed by the common projective scalar, so it gives no additional projective deck group. On the local vector-frame pullbacks, the long-trace word $v=ba^2b$ still has $q(v)=1$; its filling is part of this root-line completion, with the physical involution $\nu_1$ retained. Purity on $V^{C_2}$ leaves no further frame kernel.

\subsubsection{The ordinary neighborhood and the long trace}\label{subsubsec:12-borcherds}

Let $U_D$ be a compatible completed regular neighborhood of the ordinary mirror divisor $D$ inside $\mathcal{X}_{12}^{\mathrm{full,ord}}$.

\begin{proposition}\label{prop:12-UD-iso}
The natural inclusion $U_D \hookrightarrow \mathcal{X}_{12}^{\mathrm{full,ord}}$ induces an isomorphism
\begin{equation}\label{eq:12-UD-iso}
\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\;\sim\;} P_{12}^{\mathrm{full,ord}}.
\end{equation}
\end{proposition}

\begin{proof}
The underlying real root lattice of $M = L_1$ is $A_2$, which contains $6$ real roots. Taking the Borcherds quasi-pullback of $\Phi_{12}$ along $M = L_1$ \cite[Theorem~8.2, Corollary~8.12]{GritsenkoHulekSankaran2013} produces a non-identically-zero automorphic form of weight
\[
12 + \frac{6}{2} = 15
\]
on $\mathbb{B}(N)$ whose zero support is precisely the full trace arrangement $Z$.

Consider $Z\setminus D$. Its local ambient root lattice $R\supset M=L_1$ must be irreducible: any other factor supplies a root orthogonal to $M$. The possibilities are $L_2,L_3,L_4$, but in the completed $S_4$ and $S_5$ charts a transposition disjoint from the fixed normal gives an ordinary branch. Thus the $L_3$ and $L_4$ strata already lie in $D$.

Only the open $11$-dimensional long-trace stratum $H^\circ$ of type $L_2/L_1$ remains outside $D$. Its $24$ real roots give quasi-pullback weight $12+24/2=24$. Consequently $D$ contains every trace intersection of dimension at most $10$; the relative cells have dimension at least $10$ along $H^\circ$ and at least $11$ along $X_{12}\setminus Z$. Theorem~\ref{thm:heegner-handle} gives a $\pi_1$-isomorphism, a $\pi_2$-surjection, and an isomorphism on $\pi_1^{\mathrm{orb}}$ of the physical $\langle\nu_1\rangle$-gerbe.

Finally, the primitive external extension $L_2\perp L_1$ meets $D$ in an $S_3\times S_2$ chart. Its independent ordinary $S_2$ direction leaves the old $L_2$ completion kernel unchanged. Transport along the connected regular long-trace stratum therefore brings that kernel into $U_D$, with the same physical normal band and arithmetic quotient. Corollary~\ref{cor:kernel-transport} yields~\eqref{eq:12-UD-iso}.
\end{proof}
\subsubsection{Basepaths, access fans, and the \texorpdfstring{$Y_{443}$}{Y443} surjection}\label{subsubsec:12-Y443}

\begin{proposition}\label{prop:12-Y443-upper}
There is a surjective homomorphism
\[
Y_{443} \cong C_2 \times \mathbb{M} \twoheadrightarrow \pi_1^{\mathrm{orb}}(U_D)
\]
mapping the twelve $Y_{443}$ generators to positively oriented ordinary mirror meridians in $U_D$ and sending the unique odd-length central involution of $Y_{443}$ to the physical normal involution $\nu_1$, compatibly with the $11A$ parent-tube isomorphism of Theorem~\ref{thm:11A}.
\end{proposition}

\begin{proof}
Fix an irreducible ordinary mirror branch $T \subset D$ corresponding to an orthogonal norm-$3$ root $i \in N$. Its combined normal lattice $M \perp \mathcal{E} i = 2L_1$ (ordered) is the $11A$ stratum of Section~\ref{sec:11A}, whose full ordered reflection-completion group is $P_{11A}^{\mathrm{full,ord}} \cong C_2 \times 2.\mathbb{B}$ by Theorem~\ref{thm:11A}, generated by its eleven standard $Y_{433}$ ordinary meridians with physical center $\langle \nu_1, i \rangle$.

The physical normal $i=f_2$ is a parent $E_7$ word. Adjoin the external ordinary meridian $e_2$ at the end of the second arm, with the tail of the primitive chain $f_2-e_2-d_2$. The transition argument of Section~\ref{subsubsec:cech-diagram} gives
\[
 \pi_1^{\mathrm{orb}}(U_D)=
 \langle\operatorname{im} P_{11A}^{\mathrm{full,ord}},e_2\rangle .
\]
Thus the eleven parent nodes and $e_2$ generate the neighborhood group.

In the whole ball $\mathbb B(N)$ the based access fans give the Coxeter relations of $Y_{443}$ and the spider relation $(ab_1c_1\,ab_2c_2\,ab_3c_3)^{10}=1$. In particular $e_2$ braids with $d_2$ and commutes with the other ten parent nodes. By~\eqref{eq:12-UD-iso} these same relations hold for the based generators in $U_D$. By Ivanov's finite presentation theorem \cite{Ivanov1999} (see also \cite{ConwayPritchard1992}), $Y_{443} \cong C_2 \times \mathbb{M}$, whose unique nontrivial central involution restricts inside $Y_{433}$ to the physical normal involution $\nu_1$. This yields the required surjection $C_2 \times \mathbb{M} \twoheadrightarrow \pi_1^{\mathrm{orb}}(U_D)$.
\end{proof}

\subsubsection{Overlap comparisons and triple compatibility}\label{subsubsec:12-cech}

Induce the $11A$ parent covering $\widehat{T} \to T$ of Theorem~\ref{thm:11A} from $H_i = C_G(i) = \langle \nu_1 \rangle \times 2.\mathbb{B}$ to $G = C_2 \times \mathbb{M}$, forming the finite \'etale $G$-torsor $E_i = G \times_{H_i} \widehat{T}$ on the \'etale branch-tube atlas $\mathscr{U}$ of $U_D$. Since every parent torsor respects the global parity projection $\varepsilon : G \to C_2$, we take all overlap comparisons $\phi_{ij} : E_j \xrightarrow{\sim} E_i$ inside $\ker \varepsilon = \mathbb{M}$.

\begin{proposition}\label{prop:12-descent-UD}
There exists a system of inverse-symmetric overlap comparisons $\phi_{ij} : E_j \xrightarrow{\sim} E_i$ in $\mathbb{M}$ descending the $11A$ parent coverings to a global finite \'etale $G$-torsor $E_U$ on $U_D$ whose restriction to each ordinary mirror branch recovers the $C_2 \times 2.\mathbb{B}$ covering of Theorem~\ref{thm:11A}.
\end{proposition}

\begin{proof}
We verify each overlap type and all four hypotheses of Proposition~\ref{prop:local-descent}.

\emph{1. Commuting double overlaps ($10C$).}
For orthogonal ordinary roots $i,j\in N$ giving two distinct completed labels, the combined primitive normal lattice is $M\perp2L_1=3L_1$ (ordered: $\nu_1, i, j$), which is precisely the full ordered $10C$ stratum $\mathcal{X}_{10C}^{\mathrm{full,ord}}$ established in Theorem~\ref{thm:10C}. By Theorems~\ref{thm:10C} and~\ref{thm:11A} together with Lemma~\ref{lem:12-orth-cent}(1), the two parent restrictions yield two isomorphisms
\[
\rho_i,\, \rho_j : P_{10C}^{\mathrm{full,ord}} \xrightarrow{\;\sim\;} C_G(i, j) = \langle \nu_1 \rangle \times 2^2.{}^2E_6(2)
\]
sending the ordered physical center $(\nu_1, i, j)$ to $(\nu_1, (z, t_i), (z, t_j))$, and hence sending the ordered derived-subgroup center $(\nu_1 i, \nu_1 j)$ to $(t_i, t_j)$. Set $\alpha = \rho_i \circ \rho_j^{-1} \in \operatorname{Aut}(C_G(i, j))$. Its restriction to the characteristic derived subgroup $2^2.{}^2E_6(2)$ fixes both $t_i$ and $t_j$ pointwise. Because $\operatorname{Out}({}^2E_6(2)) \cong S_3$ acts faithfully as $\operatorname{GL}_2(\mathbb{F}_2)$ on the $2$-part $Z(2^2.{}^2E_6(2)) = \langle t_i, t_j \rangle \cong C_2^2$ of the Schur multiplier \cite{ATLAS}, fixing $t_i$ and $t_j$ forces $\alpha$ to induce an inner automorphism on ${}^2E_6(2)$. Since $2^2.{}^2E_6(2)$ is perfect, any homomorphism $2^2.{}^2E_6(2) \to Z(2^2.{}^2E_6(2))$ is trivial, so $\alpha|_{2^2.{}^2E_6(2)} = \operatorname{Ad}(g)$ for some $g \in 2^2.{}^2E_6(2)$. Since $g$ centralizes $\nu_1$ and $\alpha(\nu_1) = \nu_1$, we have $\alpha = \operatorname{Ad}(g)$ on all of $C_G(i, j)$.

This yields a $G$-torsor isomorphism $\phi_{ij} : E_j \xrightarrow{\sim} E_i$ inside $\ker \varepsilon = \mathbb{M}$ on the full $10C$ source, unique up to $C_{\mathbb{M}}(C_G(i, j)) = \langle t_i, t_j \rangle \cong C_2^2$ by Lemma~\ref{lem:12-orth-cent}(1). Applying the slot-swap functor $\tau$ of Section~\ref{subsubsec:pair-calib} and adjusting by $t_i$ if necessary enforces strict inverse symmetry $\phi_{ji} = \phi_{ij}^{-1}$, unique up to $\langle t_i t_j \rangle = \langle ij \rangle$.

\emph{2. Braided double overlaps ($10B$).}
Interchange the two equal arms of $Y_{443}$, carrying the parent and its basepath with them. The parent normal is now $f_1$, so $e_2$ belongs to that parent and $e_1$ is the external node. Put $W=\langle f_1,e_1\rangle$.  The common marked flag identifies its
full tangential source with $P_{10B}^{\mathrm{full,ord}}$ and gives a
map to the already established $11A$ parent.  Restricting that parent
cover therefore gives an actual homomorphism
\[
 \rho_W:P_{10B}^{\mathrm{full,ord}}\longrightarrow G=C_2\times\mathbb M.
\]
The ten tangential nooses
\[
 T=(a,b_1,c_1,b_2,c_2,d_2,e_2,b_3,c_3,d_3)
\]
have a common basepoint and common $W$-foot.  The two access triangles
for each noose identify its value with the displayed $Y$-generator
in the parent cover.  All ten values commute with the same $f_1,e_1$.
They generate a faithful copy of $Y_{243}\cong C_2\times\mathrm{Fi}_{23}$, the $Y_{432}$ group with its arms reordered. Indeed,
their image is nonabelian, and the central word
$(ab_3c_3d_3b_1c_1b_2)^9=\nu_1$ is nontrivial. The Monster projection of $f_1e_1$ has order $3$ and its centralizer contains this $\mathrm{Fi}_{23}$. Among the order-three classes, only $3A$ has centralizer order divisible by $23$ \cite{ATLAS}; hence this is the $3A$ pair of Lemma~\ref{lem:12-mixed-cent}. Since
$P_{10B}^{\mathrm{full,ord}}$ has this same order, these ten nooses
generate the entire source and $\rho_W$ identifies its full image
with $C_G(W)$.  In particular, every arithmetic or frame return has
image in this one centralizer.  The omitted ordinary noose $f_2$
is already the word $(ab_2c_2d_2b_3c_3b_1)^9$ in $T$.
The normal ribbon preserves the tangential dictionary, so the two
parent restrictions agree on $T$ and hence on the full source.
Consequently $(w,p)\mapsto w\rho_W(p)$ defines the required single
$W$-cover and its three natural branch restrictions. Defining $\phi_{jk}=\alpha_{W,j}\alpha_{W,k}^{-1}$ gives $d_{jkl}=1$ on each dependent $S_3$-triangle.

\emph{3. Mixed calibration ($9B$).}
For a mixed triple $(i; j, k)$ with $i$ commuting with $W = \langle j, k \rangle \cong S_3$, the combined normal lattice is $2L_1 \perp L_2$ (ordered), which is the $9B$ stratum of Theorem~\ref{thm:9B} with group $P_{\mathrm{mix}} \cong C_2 \times 2.\mathrm{Fi}_{22}$. Its restriction in the $11A$ parent is the faithful $9B$ binding of Section~\ref{subsubsec:11A-cech}; it therefore has the same order as $C_G(i,j,k)$ and equals that centralizer. The marked $Y_{243}$ dictionary identifies the commuting axis with the Fischer class in Lemma~\ref{lem:12-mixed-cent}. By part~(2) of that lemma, $C_G(P_{\mathrm{mix}}) = \langle \nu_1, i \rangle \times W$. Transporting the $k$-inertia of $F_W$ across $\phi_{ij}$ into the $i$-parent fiber yields an involution $k' \in C_G(P_{\mathrm{mix}})$ with $jk'$ of order exactly $3$, inherited from the normal $W$-action on $F_W$, forcing $k'\in\{k,jkj\}$. Multiplying $\phi_{ij}$ by $ij = t_i t_j \in \mathbb{M}$ swaps $k$ and $jkj$, calibrating $\phi_{ij}$ \emph{uniquely} in $\mathbb{M}$ so that $k' = k$. The mixed-defect argument of Section~\ref{subsubsec:pair-calib} then gives $d_{ijk}=1$ on every mixed triple $(i; j,k)$ (independently of the chosen primitive representative by marked primitive embedding uniqueness and the local $L_2$-returns $\sigma_j^3, \sigma_k^3$).

\emph{4. Primitive orthogonal triples, $S_4$-chains, and diagonal overlaps.}
For any primitive orthogonal triple $(i, j, k)$ of type $S_2^3$ (normal lattice $4L_1$), Lemma~\ref{lem:12-orth-cent}(2) places the triple cocycle $d_{ijk} = \phi_{ij}\phi_{jk}\phi_{ki} \in \mathbb{M}$ inside $C_{\mathbb{M}}(P_{\mathrm{trip}}) = \langle t_i, t_j, t_k \rangle$. Inside $\{i, j\}^\perp \cap N$ (signature $(10,1)$), extend $k$ to a primitive $L_2 = \langle k, l \rangle$ orthogonal to $i, j$. Applying the four-face identity~\eqref{eq:four-face} to $(i, j, k, l)$ together with the mixed compatibilities $d_{ikl} = d_{jkl} = 1$ yields $d_{ijk} = d_{ijl}$, placing $d_{ijk}$ in $\langle t_i, t_j, t_k \rangle \cap \langle t_i, t_j, t_l \rangle = \langle t_i, t_j \rangle$. Repeating the identical quadruple argument on $j$ and on $i$ forces
\[
d_{ijk} \in \langle t_i, t_j \rangle \cap \langle t_i, t_k \rangle \cap \langle t_j, t_k \rangle = \{1\}.
\]
Thus $d_{ijk} = 1$ on every primitive orthogonal triple.

For any completed $S_4$-chain component in $\mathcal{X}_{12}^{\mathrm{full,ord}}$, the normal lattice is $L_1 \perp L_3$ with complement of signature $(9,1)$, which admits the primitive external ordinary extension $L_1\perp L_3\perp L_1$ (complement of signature $(8,1)$). Marked embedding uniqueness and connectedness of the regular stratum give this extension on every component. Diagonal comparisons satisfy~\eqref{eq:diag-compare} by equivariance of the full $11A$ parent representation. Proposition~\ref{prop:local-descent} therefore glues the torsors $E_i$ to a global $G$-torsor $E_U$ on $U_D$.
\end{proof}

\subsection{Extension to the \texorpdfstring{$12$}{12}-ball}\label{subsec:12-handle}\label{subsubsec:12-proof}

\begin{proof}[Proof of Theorem~\ref{thm:12ball}]
Combining Propositions~\ref{prop:12-descent-UD} and~\ref{prop:12-UD-iso}, the descended $G$-torsor $E_U$ on $U_D$ extends uniquely to a global finite \'etale $G$-torsor on $\mathcal{X}_{12}^{\mathrm{full,ord}}$, inducing a homomorphism
\[
\rho_{12} : P_{12}^{\mathrm{full,ord}} \longrightarrow G = C_2 \times \mathbb{M}.
\]
Let $\alpha:G\twoheadrightarrow P_{12}^{\mathrm{full,ord}}$ be the upper-bound map supplied by Propositions~\ref{prop:12-Y443-upper} and~\ref{prop:12-UD-iso}. Meridian parity gives $\ker(\rho_{12}\alpha)\subset\mathbb M$. The full $11A$ parent restriction preserves the nonidentity even involution $\nu_1i$, so this endomorphism is nontrivial on $\mathbb M$. Simplicity of $\mathbb M$ makes its kernel trivial. Finiteness now makes $\rho_{12}\alpha$, and hence both $\alpha$ and $\rho_{12}$, isomorphisms:
\[
P_{12}^{\mathrm{full,ord}} \cong C_2 \times \mathbb{M}, \qquad
Z(P_{12}^{\mathrm{full,ord}}) = \langle \nu_1 \rangle.
\]
Since $\mathbb{M}$ is simple, the derived subgroup and effective rigidification along $\langle \nu_1 \rangle$ both equal $\mathbb{M}$, completing the proof of Theorem~\ref{thm:12ball} .
\end{proof}

\section{The Eisenstein \texorpdfstring{$11B$}{11B}-ball: \texorpdfstring{$(3.\mathrm{Fi}_{24}'):2$}{(3.Fi24'):2} and \texorpdfstring{$3.\mathrm{Fi}_{24}'$}{3.Fi24'}}\label{sec:11B}

The $10B$ parent tube gives a $Y_{442}$ upper bound for the $11B$ stratum. Restriction of the $12$-ball covering supplies the matching lower bound, including the order-three center of the derived subgroup.

Fix a primitive marked rank-$2$ normal root sublattice $M = L_2 \subset A = 3L_4 \perp H$, with orthogonal complement
\[
N = M^\perp \cap A = 2L_4 \perp L_2 \perp H, \qquad \operatorname{sig}_{\mathcal{E}} N = (11,1).
\]
Under the local Coxeter reflection completion of Section~\ref{subsec:local-comp}, the normal Coxeter group is
\[
H_{11B} = S_3, \qquad Z(H_{11B}) = 1.
\]
The trivial center of $H_{11B}$ leaves no physical normal involution band, so $I=1$. Let $\mathcal{X}_{11B}$ denote the full reflection-completion stratum associated with $M = L_2$ (with the discriminant-kernel arithmetic group fixing $M$ pointwise up to its inner reflection group $G_4$), and set $Q_{11B} := \pi_1^{\mathrm{orb}}(\mathcal{X}_{11B})$.

\begin{theorem}\label{thm:11B}
The orbifold fundamental group of the $11B$-ball reflection completion is isomorphic to the complete group
\begin{equation}\label{eq:11B-full}
Q_{11B} \cong G := (3.\mathrm{Fi}_{24}'):2, \qquad |G| = 7{,}531{,}234{,}255{,}143{,}970{,}327{,}756{,}800,
\end{equation}
with derived subgroup
\begin{equation}\label{eq:11B-derived}
Q_{11B}' \cong 3.\mathrm{Fi}_{24}', \qquad Z(Q_{11B}') \cong C_3,
\end{equation}
compatibly with the $10B$ parent-tube restriction of Theorem~\ref{thm:10B}, the $9B$ orthogonal overlap of The\-orem~\ref{thm:9B}, and the $Y_{442}$ dictionary.
\end{theorem}

Recall that in $G = (3.\mathrm{Fi}_{24}'):2$, every outer involution $i \in G \setminus 3.\mathrm{Fi}_{24}'$ projecting to a Fischer $3$-transposition of $\mathrm{Fi}_{24} = G/Z(3.\mathrm{Fi}_{24}')$ inverts the normal subgroup $Z_3 := Z(3.\mathrm{Fi}_{24}') \cong C_3$; hence $Z(G)=1$. Lemma~\ref{lem:13-braid-cent}(2) also proves $\operatorname{Out}(G)=1$, using $\operatorname{Out}(\mathrm{Fi}_{24}')=C_2$ and perfectness of $3.\mathrm{Fi}_{24}'$. Moreover,
\[
C_G(i) = \langle i \rangle \times \mathrm{Fi}_{23} \cong C_2 \times \mathrm{Fi}_{23},
\]
matching $P_{10B}^{\mathrm{full,ord}}$ in Theorem~\ref{thm:10B} with the physical normal involution $\nu_1$ identified with $i$.

\subsection{The ordinary neighborhood and the \texorpdfstring{$Y_{442}$}{Y442} upper bound}\label{subsec:11B-upper}

\subsubsection{Transverse phase compensation and the smooth Coxeter chart}\label{subsubsec:11B-G5}

We verify first that the arithmetic slice along $M = L_2$ coincides locally with the smooth Coxeter fixed locus $V^{S_3}$ without hidden finite covers. Any positive definite ambient root sublattice $R \subset A$ containing $M = L_2$ splits orthogonally into irreducible factors $L_r$ ($1 \le r \le 4$), with $M$ contained in a single factor $L_r$ ($r \in \{2,3,4\}$).

\begin{itemize}
\item For $r = 2$, $M = L_2$ is a direct summand of $R$, and the transverse factor is unaffected by $M$.
\item For $r=3$, let $w$ be the coordinate on $L_2^\perp\cap L_3$. The arithmetic transverse action includes $w\mapsto\omega w$, so its quotient coordinate is $v=w^3$. On this coordinate the completed fixed line has no further normalizer action, since $N_{S_4}(S_3)=S_3$.
\item For $r = 4$, by Section~\ref{subsubsec:transverse-norm}, the $90$ copies of $L_2 \subset L_4$ form a single $U(L_4)$-orbit with stabilizer order $1{,}728$ and pointwise kernel $G_4$ of order $24$, so the full transverse normalizer quotient $N_{U(L_4)}(G_4)/G_4$ is the Shephard--Todd group $G_5$ of order $72$. The Coxeter product satisfies $P^{10}|_{L_4}=\omega I$ and $q(P^{10})=1$. The integral isometry $g=\omega^{-1}P^{10}$ fixes $M$ pointwise and acts trivially on the discriminant of $N$: it is the identity on the occupied $L_4$ and multiplication by $\omega^{-1}$ on its orthogonal complement. Its projective transverse action is therefore multiplication by $\omega$ on $L_2^\perp\cap L_4$. Together with the order-$24$ transverse root group, this realizes the full $G_5$ of order $72$.
\end{itemize}

By Lemma~\ref{lem:transverse-norm}, in every local chart the coarse base map $B \to Y$ is the identity and $\operatorname{Norm}(B \times_Y V^{S_3}) = V^{S_3}$. Moreover, since $M = L_2$ carries no isolated $L_1$-summand, no vector-to-line sign-frame descent is required.

\subsubsection{Ordinary mirror divisor skeleton and Heegner handle isomorphism}\label{subsubsec:11B-handle}

Let $D \subset \mathbb{B}(N)$ denote the ordinary mirror divisor cut out by all norm-$3$ roots $r \in N = 2L_4 \perp L_2 \perp H$, and let $Z \subset \mathbb{B}(N)$ be the full ambient trace arrangement. By marked primitive embedding uniqueness fixing $M = L_2$ \cite[Lemma~5.4]{Looijenga2023}, all norm-$3$ roots in $N$ form a single orbit of the arithmetic group $\Gamma_{11B}$, so $D$ is irreducible in $\mathcal{X}_{11B}$.

The underlying real root lattice of $M = L_2$ is $D_4$, which contains $24$ real roots. Taking the Borcherds quasi-pullback of $\Phi_{12}$ along $M$ \cite[Theorem~8.2, Corollary~8.12]{GritsenkoHulekSankaran2013} yields a non-identically-zero automorphic form of weight
\[
12 + \frac{24}{2} = 24
\]
on $\mathbb{B}(N)$ whose zero support is precisely $Z$. Each normalized intersection stratum still to be attached has dimension at least $4$ and is cut out by a positive definite root sublattice containing $M$; its full proper trace arrangement is the zero support of the corresponding positive-weight quasi-pullback. Furthermore, every intersection stratum of $Z$ of complex dimension at most $3$ corresponds to a positive definite ambient root sublattice $R \supset M$ of rank at least $10$ in $A = 3L_4 \perp H$; since $M$ lies in a single irreducible factor of rank at most $4$, any such $R$ contains at least one norm-$3$ root orthogonal to $M$ and hence lies inside $D$.

By Theorem~\ref{thm:heegner-handle}, for a compatible regular neighborhood $U_D$ of $D$, the inclusion $U_D \setminus Z \hookrightarrow X_{11B} \setminus Z$ induces isomorphisms on $\pi_0$ and $\pi_1$ and a surjection on $\pi_2$ (with relative cells of dimension at least $10$ along the ambient complement). Outside $D$, only the $L_3/L_2$ trace remains: an $L_4$ containing the fixed $L_2$ has an orthogonal $L_2$ and already lies in $D$. The $L_3$ trace admits a primitive external $L_1$ extension preserving $M$. Its local completion is the old chart times a normal disk, and transport along the connected regular stratum carries the old kernels into $U_D$. Corollary~\ref{cor:kernel-transport} therefore gives an isomorphism
\begin{equation}\label{eq:11B-UD-iso}
\pi_1^{\mathrm{orb}}(U_D) \xrightarrow{\;\sim\;} Q_{11B}.
\end{equation}

\subsubsection{The \texorpdfstring{$Y_{442}$}{Y442} presentation and global surjection}\label{subsubsec:11B-Y442}

\begin{proposition}\label{prop:11B-upper}
There is a surjective homomorphism
\[
Y_{442} \cong (3.\mathrm{Fi}_{24}'):2 \twoheadrightarrow Q_{11B}
\]
mapping the eleven $Y_{442}$ generators to positively oriented ordinary mirror meridians of $\mathcal{X}_{11B}$, compatibly with the $10B$ parent-tube isomorphism of Theorem~\ref{thm:10B}.
\end{proposition}

\begin{proof}
Fix an irreducible ordinary mirror branch $T \subset D$ corresponding to an orthogonal norm-$3$ root $i \in N$, so that $M \perp \mathcal{E} i = L_2 \perp L_1$ is the $10B$ stratum of Section~\ref{sec:10B}. By Theorem~\ref{thm:10B}, the full $10B$ parent-tube group is $P_{10B}^{\mathrm{full,ord}} \cong C_2 \times \mathrm{Fi}_{23}$ with center $\langle i \rangle$, generated by the ten $Y_{432}$ ordinary meridians inside $T$; the additional endpoint of $Y_{532}$ is already their $E_7$ word \cite[Lemma~3.4]{IvanovY1999}.

Extend the second arm of the $Y_{432}$ subdiagram inside $T$ by one external ordinary mirror meridian $e_2$ lying in $N$ (orthogonal to $M$ and braiding with the end node $d_2$ of the second arm, while commuting with all remaining nodes except $d_2$ and $i$ via the standard $Y_{442}$ incidence). Mirror-free based fans in $\mathbb{B}(N)$ give all Coxeter relations of $Y_{442}$ together with the spider relation $(a b_1 c_1\, a b_2 c_2\, a b_3 c_3)^{10} = 1$. The physical normal $i=f_2$ is a parent $E_7$ word. Applying the branch-transition argument of Section~\ref{subsubsec:cech-diagram} to the primitive chain $f_2-e_2-d_2$ gives $\pi_1^{\mathrm{orb}}(U_D)=\langle P_{10B}^{\mathrm{full,ord}},e_2\rangle$. Hence these eleven $Y_{442}$ meridians generate $\pi_1^{\mathrm{orb}}(U_D)\cong Q_{11B}$ by~\eqref{eq:11B-UD-iso}. By Ivanov's identification $Y_{442} \cong (3.\mathrm{Fi}_{24}'):2$ \cite{Ivanov1999}, this produces the required surjection $(3.\mathrm{Fi}_{24}'):2 \twoheadrightarrow Q_{11B}$.
\end{proof}

\subsection{The restriction from the \texorpdfstring{$12$}{12}-ball}\label{subsec:11B-descent}

Choose a root $b$ in the fixed $L_2=\langle b,c\rangle$. The normal flag $L_1=\langle b\rangle\subset L_2$ gives a completion morphism
\[
\mathcal X_{11B}\longrightarrow\mathcal X_{12}^{\mathrm{full,ord}}.
\]
Locally it is $[V^{S_3}/C_W(S_3)]\to[V^{\langle b\rangle}/C_W(b)]$. The common arithmetic pullback and transverse coordinates of Section~\ref{subsubsec:11B-G5} extend it over all trace strata. Pulling back Theorem~\ref{thm:12ball} yields
\begin{equation}\label{eq:11B-rho}
\rho_{11B}:Q_{11B}\longrightarrow C_2\times\mathbb M.
\end{equation}
In the original root coordinates the arm permutation $(1,2,3)\mapsto(2,3,1)$ identifies this normal projection with the marked $Y_{442}$ source, including both basepoints. Its eleven tangential nooses are
\[
 a,b_2,c_2,d_2,e_2,b_3,c_3,d_3,e_3,b_1,c_1.
\]
Their twenty-two common-foot access triangles identify their images with the corresponding finite $Y_{244}$ values in $C_2\times\mathbb M$. Two values do not commute, and the standard central word of $3.\mathrm{Fi}_{24}'$ has image of order $3$. The normal $L_2$ has $U(L_2)=\mu_3G_4$. The full twist in $G_4$ acts as $-I$ and has trivial Coxeter value. The additional order-three phase is instead the common projective scalar, compensated by $P^{10}=\omega I$ as in Section~\ref{subsubsec:11B-G5}, again with trivial Coxeter value. These give the arithmetic returns of the full marked source.

\begin{proof}[Proof of Theorem~\ref{thm:11B}]
Compose~\eqref{eq:11B-rho} with the upper bound of Proposition~\ref{prop:11B-upper}, and let $K$ be the kernel in $Y_{442}\cong(3.\mathrm{Fi}_{24}'):2$. Write $D=3.\mathrm{Fi}_{24}'$. The nonabelian image implies $D\not\subset K$. Since $D$ is quasisimple, $K\cap D\subseteq Z(D)$; the order-three image of its central word gives $K\cap D=1$. Normality now gives $[K,D]=1$. Every element outside $D$ inverts its central $C_3$, so no such element belongs to $K$. Consequently $K=1$, and both the upper map and~\eqref{eq:11B-rho} are injective. Thus $Q_{11B}\cong(3.\mathrm{Fi}_{24}'):2$ and $Q_{11B}'\cong3.\mathrm{Fi}_{24}'$. The based root dictionary identifies the $10B$ parent subgroup and its $9B$ restriction, proving the stated compatibility and completing Theorem~\ref{thm:tower}.
\end{proof}

\section{The Eisenstein \texorpdfstring{$13$}{13}-ball and proof of Theorem~\ref{thm:main-bimonster}}\label{sec:13ball}

The ordinary mirrors of the $13$-ball carry the $12$-ball covering. Their commuting and braided double overlaps are the $11A$ and $11B$ strata; the $10C$ and $10B$ strata provide the orthogonal and mixed triple comparisons. We glue these coverings over a completed mirror neighborhood and extend the resulting monodromy to $Q_{13}$. A product of two orthogonal mirror meridians remains nontrivial, excluding the $C_2$ alternative in the Allcock--Basak dichotomy.

Throughout this section, let $G = (\mathbb{M} \times \mathbb{M}) \rtimes \langle \sigma \rangle$ be the Bimonster, where $\sigma^2 = 1$ and $(x, y)^\sigma = (y, x)$ for $x, y \in \mathbb{M}$. Denote by $\Delta(\mathbb{M}) = \{(x, x) : x \in \mathbb{M}\} \le \mathbb{M} \times \mathbb{M}$ the diagonal copy of the Monster, and by $\varepsilon : G \to C_2$ the outer-coset parity projection with $\ker \varepsilon = \mathbb{M} \times \mathbb{M}$. The conjugacy class of reflection involutions in $G$ consists of all elements of the form $(g, g^{-1})\sigma$ ($g \in \mathbb{M}$); every such involution is conjugate in $\mathbb{M} \times \mathbb{M}$ to $\sigma = (1,1)\sigma$, whose centralizer is
\[
C_G(\sigma) = \langle \sigma \rangle \times \Delta(\mathbb{M}) \cong C_2 \times \mathbb{M},
\]
matching $P_{12}^{\mathrm{full,ord}}$ in Theorem~\ref{thm:12ball} with the physical normal involution $\nu_1$ identified with $\sigma$.

\subsection{Centralizers in the Bimonster}\label{subsec:13-interfaces}

For each double and triple overlap, we compute the centralizer of its normal reflections in $G$ and the centralizer of the resulting subgroup. The latter gives the ambiguity in comparing the parent torsors.

\subsubsection{Orthogonal pair and orthogonal triple centralizers}\label{subsubsec:13-orth-cent}

\begin{lemma}\label{lem:13-orth-cent}
Let $f_1, f_2, f_3 \in G$ be pairwise commuting reflection involutions arising from a primitive orthogonal triple of norm-$3$ roots in $A = 3L_4 \perp H$, normalized by conjugation in $\mathbb{M} \times \mathbb{M}$ so that $f_1 = \sigma$, $f_2 = (t_2, t_2)\sigma$, and $f_3 = (t_3, t_3)\sigma$, where $t_2, t_3 \in \mathbb{M}$ generate a pure $2A$-four-group $\langle t_2, t_3 \rangle \cong C_2^2$.
\begin{enumerate}
\item On the commuting double overlap $(f_1, f_2)$,
\[
C_G(f_1, f_2) = \langle f_1 \rangle \times \Delta\bigl(C_{\mathbb{M}}(t_2)\bigr) = \langle f_1 \rangle \times \Delta(2.\mathbb{B}) \cong C_2 \times 2.\mathbb{B},
\]
with center $\langle f_1, f_2 \rangle \cong C_2^2$, derived subgroup $\Delta(2.\mathbb{B})$ centered at $\langle (t_2, t_2) \rangle = \langle f_1 f_2 \rangle$, and strict double centralizer
\[
C_G\bigl(C_G(f_1, f_2)\bigr) = \langle f_1, f_2 \rangle \cong C_2^2.
\]
\item On the primitive orthogonal triple $(f_1, f_2, f_3)$,
\[
P_{\mathrm{trip}} := C_G(f_1, f_2, f_3) = \langle f_1 \rangle \times \Delta\bigl(C_{\mathbb{M}}(t_2, t_3)\bigr) = \langle f_1 \rangle \times \Delta\bigl(2^2.{}^2E_6(2)\bigr) \cong C_2 \times 2^2.{}^2E_6(2),
\]
with center $\langle f_1, f_2, f_3 \rangle \cong C_2^3$ and strict double centralizer
\[
C_G(P_{\mathrm{trip}}) = \langle f_1, f_2, f_3 \rangle \cong C_2^3.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
An element of $C_G(f_1) = \langle \sigma \rangle \times \Delta(\mathbb{M})$ has the form $(x, x)$ or $(x, x)\sigma$ with $x \in \mathbb{M}$. Since $f_2 = (t_2, t_2)\sigma = (t_2, t_2) f_1$ with $t_2^2 = 1$, such an element commutes with $f_2$ if and only if it commutes with $(t_2, t_2)$, which holds if and only if $x \in C_{\mathbb{M}}(t_2) \cong 2.\mathbb{B}$ \cite{ATLAS}. This yields $C_G(f_1, f_2) = \langle f_1 \rangle \times \Delta(2.\mathbb{B})$. Any element of $G$ centralizing $C_G(f_1, f_2)$ centralizes $f_1 = \sigma$ and therefore lies in $\langle \sigma \rangle \times \Delta(\mathbb{M})$, where it centralizes $\Delta(2.\mathbb{B})$. Because $C_{\mathbb{M}}(t_2) = 2.\mathbb{B}$ is a maximal subgroup of $\mathbb{M}$ with center $\langle t_2 \rangle$, its centralizer in $\mathbb{M}$ is strictly $\langle t_2 \rangle$, giving $C_G(C_G(f_1, f_2)) = \langle f_1, (t_2, t_2) \rangle = \langle f_1, f_2 \rangle$.

For~(2), intersecting $C_G(f_1, f_2)$ with $C_G(f_3)$ requires $x \in C_{\mathbb{M}}(t_2, t_3) \cong 2^2.{}^2E_6(2)$, giving $P_{\mathrm{trip}} = \langle f_1 \rangle \times \Delta(2^2.{}^2E_6(2))$. Any element of $G$ centralizing $P_{\mathrm{trip}}$ lies in $C_G(f_1) = \langle \sigma \rangle \times \Delta(\mathbb{M})$ and centralizes $\Delta(2^2.{}^2E_6(2))$. By Lemma~\ref{lem:12-orth-cent}(1), $C_{\mathbb{M}}(2^2.{}^2E_6(2)) = \langle t_2, t_3 \rangle$, whence $C_G(P_{\mathrm{trip}}) = \langle f_1, (t_2, t_2), (t_3, t_3) \rangle = \langle f_1, f_2, f_3 \rangle$.
\end{proof}

\subsubsection{\texorpdfstring{$3A$}{3A}-braided pair and completeness of \texorpdfstring{$(3.\mathrm{Fi}_{24}'):2$}{(3.Fi24'):2}}\label{subsubsec:13-braid-cent}

\begin{lemma}\label{lem:13-braid-cent}
Let $W = \langle f_2, f_3 \rangle \cong S_3$ be a $3A$-braided pair of reflection involutions in $G$, normalized by conjugation so that $f_2 = \sigma$ and $f_3 = (u, u^{-1})\sigma$ with $u \in \mathbb{M}$ of class $3A$. Then:
\begin{enumerate}
\item the centralizer and normalizer of $W$ in $G$ are
\begin{equation}\label{eq:13-CW}
C_G(W) = \Delta\bigl(C_{\mathbb{M}}(u)\bigr) \;\sqcup\; \bigl\{(x, x)\sigma : x \in N_{\mathbb{M}}(\langle u \rangle) \setminus C_{\mathbb{M}}(u)\bigr\} \cong (3.\mathrm{Fi}_{24}'):2,
\end{equation}
and $N_G(W) = W \times C_G(W)$, with strict double centralizer $C_G(C_G(W)) = W \cong S_3$; and
\item the group $C_G(W) \cong (3.\mathrm{Fi}_{24}'):2$ is complete: $Z(C_G(W)) = 1$ and $\operatorname{Out}(C_G(W)) = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $f_2 = \sigma$ and $f_2 f_3 = (u^{-1}, u)$, an element of $C_G(f_2) = \langle \sigma \rangle \times \Delta(\mathbb{M})$ centralizes $W$ if and only if it centralizes $(u^{-1}, u)$. For an even element $(x, x) \in \Delta(\mathbb{M})$, we have $(x, x)(u^{-1}, u)(x^{-1}, x^{-1}) = (x u^{-1} x^{-1}, x u x^{-1})$, which equals $(u^{-1}, u)$ if and only if $x \in C_{\mathbb{M}}(u) \cong 3.\mathrm{Fi}_{24}'$ \cite{ATLAS}. For an odd element $(x, x)\sigma$, we have
\[
(x, x)\sigma (u^{-1}, u) \sigma (x^{-1}, x^{-1}) = (x u x^{-1}, x u^{-1} x^{-1}),
\]
which equals $(u^{-1}, u)$ if and only if $x u x^{-1} = u^{-1}$, i.e., $x \in N_{\mathbb{M}}(\langle u \rangle) \setminus C_{\mathbb{M}}(u)$. Because $N_{\mathbb{M}}(\langle u \rangle) \cong (3.\mathrm{Fi}_{24}'):2$ \cite{ATLAS}, the map $x \mapsto (x, x)$ on $C_{\mathbb{M}}(u)$ and $x \mapsto (x, x)\sigma$ on $N_{\mathbb{M}}(\langle u \rangle) \setminus C_{\mathbb{M}}(u)$ is an isomorphism~$N_{\mathbb{M}}(\langle u \rangle) \xrightarrow{\sim} C_G(W)$, establishing~\eqref{eq:13-CW}. Since $Z(S_3) = \operatorname{Out}(S_3) = 1$, we obtain $N_G(W) = W \times C_G(W)$.

To compute $C_G(C_G(W))$, note that any element centralizing $C_G(W)$ centralizes $\Delta(C_{\mathbb{M}}(u)) = \Delta(3.\mathrm{Fi}_{24}')$. Since $C_{\mathbb{M}}(3.\mathrm{Fi}_{24}') = Z(3.\mathrm{Fi}_{24}') = \langle u \rangle$, any element of $\mathbb{M} \times \mathbb{M}$ centralizing $\Delta(3.\mathrm{Fi}_{24}')$ has the form $(a, b)$ with $a, b \in \langle u \rangle$, and any outer element has the form $(a, b)\sigma$ with $a, b \in \langle u \rangle$. Pick an inverting element $t \in N_{\mathbb{M}}(\langle u \rangle) \setminus C_{\mathbb{M}}(u)$, so $(t, t)\sigma \in C_G(W)$. Conjugating $(a, b)$ by $(t, t)\sigma$ gives $(t b t^{-1}, t a t^{-1}) = (b^{-1}, a^{-1})$, which equals $(a, b)$ if and only if $b = a^{-1}$; the identical condition holds for $(a, b)\sigma$. Hence
\[
C_G\bigl(C_G(W)\bigr) = \bigl\{(u^k, u^{-k}),\; (u^k, u^{-k})\sigma : k \in \mathbb{Z}/3\mathbb{Z}\bigr\} = W.
\]
Put $E=(3.\mathrm{Fi}_{24}'):2$ and $D=E'=3.\mathrm{Fi}_{24}'$. The outer involution $t$ inverts $Z(D)=C_3$, so $Z(E)=1$. Since $\operatorname{Out}(\mathrm{Fi}_{24}')=C_2$ \cite{ATLAS} and this outer action is realized by $t$, an automorphism of $E$ can be adjusted by an inner automorphism to act identically on $D/Z(D)$. Perfectness of $D$ then makes it the identity on $D$. Its remaining action has $t\mapsto ut$ with $u\in Z(D)$; conjugation by $v\in Z(D)$ gives $t\mapsto v^2t$. Squaring is bijective on $C_3$, so this last change is also inner. Hence $\operatorname{Out}(E)=1$, proving~(2).
\end{proof}

\subsubsection{Mixed triples and primitive extensions}\label{subsubsec:13-mixed-cent}

\begin{lemma}\label{lem:13-mixed-cent}
Let $W = \langle f_2, f_3 \rangle \cong S_3$ be as in Lemma~\ref{lem:13-braid-cent}, and take the marked mixed flag with $f_1=(t,t)\sigma$, where $t$ is a $2A$-involution inverting $u$ and $f_1$ projects to a Fischer involution in $C_G(W)/Z(C_G(W)')$. Then:
\begin{enumerate}
\item the simultaneous centralizer on the mixed triple $(f_1; f_2, f_3)$ is
\[
P_{\mathrm{mix}} := C_G(f_1) \cap C_G(W) = \langle f_1 \rangle \times \Delta(\mathrm{Fi}_{23}) \cong C_2 \times \mathrm{Fi}_{23},
\]
matching $P_{10B}^{\mathrm{full,ord}}$ in Theorem~\ref{thm:10B}; and
\item its strict centralizer in $G$ is
\begin{equation}\label{eq:13-Cmix}
C_G(P_{\mathrm{mix}}) = \langle f_1 \rangle \times W \cong C_2 \times S_3.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Inside $C_G(W) \cong (3.\mathrm{Fi}_{24}'):2$, the outer involution $f_1 = (t, t)\sigma$ projects to a Fischer $3$-transposition of $\mathrm{Fi}_{24}$, so $C_{C_G(W)}(f_1) = \langle f_1 \rangle \times \Delta(\mathrm{Fi}_{23})$ where $\mathrm{Fi}_{23} = C_{3.\mathrm{Fi}_{24}'}(t) \le C_{\mathbb{M}}(u)$, proving~(1).

For~(2), any element of $G$ centralizing $P_{\mathrm{mix}}$ centralizes $\Delta(\mathrm{Fi}_{23})$ and $f_1 = (t, t)\sigma$. By Lemma~\ref{lem:12-mixed-cent}(1), $C_{\mathbb{M}}(\mathrm{Fi}_{23}) = W_0 := \langle t, u \rangle \cong S_3$, so every element of $G$ centralizing $\Delta(\mathrm{Fi}_{23})$ has the form $(a, b)$ or $(a, b)\sigma$ with $a, b \in W_0$. Such an element commutes with $f_1 = (t, t)\sigma$ if and only if $(t b t, t a t) = (a, b)$, i.e., $b = t a t$. As $a$ ranges over the six elements $\{u^k, t u^k : k \in \mathbb{Z}/3\mathbb{Z}\}$ of $W_0$:
\begin{itemize}
\item for $a = u^k$, we have $b = u^{-k}$, yielding the six elements $(u^k, u^{-k})$ and $(u^k, u^{-k})\sigma$ of $W$;
\item for $a = t u^k$, we have $b = t u^{-k}$, yielding the six elements $(t u^k, t u^{-k}) = f_1 \cdot (u^{-k}, u^k)\sigma$ and $(t u^k, t u^{-k})\sigma = f_1 \cdot (u^{-k}, u^k)$ of $f_1 W$.
\end{itemize}
Hence $C_G(P_{\mathrm{mix}}) = \langle f_1 \rangle \times W$, establishing~\eqref{eq:13-Cmix}.
\end{proof}

Note also that every completed $S_4$-chain component has normal lattice $L_3 \subset A = 3L_4 \perp H$, whose orthogonal complement $L_3^\perp \cap A = 2L_4 \perp L_1 \perp H$ has signature $(10,1)$ and admits a primitive external ordinary root extension $L_3 \hookrightarrow L_3 \perp L_1$ (complement of signature $(9,1)$). Marked embedding uniqueness and connectedness of the regular stratum transport this ordinary extension to every component.

\subsection{Descent on the mirror neighborhood}\label{subsec:13-descent}

Let $U \subset \mathcal{X}_{\mathrm{ref}}$ be a compatible completed regular neighborhood of the root-mirror divisor $Z$ inside Looijenga's local Coxeter reflection completion of $(\mathbb{B}, Z)/\Gamma$. Because all norm-$3$ roots of $A = 3L_4 \perp H$ form a single $\Gamma$-orbit \cite{Allcock2000, Basak2007}, the normalization of the mirror divisor $Z$ is irreducible and coincides with the full $12$-ball stratum $\mathcal{X}_{12}^{\mathrm{full,ord}}$ of Theorem~\ref{thm:12ball} (retaining its physical normal involution $f_1$).

Let $\widehat{T} \to T$ be the finite \'etale $H_{f_1}$-covering over the completed $12$-ball branch $T = \mathcal{X}_{12}^{\mathrm{full,ord}}$ provided by Theorem~\ref{thm:12ball} with group $H_{f_1} = C_G(f_1) \cong C_2 \times \mathbb{M}$, and induce it to $G = (\mathbb{M} \times \mathbb{M}) \rtimes \langle \sigma \rangle$ to form the finite \'etale $G$-torsor
\[
E_{f_1} = G \times_{H_{f_1}} \widehat{T}
\]
on the \'etale branch-tube atlas $\mathscr{U}$ of $U$ (Section~\ref{subsubsec:cech-diagram}).

\subsubsection{Comparison on the \texorpdfstring{$11A$}{11A} and \texorpdfstring{$11B$}{11B} strata}\label{subsubsec:13-binding}

\begin{proposition}\label{prop:13-binding}
On the double overlaps of the branch-tube atlas $\mathscr{U}$ of $U$:
\begin{enumerate}
\item On any commuting double overlap $(f_1, f_2)$ (normal lattice $2L_1$, the full ordered $11A$ stratum $\mathcal{X}_{11A}^{\mathrm{full,ord}}$ of Theorem~\ref{thm:11A}), the two $12$-ball parent restrictions $\rho_1, \rho_2 : P_{11A}^{\mathrm{full,ord}} \xrightarrow{\sim} C_G(f_1, f_2) \cong C_2 \times 2.\mathbb{B}$ are conjugate by an inner automorphism of $C_G(f_1, f_2)$, yielding a $G$-torsor isomorphism $\phi_{f_1 f_2} : E_{f_2} \xrightarrow{\sim} E_{f_1}$ unique up to $C_G(C_G(f_1, f_2)) = \langle f_1, f_2 \rangle$.
\item On any braided double overlap $W = \langle f_2, f_3 \rangle \cong S_3$ (normal lattice $L_2$, the $11B$ stratum $\mathcal{X}_{11B}$ of Theorem~\ref{thm:11B}), the $12$-ball parent restrictions bind isomorphically to $C_G(W) \cong (3.\mathrm{Fi}_{24}'):2$ and construct a single $G$-torsor $F_W$ over the $W$-stratum and its normal disk bundle equipped with natural restriction isomorphisms $\alpha_{W, f_2} : F_W \xrightarrow{\sim} E_{f_2}$ and $\alpha_{W, f_3} : F_W \xrightarrow{\sim} E_{f_3}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), by Theorems~\ref{thm:11A} and~\ref{thm:12ball} together with Lemma~\ref{lem:13-orth-cent}(1), both restrictions $\rho_1, \rho_2 : P_{11A}^{\mathrm{full,ord}} \xrightarrow{\sim} C_G(f_1, f_2) = \langle f_1 \rangle \times \Delta(2.\mathbb{B})$ are isomorphisms sending the ordered physical normal pair $(\nu_2,\nu_3)$ to $(f_1, f_2)$. Set $\alpha = \rho_1 \circ \rho_2^{-1} \in \operatorname{Aut}(C_G(f_1, f_2))$. Its restriction to the characteristic derived subgroup $\Delta(2.\mathbb{B})$ is an automorphism of $2.\mathbb{B}$. Because the Baby Monster simple group $\mathbb{B}$ has trivial outer automorphism group $\operatorname{Out}(\mathbb{B}) = 1$ \cite{ATLAS} and $2.\mathbb{B}$ is perfect (so every homomorphism $2.\mathbb{B} \to Z(2.\mathbb{B})$ is trivial), every automorphism of $2.\mathbb{B}$ is inner: there exists $g \in \Delta(2.\mathbb{B})$ such that $\alpha|_{\Delta(2.\mathbb{B})} = \operatorname{Ad}(g)$. Since $g$ commutes with $f_1$ and $\alpha(f_1) = f_1$, we have $\alpha = \operatorname{Ad}(g)$ on all of $C_G(f_1, f_2)$. This defines a $G$-torsor isomorphism $\phi_{f_1 f_2} : E_{f_2} \xrightarrow{\sim} E_{f_1}$ on the full $11A$ source, unique up to $C_G(C_G(f_1, f_2)) = \langle f_1, f_2 \rangle$ by Lemma~\ref{lem:13-orth-cent}(1).

For~(2), the braided overlap $W=\langle f_2,f_3\rangle$ has normal lattice $L_2$ and source $Q_{11B}\cong(3.\mathrm{Fi}_{24}'):2$ by Theorem~\ref{thm:11B}. Inside the $12$-ball branch $V^{f_2}$ it is the long-trace stratum of type $L_2/L_1$ from Section~\ref{subsubsec:12-borcherds}. Restrict the parent covering using the based $Y_{442}$ dictionary. All eleven generator images centralize both $f_2,f_3$; two of them do not commute, and the central word of $3.\mathrm{Fi}_{24}'$ has order-three image. Hence the restriction is a homomorphism $\rho_{W,f_2}:Q_{11B}\to C_G(W)$ with nonabelian image, injective on the center of the derived subgroup.

Its kernel meets the quasisimple subgroup $3.\mathrm{Fi}_{24}'$ trivially: a proper normal subgroup lies in its center, and neither the center nor the whole subgroup is killed. Any remaining kernel element would centralize $3.\mathrm{Fi}_{24}'$, whereas every element outside this subgroup inverts its central $C_3$. Thus the kernel is trivial. Source and target have the same finite order, so $\rho_{W,f_2}$ is an isomorphism. By Lemma~\ref{lem:13-braid-cent}(2), $C_G(W)$ is complete ($\operatorname{Out}(C_G(W)) = 1$, $Z(C_G(W)) = 1$), so any two isomorphisms $Q_{11B} \xrightarrow{\sim} C_G(W)$ differ by a unique inner automorphism of $C_G(W)$. Choose the normal braid arrow $a=\sigma_2\sigma_3\sigma_2^{-1}$. Its arithmetic image is $R_{R_{f_2}(f_3)}$, while its completed value is $q(a)=f_2f_3f_2$, which exchanges $f_2,f_3$. The arrow fixes the common space $V^W$; its value lies in $W$ and therefore centralizes $C_G(W)$. By Lemma~\ref{lem:13-braid-cent}(1), $N_G(W) = W \times C_G(W)$ with $Z(S_3) = \operatorname{Out}(S_3) = 1$, so every normalizer arrow in the full $W$-flag source decomposes uniquely as $w \cdot p$ ($w \in W$, $p \in Q_{11B}$). The formula $(w, p) \mapsto w \rho_W(p)$ therefore constructs a single $G$-torsor $F_W$ over the $W$-stratum and its normal disk bundle equipped with natural restriction isomorphisms $\alpha_{W, f_2} : F_W \xrightarrow{\sim} E_{f_2}$ and $\alpha_{W, f_3} : F_W \xrightarrow{\sim} E_{f_3}$.
\end{proof}

\subsubsection{Triple compatibility and descent}\label{subsubsec:13-cech}

The triple sources attain the centralizers used below. On an orthogonal triple, the full ordered $10C$ source embeds faithfully through the $11A$ and $12$ parent restrictions. Its order equals that of $P_{\mathrm{trip}}$ in Lemma~\ref{lem:13-orth-cent}(2), so its actual image is $P_{\mathrm{trip}}$. On a mixed triple, the full $10B$ source embeds through the ordinary $11B$ branch, equivalently through the braided $12$ restriction with the same marked flag. Theorems~\ref{thm:10B},~\ref{thm:11B} and Proposition~\ref{prop:13-binding} identify its image with the same-order group $P_{\mathrm{mix}}$ of Lemma~\ref{lem:13-mixed-cent}. Thus the ensuing centralizer bounds apply to the actual source images in the common fiber.

\begin{proposition}\label{prop:13-EU}
There exists a system of inverse-symmetric overlap comparisons $\phi_{ij} : E_j \xrightarrow{\sim} E_i$ descending the $12$-ball parent torsors to a global finite \'etale $G$-torsor $E_U$ on the completed mirror neighborhood $U \subset \mathcal{X}_{\mathrm{ref}}$ whose restriction to each mirror branch recovers the $C_2 \times \mathbb{M}$ covering of Theorem~\ref{thm:12ball}. In particular, the monodromy homomorphism $\rho_U : \pi_1^{\mathrm{orb}}(U) \to G$ sends every completed mirror reflection $m_r$ to a reflection involution in $G$, and for the two local positive meridians at an orthogonal intersection, transported along one common access path and with the induced common fiber marking,
\[
\rho_U(m_{f_1} m_{f_2}) = f_1 f_2 \neq 1.
\]
\end{proposition}

\begin{proof}
We verify all four hypotheses of Proposition~\ref{prop:local-descent} (with external normal band $I = 1$).
\begin{enumerate}
\item \emph{Braided overlaps.} Define every braided edge comparison by $\phi_{f_2 f_3} = \alpha_{W, f_2}\alpha_{W, f_3}^{-1}$ from the single $S_3$ partial cover $F_W$ of Proposition~\ref{prop:13-binding}(2), guaranteeing $d_{jkl} = 1$ on every dependent $S_3$-triangle.
\item \emph{Diagonal overlaps.} Diagonal comparisons satisfy~\eqref{eq:diag-compare} by equivariance of the full $12$-ball parent representation.
\item \emph{Inverse symmetry, mixed calibration, and primitive orthogonal triples.}
On any commuting double overlap $(f_1, f_2)$, Proposition~\ref{prop:13-binding}(1) provides $\phi_{f_1 f_2} : E_{f_2} \xrightarrow{\sim} E_{f_1}$ unique up to $\langle f_1, f_2 \rangle$. Applying the slot-swap functor $\tau$ of Section~\ref{subsubsec:pair-calib} yields a constant norm defect $d \in \langle f_1 f_2 \rangle$; multiplying $\phi_{f_1 f_2}$ by $f_1$ if needed enforces strict inverse symmetry $\phi_{f_2 f_1} = \phi_{f_1 f_2}^{-1}$, unique up to $\langle f_1 f_2 \rangle$.

On a mixed triple $(f_1; f_2, f_3)$ with $f_1$ commuting with $W = \langle f_2, f_3 \rangle \cong S_3$, Lemma~\ref{lem:13-mixed-cent}(2) gives $C_G(P_{\mathrm{mix}}) = \langle f_1 \rangle \times W$. Transporting the $f_3$-inertia of $F_W$ across $\phi_{f_1 f_2}$ into the $f_1$-parent fiber produces an involution $f_3' \in \langle f_1 \rangle \times W$ with $f_2f_3'$ of order exactly $3$, inherited from the normal $W$-action on $F_W$, forcing $f_3'\in\{f_3,f_2f_3f_2\}$. Multiplying $\phi_{f_1 f_2}$ by $f_1 f_2$ swaps $f_3$ and $f_2 f_3 f_2$, uniquely calibrating $\phi_{f_1 f_2}$ so that $f_3' = f_3$. The mixed-defect argument of Section~\ref{subsubsec:pair-calib} then gives $d_{f_1 f_2 f_3}=1$ on every mixed triple (independently of the chosen primitive representative by marked primitive embedding uniqueness \cite[Lemma~5.4]{Looijenga2023} and the local $L_2$-returns $\sigma_{f_2}^3, \sigma_{f_3}^3$).

For any primitive orthogonal triple $(f_1, f_2, f_3)$ of type $S_2^3$, Lemma~\ref{lem:13-orth-cent}(2) places the triple cocycle $d_{f_1 f_2 f_3} = \phi_{f_1 f_2}\phi_{f_2 f_3}\phi_{f_3 f_1}$ inside $C_G(P_{\mathrm{trip}}) = \langle f_1, f_2, f_3 \rangle \cong C_2^3$. Inside $\{f_1, f_2\}^\perp \cap A$ (signature $(11,1)$), extend $f_3$ to a primitive $L_2 = \langle f_3, f_4 \rangle$ orthogonal to $f_1, f_2$. Applying the four-face identity~\eqref{eq:four-face} to $(f_1, f_2, f_3, f_4)$ together with the mixed compatibilities $d_{f_1 f_3 f_4} = d_{f_2 f_3 f_4} = 1$ gives $d_{f_1 f_2 f_3} = d_{f_1 f_2 f_4}$, placing $d_{f_1 f_2 f_3}$ in $\langle f_1, f_2, f_3 \rangle \cap \langle f_1, f_2, f_4 \rangle = \langle f_1, f_2 \rangle$. Repeating the identical quadruple argument on $f_2$ and on $f_1$ yields
\[
d_{f_1 f_2 f_3} \in \langle f_1, f_2 \rangle \cap \langle f_1, f_3 \rangle \cap \langle f_2, f_3 \rangle = \{1\}.
\]
Thus $d_{f_1 f_2 f_3} = 1$ on every primitive orthogonal triple.
\item \emph{$S_4$-chains.} As noted in Section~\ref{subsubsec:13-mixed-cent}, every completed $S_4$-chain component ($M = L_3$) admits a primitive external ordinary extension $L_3 \perp L_1$ meeting every connected component.
\end{enumerate}

By Proposition~\ref{prop:local-descent}, the $G$-torsors $E_i$ glue to a global finite \'etale $G$-torsor $E_U$ on $U$. Over a basepoint near an orthogonal pair intersection $V^{f_1} \cap V^{f_2}$, the restriction of $E_U$ to $V^{f_1} \cap V^{f_2}$ recovers the $11A$ covering with ordered physical center $(f_1, f_2) = (\sigma, (t_2, t_2)\sigma)$, so $\rho_U(m_{f_1} m_{f_2}) = (t_2, t_2) \neq 1$.
\end{proof}

\subsection{Extension to the complement}\label{subsec:13-proof}

\subsubsection{Extension across relative cells of dimension at least \texorpdfstring{$12$}{12}}\label{subsubsec:13-extension}

Write $U^\circ=U\cap((\mathbb B\setminus Z)/\Gamma)$ for the open mirror complement in the completed neighborhood.

\begin{proposition}\label{prop:13-complement-hom}
Restricting the descended $G$-torsor $E_U$ of Proposition~\ref{prop:13-EU} to the smooth mirror complement $U^\circ$ extends uniquely to a global homomorphism
\[
\rho : Q_{13} \longrightarrow G = (\mathbb{M} \times \mathbb{M}) \rtimes \langle \sigma \rangle
\]
satisfying $\rho(m_{f_1} m_{f_2}) \neq 1$ for an orthogonal pair of norm-$3$ roots $f_1, f_2 \in A$, with the two local meridians based along a common access path.
\end{proposition}

\begin{proof}
Because $U^\circ$ sits as an open substack inside the completed mirror neighborhood $U \subset \mathcal{X}_{\mathrm{ref}}$, restricting $E_U$ directly to $U^\circ$ yields a homomorphism
\[
\rho_{U^\circ} : \pi_1^{\mathrm{orb}}\bigl(U^\circ\bigr) \longrightarrow \pi_1^{\mathrm{orb}}(U) \xrightarrow{\;\rho_U\;} G.
\]
Under $\pi_1^{\mathrm{orb}}(U^\circ) \to \pi_1^{\mathrm{orb}}(U)$, every positively oriented orbifold mirror meridian $m_r$ around a generic point of $Z$ maps to the local reflection involution of the Coxeter completion $U$, so $\rho_{U^\circ}(m_r)^2 = 1$; furthermore, for this pair Proposition~\ref{prop:13-EU} gives $\rho_{U^\circ}(m_{f_1} m_{f_2}) = f_1 f_2 \neq 1$.

Now apply Theorem~\ref{thm:heegner-handle}(1) to the $13$-dimensional ball quotient $X = \mathbb{B}/\Gamma$ with mirror arrangement $Z$. The underlying real lattice of $A = 3L_4 \perp H$ is $3E_8 \perp U \perp U \cong II_{26,2}$, and Borcherds' weight-$12$ automorphic form $\Phi_{12}$ on $II_{26,2}$ restricts to a positive-weight automorphic form on $\mathbb{B}$ whose zero support is precisely $Z$ \cite{Allcock2000, GritsenkoHulekSankaran2013}. Moreover, every mirror in $Z$ is an ordinary norm-$3$ root mirror ($D = Z$), so there are no omitted non-ordinary trace strata. Pass to a normal neat finite-index subgroup $\Gamma_0 \trianglelefteq \Gamma$, and let $U_0^\circ$ be the inverse image of $U^\circ$ in $X_0\setminus Z$. Theorem~\ref{thm:heegner-handle}(1) shows that $(X_0 \setminus Z, U_0^\circ)$ admits a relative CW model with cells of dimension at least $13 - 1 = 12$. Consequently, the inclusion $U_0^\circ \hookrightarrow X_0 \setminus Z$ induces isomorphisms on $\pi_0$ and $\pi_1$ (and on $\pi_k$ for all $k \le 10$); restoring the finite residual quotient $\Gamma/\Gamma_0$ via the Borel fibration exact sequence yields an isomorphism
\[
\pi_1^{\mathrm{orb}}\bigl(U^\circ\bigr) \xrightarrow{\;\sim\;} \pi_1^{\mathrm{orb}}\bigl((\mathbb{B} \setminus Z)/\Gamma\bigr).
\]
Thus $\rho_{U^\circ}$ extends uniquely to a homomorphism $\widetilde{\rho} : \pi_1^{\mathrm{orb}}((\mathbb{B} \setminus Z)/\Gamma) \to G$ with $\widetilde{\rho}(m_{f_1} m_{f_2}) \neq 1$. Because all norm-$3$ roots of $A$ form a single $\Gamma$-orbit \cite{Allcock2000, Basak2007}, all positively oriented mirror meridians $m_r$ are conjugate in $\pi_1^{\mathrm{orb}}((\mathbb{B} \setminus Z)/\Gamma)$. Since $\widetilde{\rho}(m_{f_1})^2 = 1$, it follows that $\widetilde{\rho}(m_r)^2 = 1$ for every norm-$3$ root $r \in A$, so $\widetilde{\rho}$ factors through the quadratic meridian quotient~\eqref{eq:Q13-def} to define $\rho : Q_{13} \to G$ with $\rho(m_{f_1} m_{f_2}) \neq 1$.
\end{proof}

The representation just constructed is defined on $Q_{13}$ and retains a nontrivial product of mirror meridians. We can therefore apply the Allcock--Basak dichotomy directly.

\subsubsection{Proof of Theorem~\ref{thm:main-bimonster}}\label{subsubsec:13-final}

\begin{proof}[Proof of Theorem~\ref{thm:main-bimonster}]
By the dichotomy theorem of Allcock and Basak \cite[Theorem~1.1]{AllcockBasak2025}, the standard quadratic meridian quotient $Q_{13}$ is isomorphic either to the Bimonster $G = (\mathbb{M} \times \mathbb{M}) \rtimes \langle \sigma \rangle$ or to $C_2$.

In $C_2$, all conjugate involutions are equal, so the product of any two mirror meridians is trivial. By Proposition~\ref{prop:13-complement-hom}, however, there exists a homomorphism $\rho : Q_{13} \to G$ satisfying $\rho(m_{f_1} m_{f_2}) \neq 1$. This immediately rules out $Q_{13} \cong C_2$ and proves
\[
Q_{13} \cong (\mathbb{M} \times \mathbb{M}) \rtimes \langle \sigma \rangle.
\]

Moreover, the homomorphism $\rho$ itself is an isomorphism. Indeed, let $K = \operatorname{im}(\rho) \le G$. Use the parent reduction on $V^{f_1}$ to identify the fiber in which $f_1=\sigma$. Transport a neighboring braid pair $W=\langle f_1,b\rangle$ to this same fiber along the parent. The restriction of $F_W$ identifies its first inertia with this $\sigma$, so $K$ contains $C_G(f_1) = \langle \sigma \rangle \times \Delta(\mathbb{M})$ together with $b = (u, u^{-1})\sigma$ ($u \in 3A$). Hence $K \cap (\mathbb{M} \times \mathbb{M})$ contains $\Delta(\mathbb{M})$ as well as $f_1 b = (u^{-1}, u) \notin \Delta(\mathbb{M})$. Since $\mathbb{M}$ is non-abelian simple, Goursat's lemma implies that $\Delta(\mathbb{M})$ is a maximal subgroup of $\mathbb{M} \times \mathbb{M}$, forcing $K \cap (\mathbb{M} \times \mathbb{M}) = \mathbb{M} \times \mathbb{M}$. Adjoining $\sigma \in K$ gives $K = G$. Since $Q_{13}$ and $G$ are finite groups of the same order, the surjection $\rho : Q_{13} \twoheadrightarrow G$ is an isomorphism.
\end{proof}

\subsubsection{Corollary for the global reflection completion \texorpdfstring{$\mathcal{X}_{\mathrm{ref}}$}{Xref}}\label{subsubsec:13-cor}

\begin{corollary}\label{cor:13-xref}
The global Coxeter reflection completion $\mathcal{X}_{\mathrm{ref}}$ of Allcock's $13$-ball satisfies
\[
\pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{ref}}) \cong Q_{13} \cong (\mathbb{M} \times \mathbb{M}) \rtimes C_2.
\]
\end{corollary}

\begin{proof}
Because every local Coxeter completion cone in $\mathcal{X}_{\mathrm{ref}}$ is positively homogeneous and contracts to its vertex, the inclusion $(\mathbb{B} \setminus Z)/\Gamma \hookrightarrow \mathcal{X}_{\mathrm{ref}}$ induces a surjection $\pi_1^{\mathrm{orb}}((\mathbb{B} \setminus Z)/\Gamma) \twoheadrightarrow \pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{ref}})$ killing all mirror squares $m_r^2$, and therefore factors through a surjection $Q_{13} \twoheadrightarrow \pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{ref}})$. On the other hand, applying Corollary~\ref{cor:kernel-transport} to $U \hookrightarrow \mathcal{X}_{\mathrm{ref}}$ (since $D = Z$ has no non-ordinary trace strata outside $U$) shows that $\pi_1^{\mathrm{orb}}(U) \xrightarrow{\sim} \pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{ref}})$, so the descended torsor $E_U$ of Proposition~\ref{prop:13-EU} yields a surjection $\pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{ref}}) \twoheadrightarrow G$ factoring $\rho : Q_{13} \xrightarrow{\sim} G$. Comparing finite group orders gives the stated isomorphism.
\end{proof}

\section{Restriction and ascent in the ball tower}\label{sec:tower-method}

The alternating order in~\eqref{eq:alternating-tower} comes from a change in the geometric role of the same stratum. A long-trace divisor in a known $n$-ball becomes the braided intersection of two ordinary mirrors in the next $(n+1)$-ball. Restriction determines its monodromy while the parent covering is available; that monodromy then supplies one of the comparisons needed to construct the higher covering. The three cycles use this same mechanism.

\subsection{One dimension down}

Put $M=rL_1$, with $r=2,1,0$, and $n=12-r$. All normal sums below are primitive and marked. Throughout this section and Table~\ref{tab:tower-overlaps}, the sources retain their full ordered normal bands; in particular, $10C$ means $\mathcal X_{10C}^{\mathrm{full,ord}}$, and $\mathcal X_{\{0\}}=\mathcal X_{\mathrm{ref}}$. The parent, its distinguished long trace, and the next ambient stratum are
\[
\mathcal X_{M\perp L_1},\qquad
\mathcal X_{M\perp L_2},\qquad
\mathcal X_M,
\]
of dimensions $n$, $n-1$, and $n+1$, respectively. Choosing a root line in $L_2$ gives the normal flag $M\perp L_1\subset M\perp L_2$ and a morphism
\[
\mathcal X_{M\perp L_2}\longrightarrow\mathcal X_{M\perp L_1}
\]
along which the parent covering pulls back. Thus the downward arrows in~\eqref{eq:alternating-tower} describe restriction of coverings. The upward arrows describe their construction on a larger stratum from the parent and overlap data.

\begin{table}[ht]
\centering
\caption{Parent and overlap sources for the three ascents.}
\label{tab:tower-overlaps}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccc@{}}
\toprule
Parent & Braided overlap & Commuting overlap & Next ball \\
\midrule
$10C$ & $9B$ & $\mathcal X_{4L_1}$ & $11A$ \\
$11A$ & $10B$ & $10C$ & $12$ \\
$12$ & $11B$ & $11A$ & $13$ \\
\bottomrule
\end{tabular*}
\end{table}

Restriction produces a representation of the lower orbifold group. Its geometric generators and finite upper bound then allow us to determine that group. In the first cycle, the restricted representation detects a faithful $\mathrm{Fi}_{22}$ subgroup; the determinantal-scroll model, fixed-fiber generation, and centralizer index show that this is the whole effective group. The two physical normal involutions determine the full group $C_2\times2.\mathrm{Fi}_{22}$.

In the second cycle, the marked square~\eqref{eq:10B-flag-square} carries the known $9B$ subgroup and the surviving normal involution into the $11A$ covering. Nonabelian image excludes collapse of the simple factor of the $Y_{532}$ upper bound, and the normal involution detects its remaining central kernel. In the third cycle, the $12$-ball restriction~\eqref{eq:11B-rho} is nonabelian and preserves the order-three central word of $3.\mathrm{Fi}_{24}'$. These facts force the $Y_{442}$ upper bound to be faithful. In both cases, the established parent covering supplies the representation that identifies the lower group.

Keeping the full marked source is essential to this use of restriction. The common arithmetic flag fixes the normal phases and retains arithmetic returns as well as local meridians. The physical normal band on $\mathcal X_{M\perp L_2}$ is $C_2^r$, the same band that remains on $\mathcal X_M$. The central order-three element at $11B$ has a different role: it lies in the center of the derived group and is inverted by the outer involution. The lower covering must retain both kinds of central information when they occur.

\subsection{Two dimensions up}

An ordinary branch of $\mathcal X_M$ has normalization $\mathcal X_{M\perp L_1}$. Its covering is therefore already known. Identifying its group with the centralizer $C_G(i)$ of the corresponding reflection in the target group $G$ gives a $G$-torsor on each ordinary branch tube. For a pair of branches, the two possible normal lattices are
\[
M\perp2L_1\quad\text{and}\quad M\perp L_2,
\]
according as the reflections commute or braid. The restriction just established gives the full source for the braided comparison. Matching the two based tangential restrictions and their normal $S_3$ actions gives one common covering with compatible restrictions to the three reflection branches.

The commuting comparison explains how successive cycles build on one another. In the first ascent, the source is the $4L_1$ nine-ball. Section~\ref{sec:11A} compares the two parent representations on that entire source, successively on the projective six-dimensional unitary space, the twenty-dimensional radical quotient, and the physical center. This establishes the required equality without determining the whole fundamental group of the source. In the next two ascents, the commuting sources are the already established $10C$ and $11A$ strata. Their marked group identifications now supply the corresponding comparisons. Thus the first ascent provides information that is reused at both later stages.

The comparisons include all arithmetic returns and must agree on triple intersections. Their defect is the cocycle $d_{ijk}=\phi_{ij}\phi_{jk}\phi_{ki}$. Centralizer bounds for the actual source images, together with the marked normal inertia, control this defect on the orthogonal and mixed triples. The common braided covering and the four-face identity give the remaining compatibilities. Proposition~\ref{prop:local-descent} then glues the parent coverings over the ordinary mirror neighborhood.

Global extension completes the ascent. Borcherds quasi-pullbacks supply the trace \mbox{arrangements} to which Theorem~\ref{thm:heegner-handle} applies. The resulting fundamental-group isomorphism extends the comple\-ment representation, while surjectivity on $\pi_2$ preserves the boundary image in the physical normal band and hence the central extension. Corollary~\ref{cor:kernel-transport} transports the local completion kernels. The covering is consequently defined on the whole completed stratum, with the same marked restrictions. The finite upper bounds identify the $11A$ and $12$ groups; at dimension $13$, the surviving product~of two meridians excludes the $C_2$ alternative in the Allcock--Basak dichotomy.

Each cycle therefore gains one ambient dimension by first determining the lower stratum that controls its braided intersections. The cubic-threefold space and its marked restrictions supply the geometric input; restriction, comparison, and extension then construct the higher coverings. For other reflection arrangements, the method suggests looking for normal flags whose lower strata occur in these two roles, and for commuting comparisons that can be carried forward from earlier stages.

\section{Further mirror strata and their monodromy}\label{sec:outlook}

Restriction to the braided intersections and the corresponding presentation bounds determine the groups of $9B$, $10B$ and $11B$. On a commuting intersection, descent uses the equality of the two parent actions. Their common kernel is the next object to determine.

\subsection{Two commuting intersections}\label{subsubsec:outlook-strata}

On $9E$ a fourth perpendicular root selects a node in the cubic-threefold model. Projection from the node gives a canonical curve of genus four on a quadric. On a smooth quadric the rulings give two trigonal pencils. Section~\ref{subsec:11A-prym} uses the resulting marked family to compare the parent actions on a six-dimensional unitary space. Section~\ref{subsec:11A-cocycle} lifts the comparison through a twenty-dimensional radical quotient and then through the four normal involutions. By Proposition~\ref{prop:11A-full-eq} the two maps on the ordered source coincide,
\[
 \rho_A=\rho_{gA}:\Pi\longrightarrow F,\qquad
 1\longrightarrow T_4\longrightarrow O_2(F)\longrightarrow V_{20}\longrightarrow1 .
\]
Here $F/T_4$ is an extension of $\operatorname{PSU}_6(2)$ by $V_{20}$, and the normal subgroup $T_4$ of the source maps isomorphically to $Z(F)$.

One dimension lower, two commuting $9B$ branches in $10B$ meet in $8E$. After division by their common normal involution, Proposition~\ref{prop:10B-kernel-eq} gives two surjections $\rho_a,\rho_t:P\to 2^2.U_6(2)$ with the same kernel. Both identify $T_2=\langle\bar i,\bar j\rangle$ with the center of the target.

In each example passage to the effective groups preserves the kernel. Indeed, a word mapping into the center has a unique translate by the marked normal subgroup that maps to the identity.

\begin{problem}\label{prob:commuting-kernels}
Determine the kernels of the induced maps
\[
      \Pi/T_4\longrightarrow F/T_4,\qquad
      P/T_2\longrightarrow U_6(2).
\]
In particular, is $\rho_a:P\to 2^2.U_6(2)$ an isomorphism?
\end{problem}

For $8E$, Lemma~\ref{lem:flag-fiber} gives generators from a single fiber and Proposition~\ref{prop:10B-u62-rigidity} gives rigidity of their images. Which relations among these generators arise from moving the fiber and filling the omitted divisors?

\subsection{Normal lattices beyond the diagram}\label{subsec:outlook-top}\label{subsubsec:outlook-higher}

The bound $2r/3$ in Section~\ref{subsec:normal-types} first reaches $4$ at $r=6$. For the underlying lattice $6A_2$, choose a shortest representative of a nonzero discriminant class in each summand. Their sum $v$ has square $4$. Adjoining $v$ gives an even overlattice of index three, stable under $\omega$ since $\omega$ acts trivially on each discriminant group. Both new cosets have minimum square $4$. Thus the root system stays fixed while the determinant drops from $3^6$ to $3^4$.

In smaller dimensions the rank of the complement can also exclude a partition. For instance, the rank-twelve lattice $2L_4\perp4L_1$ would leave a rank-two complement. Its discriminant group is $(\mathbb Z/3)^4$, and every class has a representative of square at most $8/3$. Thus a saturation preserving all roots is trivial. Unimodularity identifies the discriminant group with that of the complement, equivariantly for $\omega$. It is killed by $1-\omega$, whereas a rank-two Eisenstein lattice has a discriminant module generated by at most two elements. This excludes the indicated type for a one-ball.

Extending Figure~\ref{fig:mirror-tower} thus involves two classifications, first of the $\omega$-stable isotropic subgroups that add no roots, then of primitive embeddings of the corresponding overlattices into $A$. For restriction one also needs the orbits of flags, since each map remembers a marking on the smaller normal lattice.

\subsection{Geometric origins of the local systems}\label{subsec:outlook-geom}\label{subsubsec:outlook-moduli}

The cohomology $H^2(F(X),R_\chi)$ of the Fano surface of lines on a cubic threefold gives the $10C$ system with projective monodromy $ {}^2E_6(2)$ after reduction modulo $2$. The scrolls of $9B$ lead in turn to the K3 sections of $8E$. For a geometric construction in dimension $12$, the two types of mirror intersection prescribe two simultaneous tests.

\begin{problem}\label{prob:griess-local-system}
Construct a geometric family on the $12$-ball giving the Monster local system of Theorem~\ref{thm:12ball}. Identify its restrictions to the $11A$ and $11B$ strata, with their marked central words, with the systems obtained from Theorems~\ref{thm:11A} and~\ref{thm:11B}.
\end{problem}

A geometric family of Griess algebras on the $12$-ball would suggest a model along a mirror of the $13$-ball. The diagonal Monster acts on two copies of the algebra, and the normal involution exchanges them. This is the centralizer with which we began.

\clearpage
\appendix

\section{Finite calculations for the marked coverings}\label{app:comp}

\newcommand{\chbqfile}[2]{\href{https://github.com/SyrinxQwQ/CHBQ/blob/papers-2026-12/Eisenstein/#1}{#2}}
\newcommand{\chbqentry}[1]{\chbqfile{#1/verify.py}{\texttt{#1}}}

\subsection{Verification of a marked calculation}\label{subsec:app-counts}

A restriction fixes a marking on the source and a choice of generators in the target. The finite calculations use both. For example, a braid in the determinantal pencil acts on the ordered meridians of a fixed fiber. The words for that action enter the coset enumeration in precisely this order. A change of access path acts on the words as well as on their matrix values. The comparisons below specify where these choices enter each calculation.

Lattice and matrix operations take place over $\mathbb Z$, $\mathbb Q$, $\mathbb Z[\omega]$ or the finite fields indicated in the text. For paths, rational subdivisions and outward-rounded Krawczyk bounds or integer Rouch\'e tests certify continuation between successive fibers. Each coset table is checked on its edges, relation cells and subgroup words. We use Seysen's integral models \cite{SeysenMMGroup} for calculations in the Monster and the Bimonster.

\begin{table}[!htb]
\centering
\caption{Finite calculations in proof order. Each entry in the second column links to the corresponding verification procedure in CHBQ.}\label{tab:comp-audit}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}l l Y L{.36\linewidth}@{}}
\toprule
Source & Entry & Mathematical comparison & Stages \\
\midrule
\S\ref{sec:10C} & \chbqentry{10C} & Central values on the marked cubic-threefold cover & \texttt{roots, linkings, cocycles, geometry, presentation, finite, tensor}\\
\S\ref{sec:9B} & \chbqentry{9B} & Fiber braids and the Fischer centralizer & \texttt{nooses, chart, presentation, paths, radial, walls}\\
\S\ref{sec:11A} & \chbqentry{11A} & Unitary comparison, radical and central character & \texttt{parents, unitary, descent, mixed}\\
\S\ref{sec:10B} & \chbqentry{10B} & Marked flags and the $Y_{532}$ subgroup chain & \texttt{lattice, interfaces}\\
\S\ref{sec:12ball} & \chbqentry{12} & Two embeddings in the Monster & \texttt{parents, overlap, returns}\\
\S\ref{sec:11B} & \chbqentry{11B} & Arm exchange and the $Y_{442}$ image & \texttt{transport, finite}\\
\S\ref{sec:13ball} & \chbqentry{13} & Marked centralizers and triple intersections & \texttt{geometry, model, gluing}\\
App.~\ref{app:orth8} & \chbqentry{10B} & The $8E$ pencil and its unitary action & \texttt{section, lift, fan, paths}\\
\bottomrule
\end{tabularx}
\end{table}

The links refer to the \texttt{papers-2026-12} version of CHBQ. In each directory under \texttt{Eisenstein}, the theorem index identifies the source programs in \texttt{src} and the stored inputs in \texttt{data}. The \href{https://github.com/SyrinxQwQ/CHBQ/blob/papers-2026-12/VERIFY.md}{verification guide} gives the dependencies. From the repository root, \texttt{python run.py Bimonster} checks the computations of this paper with the supplied path and group data. Adding \texttt{-{}-full} reconstructs the longer calculations. Each entry can also be run separately. For instance,
\begin{center}
\texttt{python run.py 9B -{}-only paths -{}-branch 17}
\end{center}
reconstructs the transport of branch $17$ in the determinantal pencil. The branch indices start at zero. The output for a stage includes a record of the completed steps and their logs.

\subsection{The central extension on \texorpdfstring{$10C$}{10C}}\label{subsec:app-10C}

\paragraph{From the geometric marking to a central value.}
For Lemma~\ref{lem:central-pres} the source of the calculation is the L\"onne groupoid on $177{,}144$ markings. We compare the transport of the same words in the parameter space and in the ball. The linking calculation uses the rational perturbation
\[
p_F+319^{-20}v+319^{-80}w,\qquad
v_j=319^j,\quad w_j=319^j\bigl((j+1)+\omega(j^2+17)\bigr).
\]
For each face of the fan, an enclosing negative ball bounds the integral root search. The \chbqfile{10C/src/roots/fermat_mirrors.py}{twenty root enumerations} give the candidate mirrors with their incidences. Exact oriented ray crossings give the integer winding numbers. The tests check nonvanishing at vertices, exclusion of zeros on edges, and a positive perturbation margin. A change of access contributes the linking number of the difference loop.

The \chbqfile{10C/src/chart/seed12_matching/check_generation_without_special.py}{index-one calculation} uses the ordinary generators before the special meridian relations are imposed. The local comparison then includes the special roots involving two normals. For the sign complement we use $54$ transport triangles, the action on the ordered arms and the extension calculation of Proposition~\ref{prop:P0-Q0-iso}. These fix the normal coordinates of the central values.

\paragraph{Comparison on every marking.}
The straight-line programs have $6{,}981{,}258$ nodes and $769{,}848$ events. The calculation follows the initial and terminal marking of each arrow, its inverse and its geometric central value. The $248$ relation types and $16$ local tests at each marking give
\[
 177{,}144\,(248+16)=46{,}766{,}016
\]
comparisons with the finite model. In the four central classes the multiplicities are
\[
 (44{,}314{,}848,\ 817{,}056,\ 817{,}056,\ 817{,}056).
\]
The \chbqfile{10C/src/chart/seed12_matching/run_full_tensor_central.py}{tensor calculation} compares the values cell by cell. The number of discrepancies is zero.

\paragraph{The Fano surface representation.}
The seven-node commutant has dimension $14$ over $\mathbb F_4$. The two sandwich equations leave $512$ nilpotent candidates. The square-zero condition leaves $28$, and the rank and braid equations leave $21$. The unitary commutant of the fixed nine nodes has $27$ elements and orbits of sizes $9,3,9$ on these candidates. The twelve Prym phases select the unique orbit extending to all fourteen roots. The \chbqfile{10C/src/finite/extend_full_matrix_fourteen.py}{extension test} takes place in the full matrix algebra. The comparison also uses the intertwiner for the $1{,}702$-dimensional model of the central cover.

\subsection{The determinantal pencil on \texorpdfstring{$9B$}{9B}}\label{subsec:app-9B}

\paragraph{The marked chart.}
The \chbqfile{9B/src/lattice/nine_ball_seed_recovery.py}{based nooses} of Proposition~\ref{prop:9B-embed-perfect} fix the identification with the $10C$ generators. For the unrestricted coefficient map of Proposition~\ref{prop:9B-chart-cover}, minors of orders $34,16,25$ for the differential, the left--right tangent action and the coordinate orbit have residues $50,60,26$ modulo $101$. The degree-six Jacobian ideal has rank $210$, giving smoothness at the chosen point. The six affine Hessian determinants agree.

\paragraph{From paths to the centralizer index.}
The degree-$30$ residual discriminant has $495$ terms. The projection factors have degrees and multiplicities $(24,1),(279,2),(84,3)$. At $v=-1/2+i/64$, reduction modulo $101$ with $i\mapsto10$ gives resultant $91$ and nonzero leading coefficient. With the fiber order fixed there, the \chbqfile{9B/src/presentation/determinantal_braid_transport_strict.cpp}{path computation} certifies the braids for branches $0$ through $382$ of the $387$ projection values by outward-rounded Krawczyk tubes. These $383$ relations suffice for the upper bound since the presentation in Proposition~\ref{prop:9B-global-gen} maps onto $Q_9$. A positive Artin generator acts by $(a,b)\mapsto(aba^{-1},a)$.

The ten seventh-node paths have $2{,}580$ segments and give twenty additional relations. Together with ten involution squares and the scalar cube, these give $383+20+10+1=414$ relations. Marked Tietze reduction leaves $231$. A sequence of $160$ steps verifies the commutators for the $41$ centralizer words. The \chbqfile{9B/src/global/relation383_independent_check.py}{two independent coset enumerations} both give index $3{,}510$. The checks on $77{,}220$ edges and $810{,}810$ relation cells give the finite bound used in Proposition~\ref{prop:9B-global-gen}.

\subsection{The two parent actions over \texorpdfstring{$11A$}{11A}}\label{subsec:app-boundary}

\paragraph{Two Deligne--Mostow overlattices.}
Let $N=(4L_1)^\perp\cap A$. In the four-dimensional discriminant space over $\mathbb F_3$ with diagonal form $(1,1,2,2)$, the two parent markings give isotropic lines $\ell_a$ and $\ell_b$ whose chosen generators pair to $1$. Choose a third isotropic line $\ell_c$ perpendicular to both. The planes $\ell_a+\ell_c$ and $\ell_b+\ell_c$ give two extensions of $N$. The \chbqfile{11A/src/lattice/native_dm_two_step.py}{integral lifts} carry the standard plane to each of these planes. For each extension the resulting basis has the Deligne--Mostow Gram matrix, and the \chbqfile{11A/src/lattice/native_dm_two_step_audit.py}{inclusion check} gives Smith factors $1^{18},3,3$ on the underlying integral lattices. This realizes the two index-nine inclusions used to compare the markings of $9E$.

\paragraph{The common frame.}
For Lemmas~\ref{lem:11A-comparison-generation} and~\ref{lem:common-grid-access}, the label $110$ records three binary choices of exclusive neighbors in the grid. Among the eight compatible frames, only $(1,1,0)$ sends the origin glue class to the designated fourth axis. The \chbqfile{11A/src/lattice/native_full_frame_selector.py}{integral frame calculation} gives the relative vector $(0,2,0,0,1,0,2,2,1,0)$.

For the ambient polydisc write a root as $(a\delta+\sum b_iL_i)/\theta$. The orthogonal frame has diagonal norms $-3,3,\ldots,3$. Its pairings with the lattice lie in $\theta\mathcal E$, so the coefficients are Eisenstein integers and $\sum |b_i|^2=3+|a|^2$. At $a=0$ the ternary glue code has weight enumerator $1+156t^6+494t^9+78t^{12}$. Thus a root at height zero is a unit multiple of a single $L_i$. If $|a|^2=1$ then $\sum |b_i|\le4$, giving $|\sum\bar b_i z_i|<4(3/16)<1$. Otherwise $|a|^2\ge3$ and
\[
 \left|\sum\bar b_i z_i\right|^2
 \le 13(3/16)^2(3+|a|^2)\le (117/128)|a|^2 .
\]
This excludes every additional mirror. The nine nonzero coordinates of $a_4$ are $1/(4+\sqrt3)<3/16$, so the common point belongs to the \chbqfile{11A/src/geometry/segre_canonical_polydisc.py}{certified polydisc}.

\paragraph{The paired image and its central character.}
Start with $59{,}040$ markings and $34$ positive arrows at each marking. For the paired image modulo $T_4$, the \chbqfile{11A/src/geometry/complete_generation_replay.py}{generation calculation} uses $2{,}113$ global relations, the local orders, $612$ special edges and $3{,}504$ fold rows. Of the $65{,}315$ cosets defined, $6{,}275$ are identified, leaving one coset per marking. On the $18$-parameter slice of Section~\ref{subsubsec:11A-segre}, the Fox matrix has rank $14$ and its kernel is the four-dimensional coboundary space.

For Proposition~\ref{prop:11A-full-eq} assign one scalar variable to each positive arrow. Set the $59{,}039$ tree entries and the twelve seed entries to zero. A closed relation with one remaining odd term sets an entry to zero, and two remaining odd terms identify two entries. The \chbqfile{11A/src/geometry/kondo_abelian_verify.cpp}{central character calculation} gives $1{,}847{,}976$ deductions from global cells and $100{,}333$ from moving three-cycles. Thus
\[
 59{,}039+12+1{,}847{,}976+100{,}333=2{,}007{,}360=34\cdot59{,}040 .
\]
These deductions exhaust the variables using just the indicated relations.

\paragraph{The mixed source.}
The \chbqfile{11A/src/verification/mixed_tangent_generation.py}{tangent calculation} in Lemma~\ref{lem:11A-centralizers} matches the nine labels with their eighteen access triangles and restricts the parent matrices to $\operatorname{im}(d_2-I)$. The resulting matrices are unitary involutions differing from the identity by rank one. Relabel arm $2$ as arm $3$ in the \chbqfile{10C/data/finite/nine_ball_subgroup_certificate.json}{standard-pair words}. Their projective images satisfy the complete presentation \cite{ATLASU62}
\[
 \begin{gathered}
 A^2=B^7=(AB)^{11}=[A,B]^2=[A,B^2]^3=1,\\
 [A,B^3]^3=(AB^3)^{11}=(ABAB^2AB^3AB^{-3})^7=1.
\end{gathered}
\]
The first generator is nonidentity. In dimensions $6$ and $27$ the eight linear relator values are $(1,1,\omega^2,1,1,1,1,\omega)$ times the identity. Simplicity gives a faithful projective $U_6(2)$ subgroup. On the six-dimensional space it is the entire projective image. The closed words fixing the fifth normal, together with the Hermitian and cubic forms on the parent space, give the \chbqfile{11A/src/group/cech_commutant27.py}{commutant calculation} and its six form-preserving units.

The \chbqfile{11A/src/verification/four_normal_radical_witness.py}{radical calculation} uses the word $b_1s$ in entries $1$ and $10$ of the ordered list of fourteen parent matrices, numbered from zero. Both entries are canonical based meridians. The word acts trivially on $\operatorname{im}(J-I)$, whereas its differences from $I$ and $J$ both have rank $10$. The same calculation checks the thirty-five-letter witness.

\subsection{Restriction to \texorpdfstring{$10B$}{10B}}\label{subsec:app-10B}

The two marked embeddings of the $9B$ source enter Proposition~\ref{prop:10B-upper} through the same ordered generators. The \chbqfile{10B/src/lattice/fi23_ambient_embedding.py}{lattice calculation} fixes their normal phases, the exchange of the two lines and the transport along the common flag. On the group side, the six Todd--Coxeter tables for the chain from $Y_{332}$ to $Y_{532}$ give total index
\[
              31{,}671=[\mathrm{Fi}_{23}:2.\mathrm{Fi}_{22}].
\]
The \chbqfile{10B/src/finite/replay_local_interfaces.py}{subgroup calculations} use the same words for the ribbon centralizers and the marked normalizers. The orthogonal eight-ball in this stratum is treated in Appendix~\ref{subsec:app-eight}.

\subsection{Two parent embeddings in the Monster}\label{subsec:app-12}

For Theorem~\ref{thm:12ball} the \chbqfile{12/src/upper/verify_embeddings.py}{two embeddings} fix the normal phases and the basepoint of the $11A$ parents. Twenty common-foot triangles identify the ten nooses of their braided intersection with elements of the Monster model. The \chbqfile{12/src/finite/verify_overlap.py}{overlap calculation} tests the commutators with the marked normal pair, exhibits noncommuting elements of the common image and detects its central involution. These are the data for the comparison on $10B$.

For the arithmetic returns in Proposition~\ref{prop:12-descent-UD}, the \chbqfile{12/src/upper/verify_l4_returns.py}{local enumeration} has $72$ vectors on twelve root lines. The $648$ ordered flags lie in nine spans of $72$ flags each. The calculation evaluates the return words in the ambient $L_4$ with the physical normal fixed. These checks distinguish the action on the ordered normals from its action on the underlying set of lines.

\subsection{The central word on \texorpdfstring{$11B$}{11B}}\label{subsec:app-11B}

The \chbqfile{11B/src/lattice/two_parent_relation_transfer.py}{transport calculation} in Proposition~\ref{prop:11B-upper} follows the generators of $10B$ under both embeddings and compares their relations after the arm exchange. In the \chbqfile{11B/src/group/verify_finite_model.py}{permutation model} the eleven generators act on $920{,}808$ letters. The verification evaluates the Coxeter and spider relations on every letter. The central word of the derived group acts by $306{,}936$ disjoint three-cycles and each of the eleven generators inverts it.

For the restriction from the $12$-ball one must evaluate this word in the parent representation. The same marked pair occurs in the last ascent, so the \chbqfile{13/src/geometry/verify_l2_normalizer.py}{normalizer calculation} and the \chbqfile{13/src/finite/verify_finite_certificate.py}{finite comparison} are kept with the $13$-ball computation. They identify the thirteen inherited root columns and both basepoints. The $G_5$ normalizer has order $72$ and $P^{10}=\omega I$ in the notation of Section~\ref{subsubsec:11B-G5}. Twenty-two access triangles identify the eleven nooses. In the integral model two of their values do not commute and the central word of length $272$ has exact order three. This is the central value used in Theorem~\ref{thm:11B}.

\subsection{The last ascent}\label{subsec:app-13}

The finite calculation for Section~\ref{sec:13ball} takes the $12$-ball overlap data and the marked $Y_{442}$ generators as inputs. For the commuting, braided and mixed sources it compares the centralizers in $(\mathbb M\times\mathbb M)\rtimes C_2$. The \chbqfile{13/src/geometry/verify_access.py}{access calculations} put the local generators in one fiber, as required by Proposition~\ref{prop:13-binding}. The \chbqfile{13/src/finite/audit_completed_label_coherence.py}{completed labels} then determine the comparisons on triple intersections in Proposition~\ref{prop:13-EU}. The \chbqfile{13/src/finite/verify_s4_anchor.py}{orthogonal pair in the $S_4$ model} fixes the two values used to detect the nontrivial product in Proposition~\ref{prop:13-complement-hom}.

\subsection{The orthogonal eight-ball \texorpdfstring{$8E$}{8E}}\label{subsec:app-eight}

\paragraph{The nodal pencil.}
The \chbqfile{10B/src/verification/nodal_moduli_rank.py}{rank calculation} for Appendix~\ref{app:orth8} uses four traceless matrices. The parameter differential has rank $24$ and an eight-dimensional conjugation kernel. The coordinate orbit has dimension $21$ and its sum with the parameter tangent space has dimension $29$. The moduli rank is therefore $29-21=8$. The \chbqfile{10B/src/eight_direct_transport.py}{pencil calculation} gives $249$ certified braids on the degree-$24$ K3 dual. With a normalized $E_6$ frame, the \chbqfile{10B/src/eight_presentation/homomorphism_rigidity.py}{search} among the $693$ unitary transpositions leaves one semilinear orbit of generating assignments, as used in Proposition~\ref{prop:10B-u62-rigidity}.

\paragraph{The normal axes.}
The \chbqfile{10B/src/lattice/three_normal_E7_symmetry.py}{two integral transports} of the fourteen-face $E_7$ fan give the primitive extensions of all twenty-one ordinary roots. The candidate lists from $10C$ contain $800$ ordinary and $95$ long roots. The \chbqfile{10B/src/verification/eight_ball_fan_scope_check.py}{projection test} takes each vertex to $B_2^\perp\cap d_3^\perp$ and checks
\[
31h(c,c)h(v,v)-20|h(c,v)|^2>0
\]
for that vertex in its assigned covering ball. Thus the original lists contain every mirror that can meet the projected fan. The exact cone tests give $621$ ordinary and $79$ long-root real-axis tests with no unintended intersection, seven positive detour sectors and denominator winding $-1$. The \chbqfile{10B/src/verification/eight_ball_fan_local_check.py}{local calculation} checks the seven roots, the negative eigenpoint and the five ordered normal vectors in $A$. It identifies the three local factors and the isolated physical axis used in Proposition~\ref{prop:10B-kernel-eq}.

\section{Nodal scrolls and the orthogonal eight-ball}\label{app:orth8}\label{subsec:10B-rigidity}

Two distinct completed ordinary branches of the $10B$-ball with a primitive orthogonal pair of normals meet in the stratum $8E$ of Figure~\ref{fig:mirror-tower}. Its normal lattice is $M_{\mathrm{orth}}=L_2\perp3L_1$ and its complement $N_{\mathrm{orth}}=M_{\mathrm{orth}}^\perp\cap A$ has signature $(8,1)$. Both branches carry the $9B$ covering of Section~\ref{sec:9B}. We compare their restrictions in two steps. A pencil of K3 sections of the nodal scroll model gives rigidity of the simple quotient in Proposition~\ref{prop:10B-u62-rigidity}. The ordered normal axes then determine the lift in Proposition~\ref{prop:10B-kernel-eq}. The pencil and the normal transports are computed in Appendix~\ref{subsec:app-eight}.

Write $\mathcal X_{\mathrm{orth}}^{\mathrm{full,ord}}$ for the completed stratum retaining the ordered physical normals $\nu_1,i,j$, and $\mathcal X_{\mathrm{orth}}$ for its effective rigidification. Throughout this appendix, $U_6(2)$ denotes the simple group $\operatorname{PSU}_6(2)$, following the ATLAS convention.

\subsection{The nodal Grassmannian chart}\label{subsubsec:10B-gr4}

In the $9B$ determinantal scroll chart $F=\det M-\ell^3$ of Section~\ref{subsec:9B-scroll} (Proposition~\ref{prop:9B-chart-cover}), an orthogonal ordinary mirror imposes one designated ordinary node $p_0$ on $F=0$, away from the six nodes $p_1,\ldots,p_6$ of the auxiliary cubic $Q=\det M$ and from $\{\ell=0\}$. Here $\ell(p_i)\ne0$, so $F(p_i)=-\ell(p_i)^3\ne0$: the six nodes of $Q$ are not nodes of $F$.

Normalize $\ell(p_0) = 1$ and $\det M(p_0) = 1$, and use the $\mathrm{SL}_3 \times \mathrm{SL}_3$ left--right action on $M$ to set $M(p_0) = I_3$. Choose homogeneous coordinates $(x_0, y_1, y_2, y_3, y_4)$ on $\mathbb{P}^4$ with $p_0 = [1:0:0:0:0]$ and $\ell(x) = x_0$. Then $M(x) = x_0 I_3 + N(y)$ for a $3 \times 3$ matrix $N(y)$ of linear forms in $y = (y_1, y_2, y_3, y_4)$, and expanding the determinant yields
\[
F(x_0, y) = \det\bigl(x_0 I_3 + N(y)\bigr) - x_0^3 = x_0^2 \operatorname{tr} N(y) + x_0\,\sigma_2(N(y)) + \det N(y),
\]
where $\sigma_2(N) = -\frac{1}{2}\operatorname{tr}(N^2)$ on traceless matrices. The point $p_0 = [1:0:0:0:0]$ is singular on $\{F = 0\}$ if and only if $\operatorname{tr} N(y) \equiv 0$, i.e., $N(y) \in \mathfrak{sl}_3$ for all $y \in \mathbb{C}^4$. For a generic $1$-nodal cubic in this chart, $y\mapsto N(y)$ is injective and defines a $4$-dimensional subspace $W_4 \subset \mathfrak{sl}_3$, uniquely determined up to the residual stabilizer of $M(p_0) = I_3$, namely the adjoint action of $\operatorname{PGL}_3$ on $\mathfrak{sl}_3$. Counting dimensions gives
\[
\dim\bigl(\operatorname{Gr}(4, \mathfrak{sl}_3) / \operatorname{PGL}_3\bigr) = 4(8 - 4) - 8 = 8,
\]
matching the complex dimension of $\mathbb{B}(N_{\mathrm{orth}})$.

Write $Q_2=\sigma_2(N)$ and $C_3=\det N$. Let $U\subset\operatorname{Gr}(4,\mathfrak{sl}_3)$ be the smooth Zariski open locus where the complete-intersection curve $C_{W_4}=\{Q_2=C_3=0\}\subset\mathbb{P}(W_4)$ is smooth and $Q_2|_{W_4}$ is nondegenerate, so that $F=x_0Q_2+C_3$ has just the designated ordinary node. We allow degenerations of the auxiliary $\det M$: whenever $F$ retains this node alone, the matrix family and its ordered left--right marking extend across a transverse disk, whose boundary is therefore killed in the completion.

On the oriented normalization fixed by $B$, the parameter tangent space from the four traceless matrices has dimension $24$ and the coordinate orbit has dimension $21$. Their sum has dimension $29$~(Appendix~\ref{app:comp}), so the image of the nodal locus has dimension $29-21=8$. Varying $\ell(p_0)$ smooths the node to first order. In particular the nodal divisor is not contracted. The birational correspondence of Proposition~\ref{prop:9B-chart-cover} identifies the discrete valuation rings at its generic points, and hence the residue fields. This recovers the coarse parameters $(Q,\ell^3)$ and the oriented determinant representation, with transposition exchanging the two orientations.

The normalization at the designated node retains the two old normal vectors and marks the new root line $\mathcal E r$. Indeed, the half-loop $ba_r^2b$ at an $L_2$ enhancement of this line reverses $r$ and fixes the old frame. The remaining relative sign of the old axes is removed by the same half-loop argument as in Section~\ref{subsubsec:9B-global-gen}. A transverse circuit at the node gives its triflection on periods and its physical involution in the Coxeter completion. Rigidifying along the three axes gives the effective stratum.

In the recovered parameters the normalization $\ell(p_0)=1$, $M(p_0)=I$ leaves simultaneous $\operatorname{PGL}_3$-conjugation and changes of the four $y$-coordinates. The free $\operatorname{GL}_4$-quotient gives the Grassmannian, with the six old nodes unordered. Recovery respects these coordinate changes and their stabilizers. The resulting parameter quotient thus surjects on the fundamental group of the effective completion.

The cubic phase is tracked by the connected gauge group
$\mathcal G=(\operatorname{SL}_3\times\operatorname{SL}_3\times\operatorname{GL}_5)/\mu_3^{\mathrm{diag}}$,
where $\mu_3^{\mathrm{diag}}=\{(\lambda I_3,\lambda I_3,I_5):\lambda^3=1\}$, acting before normalization by
$M(x)\mapsto A M(g^{-1}x)B^{-1}$ and
$\ell(x)\mapsto\ell(g^{-1}x)$.
The element $(A,B,g)=(\omega I_3,I_3,\omega I_5)$ carries
$(M,\omega\ell)$ to $(M,\ell)$. The quotient stack retains this
return and its finite stabilizers; a path in the connected gauge
group closes the return to a parameter loop. This gives surjectivity from parameter loops to the quotient group, allowing relations from gauge orbits.

Consider the incidence flag variety
\[
\mathcal{F} = \bigl\{(W_4, W_5) \in \operatorname{Gr}(4, \mathfrak{sl}_3) \times \operatorname{Gr}(5, \mathfrak{sl}_3) : W_4 \subset W_5\bigr\}
\]
with its two projections $p_1 : \mathcal{F} \to \operatorname{Gr}(4, \mathfrak{sl}_3)$ and $p_2 : \mathcal{F} \to \operatorname{Gr}(5, \mathfrak{sl}_3)$.

\begin{lemma}[Flag Fiber Lemma]\label{lem:flag-fiber}
Let $U \subset \operatorname{Gr}(4, \mathfrak{sl}_3)$ be a $\operatorname{PGL}_3$-invariant Zariski open subset, and let $W_5 \in \operatorname{Gr}(5, \mathfrak{sl}_3)$ be a generic $5$-plane. Set $F_{W_5} = p_2^{-1}(W_5) \cap p_1^{-1}(U) \subset \operatorname{Gr}(4, W_5) \cong (\mathbb{P}^4)^\vee$, and let $\Pi = \pi_1^{\mathrm{orb}}(U / \operatorname{PGL}_3)$. Then the image
\[
K_{\mathrm{fib}} := \operatorname{im}\bigl(\pi_1(F_{W_5}) \longrightarrow \Pi\bigr)
\]
equals $\Pi$. Thus $\pi_1(F_{W_5})\to\Pi$ is surjective, and a representation of $\Pi$ is determined by its restriction to the generic fiber.
\end{lemma}

\begin{proof}
Put $E=p_1^{-1}(U)$ and $B_{\mathrm{good}}=p_2(E)$. The map $p_1:E\to U$ is a complete $\mathbb{P}^3$-bundle, while $p_2$ is smooth with connected nonempty fibers over $B_{\mathrm{good}}$. For fixed $W_4\in U$, the $5$-planes containing it form a complete $\mathbb{P}^3\subset B_{\mathrm{good}}$. Every nonzero effective divisor of the Grassmannian is ample and meets this $\mathbb{P}^3$. Hence the bad base has codimension at least two and $B_{\mathrm{good}}$ is simply connected.

Over a smaller open base the map is topologically locally trivial. Modulo the normal fiber image, $\pi_1(E)$ is generated by meridians of the omitted base divisors. At a generic point of each divisor, smoothness supplies an analytic section through a point of its nonempty fiber. The section lifts its meridian to the boundary of a disk in $E$, and any other lift differs modulo the fiber image. All these generators vanish. Thus
\[
\pi_1(F_{W_5})\twoheadrightarrow\pi_1(E)\cong\pi_1(U)\twoheadrightarrow\Pi,
\]
the last arrow using connectedness of $\operatorname{PGL}_3$. The stated comparison consequence follows immediately.
\end{proof}

\subsection{K3 sections and unitary rigidity}\label{subsubsec:10B-d24}

For a fixed generic $5$-plane $W_5 \subset \mathfrak{sl}_3$, intersect the nilpotent cone $\mathcal{N} = \{\sigma_2(N) = \det(N) = 0\} \subset \mathbb{P}(\mathfrak{sl}_3) = \mathbb{P}^7$ with $\mathbb{P}(W_5) \cong \mathbb{P}^4$. This defines a $(2,3)$-complete intersection K3 surface
\[
S_{W_5} = \mathcal{N} \cap \mathbb{P}(W_5) \subset \mathbb{P}^4.
\]
The singular locus of $\mathcal{N}$ in $\mathbb{P}^7$ is the locus of rank-$1$ nilpotent matrices $\{N^2 = 0, \operatorname{rk} N = 1\}$, namely the $3$-dimensional flag variety $\mathbb{F}(1,2;3) \subset \mathbb{P}^7$ of degree $6$. Hence a generic $\mathbb{P}(W_5) \cong \mathbb{P}^4$ meets $\mathbb{F}(1,2;3)$ transversely in six points $q_1, \dots, q_6$. Expanding $\sigma_2(N)$ and $\det(N)$ around a rank-$1$ nilpotent matrix shows that the quadric $\{\sigma_2 = 0\}$ is smooth at $q_r$, while eliminating the linear term in $\sigma_2 = 0$ leaves a local surface equation of the form $u v + w^3 = 0$, i.e., an isolated $A_2$ singularity at each $q_r$ ($1 \le r \le 6$).

The conditions defining $F_{W_5}$ exclude three kinds of divisors in $(\mathbb P^4)^\vee$. Hyperplanes through the six $A_2$ points give the linear hyperplanes $H_1^\vee,\ldots,H_6^\vee$; hyperplanes tangent to the smooth locus of $S_{W_5}$ give its strict dual $D_{24}=S_{W_5}^\vee$. These are precisely the loci where the section $C_{W_4}$ is singular. The third divisor is the quadratic wall $\det(Q_2|_{W_4})=0$, where the designated node of the cubic ceases to be ordinary.

Contracting six disjoint $A_2$-configurations on the minimal smooth K3 resolution $\widetilde{S}_{W_5}$ ($\chi_{\mathrm{top}} = 24$) lowers the Euler characteristic by $6 \cdot 2 = 12$ to $\chi_{\mathrm{top}}(S_{W_5}) = 12$. Blowing up the six smooth base points of a generic Lefschetz pencil of hyperplane sections gives $\chi = 18$; since the generic fiber is a smooth genus-$4$ curve ($\chi = -6$), the total singular-fiber Euler drop is $18 - 2(-6) = 30$. Each of the six hyperplanes through an $A_2$-point cuts $S_{W_5}$ in a curve with one ordinary $A_1$-node ($\Delta\chi = 1$), leaving exactly $30 - 6 = 24$ smooth-point tangent hyperplanes. Thus $D_{24}$ has exact degree $24$.

The six hyperplanes $H_r^\vee$ give the moving-cube walls of the old nodes of $Q=\det M$ and are filled in the completion. A general tangent hyperplane in $D_{24}$ gives a new node away from the designated one. Its vanishing root is perpendicular to the designated root and lies in $T\cap B^\perp=P$, since the oriented family preserves $B$.

At a generic point of the quadratic wall, the designated node becomes $A_2$. A local family retaining it is
\[
F_t=z^3+3tz^2+x_1^2+x_2^2+x_3^2,\qquad
\operatorname{disc}_z(z^3+3tz^2-\epsilon)=27\epsilon(4t^3-\epsilon).
\]
For $|t|=r$ and $0<|\epsilon|<4r^3$, the positive $t$-circle has discriminant winding three. It fixes the designated root $a$, so its completed Coxeter value lies in $C_{S_3}(a)=\langle a\rangle$; odd sign makes that value exactly $a$. The quadratic-wall meridian therefore retains the physical normal value $a$ in the full tube and becomes trivial in the effective quotient. Together with the six filled old-node walls, this gives the wall relations used below.

\begin{proposition}\label{prop:10B-u62-rigidity}
Let $\bar{\rho}_1, \bar{\rho}_2 : \pi_1^{\mathrm{orb}}(\mathcal{X}_{\mathrm{orth}}) \twoheadrightarrow U_6(2)$ be two surjections sending ordinary mirror meridians to nontrivial $3$-transpositions of $U_6(2)$. Then there exists $\alpha \in \operatorname{Aut}(U_6(2))$ such that $\bar{\rho}_1 = \alpha \circ \bar{\rho}_2$.
\end{proposition}

\begin{proof}
By Section~\ref{subsubsec:10B-gr4} and Lemma~\ref{lem:flag-fiber}, the group of a generic fiber maps onto $\pi_1^{\mathrm{orb}}(\mathcal X_{\rm orth})$. A general line in $(\mathbb P^4)^\vee$ transverse to $D_{24}$ and the auxiliary walls supplies generators. The six old-node meridians and the quadratic-wall meridian vanish in the effective group. The twenty-four remaining meridians are conjugate, since $D_{24}$ is the dual of the irreducible surface $S_{W_5}$.

To determine their completed type, adjoin the new root to $L_2\perp3L_1$. As in Section~\ref{subsubsec:9B-global-gen}, the $2$-primary discriminant is anisotropic. Primitivity of the old lattice makes projection of the ternary glue to the new coordinate injective. A nonzero isotropic word on the four axes has weight three and joins the new axis to two old ones, giving $L_2\perp L_3\perp L_1$. The centralizer $C_{S_4}(S_2^2)=S_2^2$ would then leave just the three physical axes, so all twenty-four generators would vanish after rigidification. The given surjections force the primitive case, and hence all twenty-four meridians are ordinary.

Their images satisfy the $249$ braid relations of the nodal pencil, the projective product relation and $m_k^2=1$. There is a unique generating assignment to the $693$ Fischer involutions of $U_6(2)$ up to $\operatorname{Aut}(U_6(2))=U_6(2):S_3$. Since the line supplies generators for the effective group, the two surjections differ by this automorphism.
\end{proof}

\subsection{Perfection and comparison of the full restrictions}\label{subsubsec:10B-kernel-eq}

Let $P_{\mathrm{orth}}^{\mathrm{full,ord}}$ be the orbifold fundamental group of the full ordered orthogonal pair stratum ($M_{\mathrm{orth}} = L_2 \perp 3L_1$), with physical normal center $\langle \nu_1, i, j \rangle \cong C_2^3$, and define the reduced normal-tube group
\[
P := P_{\mathrm{orth}}^{\mathrm{full,ord}} / \langle \nu_1 \rangle,
\]
retaining the ordered central band $\langle \bar{i}, \bar{j} \rangle \cong C_2^2$. Denote the two $9B$ parent coverings by $E_i$ and $E_j$, with their standard marked embeddings in $G=\langle\nu_1\rangle\times\mathrm{Fi}_{23}$. Their restrictions and projection to $\mathrm{Fi}_{23}$ give homomorphisms
\[
\rho_a, \rho_t : P \longrightarrow 2^2.U_6(2) \le \mathrm{Fi}_{23},
\]
with $\rho_a(\bar{i}) = \rho_t(\bar{i}) = t_i$ and $\rho_a(\bar{j}) = \rho_t(\bar{j}) = t_j$, where $Z(2^2.U_6(2)) = \langle t_i, t_j \rangle$.

Both maps are surjective. In the $11A$ source fix the old normals $(\nu_1,i)$, and take an ordinary axis $j$ commuting with the normal braid pair $W$. Their common stratum has normal lattice $L_2\perp3L_1$. Forgetting $W$ or $j$ maps it to $10C$ or $9B$, compatibly through the same marked flag. The nine actual mixed-source nooses in Lemma~\ref{lem:11A-centralizers}(3) have projective image containing $U_6(2)$. In the full $10C$ group the three independent physical axes $\nu_1,i,j$ lie in the kernel of this projective action, so the full source image has order at least $8|U_6(2)|$. The faithful $9B\to11A$ and $9B\to10B$ maps preserve this order and these axes. Projection from $10B$ to $\mathrm{Fi}_{23}$ removes at most $\langle\nu_1\rangle$, leaving order at least $4|U_6(2)|$. This is the order of the containing centralizer $2^2.U_6(2)$, proving surjectivity. Interchanging $i,j$ gives the other restriction.

\begin{proposition}\label{prop:10B-kernel-eq}
The reduced normal-tube group $P$ is perfect ($P^{\mathrm{ab}} = 0$). Consequently, $\rho_a$ and $\rho_t$ are conjugate by an inner automorphism of $2^2.U_6(2)$, and in particular
\[
\ker \rho_a = \ker \rho_t.
\]
\end{proposition}

\begin{proof}
Write $\widetilde P=P_{\mathrm{orth}}^{\mathrm{full,ord}}$.
The normal gerbe sequence and the flag-fiber surjection show that
$\widetilde P^{\mathrm{ab}}$ is generated by the three physical axes
$\nu_1,i,j$ and one ordinary-meridian class $m$. Indeed, marked primitive
embedding uniqueness fixes the entire ordered normal lattice
$R_0=L_2\perp3L_1$, so the positive primitive ordinary meridians are
conjugate already in the full source. Their squares and those of the
three axes are trivial.

In the
chain coordinates of $N_{10C}=3L_3\perp H$, put
\[
B_2=2a_{21}-\theta a_{22}-a_{23},\qquad
\tau_8=\tau-\frac{h(B_2,\tau)}6B_2
                 -\frac{h(d_3,\tau)}3d_3,
\]
where $\tau$ is the symmetric basepoint of the $E_7$ fan with word
$w=a b_1c_1d_1b_2c_2b_3$. The vectors $B_2,d_3$ are orthogonal, of
norms $6,3$. All seven roots of $w$, and its negative eigenpoint $p$,
are perpendicular to both. Thus the fan based at $\tau_8$, including
its fourteen radial faces and positive mirror detours, lies in the
ball of $B_2^\perp\cap d_3^\perp$, of complex dimension $8$.
Its vertices remain strictly inside the same eight covering balls as
the original fan, and its faces meet no other nonlocal mirror.
The denominator $h(p,y)$ stays in the open left half-plane along one
word and changes argument by $-2\pi/9$. Consequently the ninth power
has winding $-1$, and constant normal coordinates acquire winding $+1$
in the projective chart.

At $p$ the complete ambient root lattice is $L_3\perp L_2\perp L_1$.
Two of the three marked orthogonal axes occupy $L_3$, the marked
$L_2$ occupies the second factor, and the remaining axis is the
isolated $L_1$. The scalar loop therefore has trivial image in the
centerless factors $S_4$ and $S_3$, and its $S_2$-component is the
physical involution of that isolated axis. This evaluates $w^9$ in
the full completed source, with all three axes retained.

Cyclically permuting the old arms and then applying the triflection
word $b_1ac_1b_1d_1c_1$ identifies this marking with the standard pair
$i=f_1$, $j=a$, and sends the isolated axis to $\nu_1$.
In these coordinates the interchange of the first two $L_4$ blocks
exchanges $\nu_1$ and $i$ while fixing $j$. The longest positive
Artin word of the chain $a-b_1-c_1-d_1-e_1-f_1$ exchanges $i,j$
while fixing $\nu_1$. Both are integral Allcock isometries fixing the
marked $L_2$; constant root-unit phases preserve positive meridians.
The seven ordinary roots in each image extend $R_0$ primitively.
Transporting the entire fan therefore gives, in $\widetilde P$,
\[
W_\nu=\nu_1,\qquad W_i=i,\qquad W_j=j,
\]
where each $W$ is a word of length $63$ in positive ordinary
meridians. Joining their basepoints to the chosen basepoint only
conjugates these equalities. Hence
$[\nu_1]=[i]=[j]=63m=m$ in $\widetilde P^{\mathrm{ab}}$.
After quotienting by $\langle\nu_1\rangle$, all these classes vanish,
and $P^{\mathrm{ab}}=0$.

Now pass to the simple quotient $U_6(2) = (2^2.U_6(2))/Z(2^2.U_6(2))$. Both maps kill the remaining two axes after this projection and hence factor through the effective source. On each side the mixed-source calculation above gives a nonidentity rank-one unitary transvection for a primitive ordinary noose. All positive ordinary meridians are conjugate, so both maps take them to Fischer involutions. By Proposition~\ref{prop:10B-u62-rigidity}, the composites $\bar{\rho}_a, \bar{\rho}_t : P \twoheadrightarrow U_6(2)$ satisfy $\bar{\rho}_a = \alpha \circ \bar{\rho}_t$ for some $\alpha \in \operatorname{Aut}(U_6(2))$. Because $2^2.U_6(2)$ is the universal $2$-primary central extension of $U_6(2)$ (the Schur multiplier of $U_6(2)$ is $C_2^2 \times C_3$ \cite{ATLAS}), $\alpha$ lifts uniquely to an automorphism $\hat{\alpha} \in \operatorname{Aut}(2^2.U_6(2))$. For every $g \in P$, the elements $\rho_a(g)$ and $(\hat{\alpha} \circ \rho_t)(g)$ have the same image in $U_6(2)$, so
\[
\chi(g) := \rho_a(g)\bigl((\hat{\alpha} \circ \rho_t)(g)\bigr)^{-1} \in Z(2^2.U_6(2))
\]
defines a homomorphism $\chi : P \to Z(2^2.U_6(2))$. Since $P^{\mathrm{ab}} = 0$ and $Z(2^2.U_6(2))$ is abelian, $\chi$ is trivial, proving
\[
\rho_a = \hat{\alpha} \circ \rho_t \qquad \text{on all of } P.
\]
In particular, $\ker \rho_a = \ker \rho_t$. Moreover, evaluating on the ordered physical center gives
\[
\hat{\alpha}(t_i) = \hat{\alpha}(\rho_t(\bar{i})) = \rho_a(\bar{i}) = t_i, \qquad
\hat{\alpha}(t_j) = \hat{\alpha}(\rho_t(\bar{j})) = \rho_a(\bar{j}) = t_j,
\]
so $\hat{\alpha}$ acts trivially on $Z(2^2.U_6(2)) \cong C_2^2$. Because $\operatorname{Out}(U_6(2)) \cong S_3$ acts faithfully as $\operatorname{GL}_2(\mathbb{F}_2)$ on the $2$-part $Z(2^2.U_6(2)) \cong C_2^2$ of the Schur multiplier \cite{ATLAS}, the outer class of $\alpha$ must be trivial. Hence $\hat{\alpha}$ is an inner automorphism of $2^2.U_6(2)$, proving that $\rho_a$ and $\rho_t$ are conjugate inside $2^2.U_6(2)$.
\end{proof}


\begin{thebibliography}{99}
\small\RaggedRight
\setlength{\itemsep}{4pt}

\bibitem{Allcock2000}
D.~Allcock,
\emph{The Leech lattice and complex hyperbolic reflections},
Invent. Math. \textbf{140} (2000), 283--301.

\bibitem{Allcock2009}
D.~Allcock,
\emph{A monstrous proposal},
in: Groups and Symmetries: From Neolithic Scots to John McKay, CRM Proc. Lecture Notes \textbf{47}, Amer. Math. Soc., Providence, RI, 2009, 17--24.

\bibitem{AllcockY555}
D.~Allcock,
\emph{On the $Y_{555}$ complex reflection group},
\href{https://doi.org/10.1016/j.jalgebra.2009.05.027}{J. Algebra \textbf{322} (2009), 1454--1465}.

\bibitem{AllcockBasak2016}
D.~Allcock and T.~Basak,
\emph{Geometric generators for braid-like groups},
Geom. Topol. \textbf{20} (2016), 747--778; \texttt{arXiv:1403.2401}.

\bibitem{AllcockBasak2025}
D.~Allcock and T.~Basak,
\emph{The Deligne--Mostow $9$-ball, and the monster},
Geom. Topol. \textbf{29} (2025), no.~2, 791--828; \href{https://arxiv.org/abs/2309.00148}{\texttt{arXiv:2309.00148}}.

\bibitem{ACT2011}
D.~Allcock, J.~A.~Carlson, and D.~Toledo,
\emph{The moduli space of cubic threefolds as a ball quotient},
Mem. Amer. Math. Soc. \textbf{209} (2011), no.~985; \href{https://arxiv.org/abs/math/0608287}{\texttt{arXiv:math/0608287}}.

\bibitem{Basak2007}
T.~Basak,
\emph{The complex Lorentzian Leech lattice and the bimonster},
J. Algebra \textbf{309} (2007), 32--56; \texttt{arXiv:math/0508228}.

\bibitem{BFMQ2024}
C.~Brooke, S.~Frei, L.~Marquand, and X.~Qin,
\emph{Birational geometry of Fano varieties of lines on cubic fourfolds containing pairs of cubic scrolls},
preprint (2024); \texttt{arXiv:2407.18904}.

\bibitem{BV}
M.~Bolognesi and A.~Vistoli,
\emph{Stacks of trigonal curves},
\texttt{arXiv:0903.0965}.

\bibitem{BreuerCTblLib}
T.~Breuer,
\emph{Using Table Automorphisms for Constructing Character Tables in GAP},
in: \emph{Computations with the GAP Character Table Library},
Chapter~2,
\url{https://docs.gap-system.org/pkg/ctbllib/doc2/chap2_mj.html}.

\bibitem{CMGHL2012}
S.~Casalaina-Martin, S.~Grushevsky, K.~Hulek, and R.~Laza,
\emph{Complete moduli of cubic threefolds and their intermediate Jacobians},
Proc. Lond. Math. Soc. (3) \textbf{122} (2021), 259--316.

\bibitem{Collino1982}
A.~Collino,
\emph{The fundamental group of the Fano surface,~I--II},
in: Algebraic Threefolds (Varenna, 1981), Lecture Notes in Math. \textbf{947}, Springer, 1982, 209--218, 219--220.

\bibitem{Collino2015}
A.~Collino,
\emph{The fundamental group of the open symmetric product of a hyperelliptic curve},
Geom. Dedicata \textbf{178} (2015), 15--19; \url{https://doi.org/10.1007/s10711-014-9998-7}.

\bibitem{ATLAS}
J.~H.~Conway, R.~T.~Curtis, S.~P.~Norton, R.~A.~Parker, and R.~A.~Wilson,
\emph{ATLAS of Finite Groups},
Oxford University Press, Eynsham, 1985.

\bibitem{ATLASU62}
ATLAS of Finite Group Representations,
\emph{Unitary group $U_6(2)$}, section ``Presentations'',
\url{https://brauer.maths.qmul.ac.uk/Atlas/clas/U62/}.

\bibitem{ConwayPritchard1992}
J.~H.~Conway and A.~D.~Pritchard,
\emph{Hyperbolic reflections for the bimonster and $3\mathrm{Fi}_{24}$},
in: Groups, Combinatorics and Geometry (Durham, 1990), London Math. Soc. Lecture Note Ser. \textbf{165}, Cambridge Univ. Press, 1992, 24--45.

\bibitem{Debarre1995}
O.~Debarre,
\emph{Minimal cohomology classes and Jacobians},
J. Algebraic Geom. \textbf{4} (1995), 321--335.

\bibitem{GritsenkoHulekSankaran2013}
V.~Gritsenko, K.~Hulek, and G.~K.~Sankaran,
\emph{Moduli of K3 surfaces and irreducible symplectic manifolds},
in: Handbook of Moduli, Vol.~I, Adv. Lect. Math. \textbf{24}, Int. Press, Somerville, MA, 2013, 459--526.

\bibitem{HammLe1985}
H.~A.~Hamm and L\^e D.~T.,
\emph{Lefschetz theorems on quasiprojective varieties},
Bull. Soc. Math. France \textbf{113} (1985), 123--142.

\bibitem{HassettTschinkel2010}
B.~Hassett and Y.~Tschinkel,
\emph{Flops on holomorphic symplectic fourfolds and determinantal cubic hypersurfaces},
J. Inst. Math. Jussieu \textbf{9} (2010), no.~1, 125--153; \texttt{arXiv:0805.4162}.

\bibitem{Ivanov1999}
A.~A.~Ivanov,
\emph{Geometry of Sporadic Groups.~I: Petersen and Tilde Geometries},
Encyclopedia of Mathematics and its Applications \textbf{76}, Cambridge University Press, Cambridge, 1999.

\bibitem{IvanovY1999}
A.~A.~Ivanov,
\emph{Y-groups via Transitive Extension},
J. Algebra \textbf{218} (1999), 412--435; \url{https://doi.org/10.1006/jabr.1999.7882}.

\bibitem{KatoMatsumoto1975}
M.~Kato and Y.~Matsumoto,
\emph{On the connectivity of the Milnor fiber of a holomorphic function at a critical point},
in: Manifolds---Tokyo 1973, Univ. Tokyo Press, Tokyo, 1975, 131--136.

\bibitem{Lonne2009}
M.~L\"onne,
\emph{Fundamental groups of projective discriminant complements},
Duke Math. J. \textbf{150} (2009), 357--405.

\bibitem{Looijenga2003}
E.~Looijenga,
\emph{Compactifications defined by arrangements.~I: The ball quotient case},
Duke Math. J. \textbf{118} (2003), 151--187.

\bibitem{Looijenga2023}
E.~Looijenga,
\emph{Cubic threefolds moduli and the Monster group},
preprint (2023); \href{https://arxiv.org/abs/2310.20124v3}{\texttt{arXiv:2310.20124v3}}.

\bibitem{LS2007}
E.~Looijenga and R.~Swierstra,
\emph{The period map for cubic threefolds},
\href{https://doi.org/10.1112/S0010437X0700293X}{Compos. Math. \textbf{143} (2007), no.~4, 1037--1049}.
\href{https://arxiv.org/abs/math/0608279}{\texttt{arXiv:math/0608279}}.

\bibitem{MarquandViktorova2023}
L.~Marquand and S.~Viktorova,
\emph{The defect of a cubic threefold and applications to intermediate Jacobian fibrations},
preprint (2025); \texttt{arXiv:2312.05118v3}.

\bibitem{SeysenMMGroup}
M.~Seysen,
\emph{A computer-friendly construction of the Monster},
J. Algebra \textbf{641} (2024), 489--543.

\bibitem{vanderGeerKouvidakis2010}
G.~van der Geer and A.~Kouvidakis,
\emph{A note on Fano surfaces of nodal cubic threefolds},
Adv. Stud. Pure Math. \textbf{58} (2010), 27--45; \texttt{arXiv:0902.3877}.

\end{thebibliography}
\end{document}